\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,array,graphicx,placeins,enumitem,needspace}
\usepackage[margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Quantum Entanglement Cost and One-Way Distillation Rates Are Noncomputable},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks
\title[Quantum Entanglement Cost and One-Way Rates Are Noncomputable]{Quantum Entanglement Cost and One-Way Distillation Rates\\Are Noncomputable}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25326437}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/TLMZK.VBLQC}{mathpreprints.org/TLMZK.VBLQC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that uniformly estimating the LOCC entanglement cost or any of the four standard one-way asymptotic correlation rates of a finite-dimensional bipartite quantum state from its exact real rational density matrix has exact Turing degree $0'$. For any computable nonnegative error tolerance $e(d) = o(\log d)$, the halting problem Turing-reduces to estimating $E_C(\rho)$, one-way distillable entanglement $D_\to(\rho)$, one-way secret key $K_\to(\rho)$, one-way common randomness $J_\to(\rho)$, or regularized one-sided discord $D_{\mathrm{disc}}^\infty(\rho)$ within $e(d)$ bits per copy, even on full-rank flat-marginal states (and flat-marginal normalized projections for $E_C$), resolving the entanglement-cost part of Open Quantum Problems Problem E9. Even when states satisfy the all-blocklength promise $0 \le J_n - D_n \le \delta$, $o(\sqrt{\log d})$ estimation remains halting-hard with unbounded regularization blocklengths; on the hard projection family, LOCC dilution obeys an exponential strong converse with exact $1/2$ minimax fidelity-base error. Our proof introduces a linear fixed-point test restoring exact local-Pauli entropy invariance and an exact block-level secret-sharing sandwich.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/TLMZK.VBLQC}{mathpreprints.org/TLMZK.VBLQC} and \href{https://github.com/david44hello/paper_entanglement-cost-noncomputability/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:51 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25326437}{doi:10.5281/zenodo.25326437} (latest \href{https://doi.org/10.5281/zenodo.25326436}{25326436}) \textperiodcentered{} \href{https://github.com/david44hello/paper_entanglement-cost-noncomputability/tree/v1}{GitHub v1}
\item \textbf{2026-12-27, 09:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25680539}{doi:10.5281/zenodo.25680539} (latest \href{https://doi.org/10.5281/zenodo.25326436}{25326436}) \textperiodcentered{} \href{https://github.com/david44hello/paper_entanglement-cost-noncomputability/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_entanglement-cost-noncomputability/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}

A central question in quantum information theory asks whether the asymptotic rates governing entanglement manipulation of a finite-dimensional bipartite state can be computed algorithmically from its density matrix. Single-copy entanglement of formation is computable by finite-dimensional optimization. In restricted settings, asymptotic entanglement cost also collapses to an explicit single-letter formula: this holds for two-qubit states \cite{DSYAW26} and under exact positive-partial-transpose (PPT) operations \cite{MSL26}. For general finite-dimensional states under local operations and classical communication (LOCC), however, the operational rates are defined by infinite-copy regularizations whose convergence behavior has remained opaque.

Whether rational finite-dimensional states admit certified two-sided rational approximations to the LOCC entanglement cost $E_C(\rho)$ is part of Problem~E9 in the Open Quantum Problems collection \cite{OQP26}. Fixed-accuracy decidability for $E_C(\rho)$ and one-way distillable entanglement $D_\to(\rho)$ remained open even after the noncomputability breakthroughs for memoryless quantum channel capacities \cite{Wan26b,Wan26c,Xia26} and the $\mathrm{RE}$-completeness of exact positivity ($D_\to > 0$ and $K_\to > 0$) for bipartite states \cite{San26}.

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_landscape_comparison.pdf}
  \caption{Computability landscape for the five foundational bipartite quantum state rates. \textbf{(a)}~Previously known results established single-letter formulas only for two-qubit states~\cite{DSYAW26} and exact PPT operations~\cite{MSL26}, and proved $\mathrm{RE}$-completeness only for exact zero-versus-positive testing ($D_\to > 0$, $K_\to > 0$)~\cite{San26}, leaving general LOCC fixed-error computability and Problem~E9~\cite{OQP26} open. \textbf{(b)}~Theorems~1.1--1.6 and Corollary~1.5 establish exact Turing degree $0'$ down to any computable $o(\log d)$ error across all five rates on full-rank flat-marginal states (and flat-marginal projections for $E_C$), $o(\sqrt{\log d})$ hardness under all-blocklength collapse $\mathcal{C}_\delta$, unbounded regularization blocklengths, and an exact $1/2$ minimax dilution fidelity-base error on $\mathcal{C}_{\mathrm{proj}}$.}
  \label{fig:landscape}
\end{figure}

In this paper, we settle the uniform computability of five foundational bipartite state measures completely (see Figure~\ref{fig:landscape} and Table~\ref{tab:overview}). Our main results establish six facts:
\begin{enumerate}
  \item For every computable nonnegative additive error tolerance $e(d) = o(\log d)$, the halting problem $0'$ Turing-reduces to uniformly estimating any of the five operational state rates $E_C(\rho)$, $D_\to(\rho)$, $K_\to(\rho)$, $J_\to(\rho)$, or $D_{\mathrm{disc}}^\infty(\rho)$ on finite-dimensional real rational bipartite states. For every strictly positive computable $e(d) = o(\log d)$ (or arbitrary requested rational tolerance $\varepsilon > 0$), each estimation task has exact Turing degree $0'$. This resolves the entanglement-cost part of Open Quantum Problems Problem~E9 \cite{OQP26} (Theorem~\ref{thm:main-degree}).
  \item All five hardness conclusions persist on full-rank real rational states whose two local marginals are both maximally mixed. For entanglement cost, the same hardness holds on flat-marginal normalized orthogonal projections (Theorem~\ref{thm:main-degree}).
  \item Fix any rational $\delta > 0$. Even under the simultaneous all-blocklength promise $0 \le J_n(\rho) - D_n(\rho) \le \delta$ for every $n \ge 1$ on full-rank flat-marginal states, estimating $D_\to$, $K_\to$, $J_\to$, or $D_{\mathrm{disc}}^\infty$ within any computable nonnegative $e(d) = o(\sqrt{\log d})$ remains halting-hard, with exact Turing degree $0'$ whenever $e(d) > 0$. Consequently, for every computable cutoff $N(\rho)$ and every $M > 0$, some promised state has all three one-way block rates within $\delta$ of one another at every length yet more than $M$ bits per copy below their asymptotic limits throughout $1 \le n \le N(\rho)$. An analogous unbounded-blocklength gap holds between $E_F(\rho^{\otimes n})/n$ and $E_C(\rho)$ (Theorem~\ref{thm:promise} and Corollary~\ref{cor:blocklength}).
  \item On our hard flat-marginal normalized projection family $\mathcal{C}_{\mathrm{proj}}$, LOCC entanglement dilution obeys an exponential strong converse below $E_C(\rho)$. Yet the minimax uniform additive error for estimating the exponential dilution fidelity base from $(\rho, R) \in \mathcal{C}_{\mathrm{proj}} \times \mathbb{Q}_{\ge 0}$ is literally $1/2$ (Theorem~\ref{thm:dilution}).
  \item A standalone block-level sharing sandwich transforms any bipartite state $\rho_{BE}$ into a real-Clifford-flagged state $\eta_L(\rho)$ whose normalized $n$-copy one-way rates satisfy
  \[
    (2L-1)b' - \frac{1}{n} E_F(\rho^{\otimes n})
    \le D_n(\eta_L) \le K_n(\eta_L) \le J_n(\eta_L)
    \le (2L-1)b' - \frac{1}{n} E_F(\rho^{\otimes n}) + \frac{\frac{1}{n}E_F(\rho^{\otimes n}) + 1}{L}
  \]
  simultaneously for every $n \ge 1$. A calibrated Bob-depolarization step yields full rank without invoking any continuity theorem for distillable rates (Theorem~\ref{thm:sharing}).
  \item A linear fixed-point test on labeled channel families eliminates all value-sensitive symbol-equality checks from Wang's capacity construction \cite{Wan26c}. This restores exact invariance of output entropy under arbitrary independent local Pauli conjugations and gives the exact blockwise identity $E_F(\rho_\lambda^{\otimes n})/n = \mathbb{E}_{\lambda^n}[H(r^n)]/n$ via Stinespring pullback and Pauli twirling (Theorem~\ref{thm:linear-fpt}).
\end{enumerate}

\begin{table}[t]
\centering
\caption{Comparison of prior computability results for quantum state measures with Theorems~\ref{thm:main-degree}--\ref{thm:dilution} and Corollary~\ref{cor:blocklength}.}
\label{tab:overview}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{3.6cm} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Setting / Measure} & \textbf{Prior Literature} & \textbf{Key Obstruction} & \textbf{This Paper} \\
\midrule
Entanglement cost $E_C(\rho)$ & Single-letter on two qubits~\cite{DSYAW26} \& exact PPT~\cite{MSL26}; nonadditivity~\cite{Wan26a}; Problem~E9 open~\cite{OQP26} & Value-sensitive equality test in~\cite{Wan26c} breaks local-Pauli twirling & \textbf{Thms~\ref{thm:main-degree}, \ref{thm:linear-fpt}:} Exact Turing degree $0'$ to $o(\log d)$ on full-rank flat-marginal states \& projections (Problem~E9 $E_C$ solved) \\
One-way rates $D_\to, K_\to, J_\to, D_{\mathrm{disc}}^\infty$ & Exact positivity $D_\to > 0$, $K_\to > 0$ $\mathrm{RE}$-complete~\cite{San26} (exp.\ factor loss) & No fixed-error bridge from $E_F$ to all three one-way rates at every $n$ & \textbf{Thms~\ref{thm:main-degree}, \ref{thm:sharing}:} Exact degree $0'$ to $o(\log d)$ via block-level sharing sandwich \& continuity-free Bob depolarization \\
All-blocklength collapse $\mathcal{C}_\delta$ & Channel-capacity analogue in~\cite{Wan26c}; open for quantum states & Raw tensoring $\sigma^{\otimes r}$ scales $\delta$ to $r\delta$ and exits $\mathcal{C}_\delta$ & \textbf{Thm~\ref{thm:promise}, Cor~\ref{cor:blocklength}:} $o(\sqrt{\log d})$ hardness on $\mathcal{C}_\delta$ via rounded Clifford flags; unbounded cutoff gaps $> M$ \\
LOCC dilution fidelity base $B(\rho, R)$ & Range-projection overlap analogue for channels~\cite{Wan26c} & Moving threshold from $h_\infty$ to $E_C$ under arbitrary LOCC dilution & \textbf{Thm~\ref{thm:dilution}:} Exponential strong converse on $\mathcal{C}_{\mathrm{proj}}$ \& exact minimax uniform additive error $1/2$ \\
Turing upper bound $\le_T 0'$ & Finite-block computability via implicit compactness & Constructive uniform error bounds on Stiefel \& POVM nets & \textbf{Thm~\ref{thm:upper-bound}:} Self-contained polar-projected rational grids give exact $\le_T 0'$ for all five measures \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Notation and Definitions}

We write $\mathbb{N} := \{1, 2, \dots\}$ for the positive integers. All logarithms are base $2$, denoted $\log := \log_2$, and all entropies and rates are measured in bits (or ebits) per copy. For a finite-dimensional density operator $\sigma$, the von Neumann entropy is $S(\sigma) = -\mathrm{Tr}(\sigma \log \sigma)$, with $0 \log 0 = 0$. The binary entropy function is $h_2(x) = -x \log x - (1-x)\log(1-x)$ for $x \in [0, 1]$.

Let $\rho_{AB}$ be a bipartite state on $\mathcal{H}_A \otimes \mathcal{H}_B$ with local dimensions $d_A = \dim \mathcal{H}_A$ and $d_B = \dim \mathcal{H}_B$. Write $d = \max(d_A, d_B)$ for the larger local dimension. We use standard entropic shorthands: $S(A)_\rho = S(\rho_A)$, $S(A|B)_\rho = S(AB)_\rho - S(B)_\rho$, $I(A:B)_\rho = S(A)_\rho + S(B)_\rho - S(AB)_\rho$, and coherent information $I_c(A \rangle B)_\rho = -S(A|B)_\rho = S(B)_\rho - S(AB)_\rho$. For a tripartite state $\rho_{ABC}$, the conditional mutual information is $I(A:B|C)_\rho = S(AC)_\rho + S(BC)_\rho - S(C)_\rho - S(ABC)_\rho$. We measure state distance by the normalized trace distance $\frac{1}{2}\|\rho - \sigma\|_1$. A bipartite state $\rho_{AB}$ has \emph{flat marginals} if $\rho_A = I_A / d_A$ and $\rho_B = I_B / d_B$. It has \emph{full rank} if $\rho_{AB} \succ 0$, and it is a \emph{normalized orthogonal projection} if $\rho_{AB} = \Pi / \operatorname{rank}(\Pi)$ for an orthogonal projector $\Pi$.

We recall the five regularized operational quantities for a finite-dimensional bipartite state $\rho_{AB}$:

\begin{enumerate}
  \item \emph{Entanglement of formation and LOCC entanglement cost.} The entanglement of formation is
  \begin{equation}
    E_F(\rho_{AB}) := \min \sum_i p_i S\big(\mathrm{Tr}_B |\psi_i\rangle\langle\psi_i|\big), \label{eq:1.1}
  \end{equation}
  where the minimum runs over all finite pure-state ensembles $\{(p_i, |\psi_i\rangle)\}$ with $\sum_i p_i |\psi_i\rangle\langle\psi_i| = \rho_{AB}$. By Hayden, Horodecki, and Terhal \cite[Theorem~1]{HHT01}, the asymptotic LOCC entanglement cost equals the regularized entanglement of formation. Subadditivity of $n \mapsto E_F(\rho_{AB}^{\otimes n})$ and Fekete's lemma identify this limit with the infimum:
  \begin{equation}
    E_C(\rho_{AB}) = \lim_{n \to \infty} \frac{1}{n} E_F(\rho_{AB}^{\otimes n}) = \inf_{n \ge 1} \frac{1}{n} E_F(\rho_{AB}^{\otimes n}). \label{eq:1.2}
  \end{equation}

  \item \emph{One-way distillable entanglement.} By Devetak and Winter \cite[Theorem~13]{DW05}, the asymptotic rate of entanglement distillation from $\rho_{AB}$ using one-way classical communication from Alice ($A$) to Bob ($B$) is
  \begin{equation}
    D_\to(\rho_{AB}) = \lim_{n \to \infty} D_n(\rho_{AB}) = \sup_{n \ge 1} D_n(\rho_{AB}), \qquad D_n(\rho_{AB}) := \frac{1}{n} D^{(1)}(\rho_{AB}^{\otimes n}). \label{eq:1.3}
  \end{equation}
  Here the one-block functional is
  \begin{equation}
    D^{(1)}(\sigma_{AB}) := \max_{\mathcal{T}} \sum_{\ell=1}^{L} \lambda_\ell I_c(A \rangle B)_{\sigma_\ell}, \label{eq:1.4}
  \end{equation}
  maximized over quantum instruments $\mathcal{T} = \{\mathcal{T}_\ell\}_{\ell=1}^L$ on $A$ with $L \le d_A^2$ and one Kraus operator per outcome, $\mathcal{T}_\ell(X) = A_\ell X A_\ell^*$. Here $\lambda_\ell = \mathrm{Tr}[(\mathcal{T}_\ell \otimes \mathrm{id}_B)(\sigma_{AB})]$, the sum runs over indices with $\lambda_\ell > 0$, and $\sigma_\ell = \lambda_\ell^{-1}(\mathcal{T}_\ell \otimes \mathrm{id}_B)(\sigma_{AB})$ whenever $\lambda_\ell > 0$. By polar decomposition on $A$ \cite[proof of Theorem~13, p.~9]{DW05}, we may take $A_\ell = M_\ell^{1/2}$ for an $L$-outcome POVM $\{M_\ell\}_{\ell=1}^L$ on $A$.

  \item \emph{One-way distillable secret key.} Let $|\Psi\rangle_{ABE}$ be any purification of $\rho_{AB}$ with purifying system $E$ held by Eve. By Devetak and Winter \cite[Theorem~8, pp.~5--6]{DW05}, the one-way distillable secret key rate from $A$ to $B$ is independent of the purification and equals
  \begin{equation}
    K_\to(\rho_{AB}) = \lim_{n \to \infty} K_n(\rho_{AB}) = \sup_{n \ge 1} K_n(\rho_{AB}), \qquad K_n(\rho_{AB}) := \frac{1}{n} K^{(1)}(\Psi_{ABE}^{\otimes n}), \label{eq:1.5}
  \end{equation}
  where
  \begin{equation}
    K^{(1)}(\sigma_{ABE}) := \max_{Q, \, T|X} \big[ I(X : B \mid T) - I(X : E \mid T) \big]. \label{eq:1.6}
  \end{equation}
  The maximum runs over POVMs $Q = \{Q_x\}$ on $A$ with $|X| \le d_A^4$ and classical channels $T|X$ with $|T| \le d_A^2$. Moreover, $T$ may be taken to be a deterministic function of $X$.

  \item \emph{One-way distillable common randomness (net rate).} By Devetak and Winter \cite[Eq.~(24) and p.~15]{DW04}, the net rate of common randomness distillable from $\rho_{AB}$ using one-way classical communication from $A$ to $B$ equals the regularized Henderson--Vedral classical correlation:
  \begin{equation}
    J_\to(\rho_{AB}) = \lim_{n \to \infty} J_n(\rho_{AB}) = \sup_{n \ge 1} J_n(\rho_{AB}), \qquad J_n(\rho_{AB}) := \frac{1}{n} J^{(1)}(\rho_{AB}^{\otimes n}), \label{eq:1.7}
  \end{equation}
  where
  \begin{equation}
    J^{(1)}(\sigma_{AB}) := \max_{Q} I(X : B), \label{eq:1.8}
  \end{equation}
  maximized over POVMs $Q = \{Q_x\}$ on $A$. Here $Q$ may be taken rank-one with $|X| \le d_A^2$.

  \item \emph{Regularized one-sided measurement discord.} The one-sided (Alice-measured) quantum discord of $\rho_{AB}$ is $D_{\mathrm{disc}}(\rho_{AB}) := I(A:B)_\rho - J^{(1)}(\rho_{AB})$. Its regularization is
  \begin{equation}
    D_{\mathrm{disc}}^\infty(\rho_{AB}) := \lim_{n \to \infty} \frac{1}{n} D_{\mathrm{disc}}(\rho_{AB}^{\otimes n}) = I(A:B)_\rho - J_\to(\rho_{AB}). \label{eq:1.9}
  \end{equation}
\end{enumerate}

A finite-dimensional state $\rho_{AB}$ is called \emph{real rational} if its density matrix in the computational product basis has entries in $\mathbb{Q}$. An \emph{additive $e(d)$-estimator} for a real-valued state functional $F$ on a class $\mathcal{C}$ of real rational bipartite states is an oracle (or algorithm) that, given an exact description of $\rho \in \mathcal{C}$ of larger local dimension $d$, outputs a rational number $y$ satisfying $|y - F(\rho)| \le e(d)$. All hardness reductions below work uniformly against every valid sequence of rational replies obeying $|y - F(\rho)| \le e(d)$. In fact, they remain valid under the always-positive relaxed tolerance $e(d) + 1$. When $e(d)$ vanishes at some $d$, hardness is naturally conditional on the existence of a rational-output oracle because exact values such as $\log_2 3$ can be irrational. Likewise, exact Turing degree $0'$ for strictly positive tolerances refers to the computational task of producing a valid $e(d)$-approximation, since a specific oracle choosing arbitrarily among valid replies could encode extraneous information. A real-valued tolerance function $e : \mathbb{N} \to \mathbb{R}_{\ge 0}$ is \emph{computable} if an algorithm outputs rational approximations within $2^{-m}$ of $e(d)$ for every $(d, m)$. Replacing $e(d)$ by a computable rational upper bound $\tilde{e}(d) \in [e(d), e(d) + 1]$ preserves both $e(d) = o(\log d)$ and $e(d) = o(\sqrt{\log d})$.

\subsection{Statements of Main Theorems}

\begin{theorem}[Exact Turing degree $0'$ for entanglement cost and one-way state rates]\label{thm:main-degree}
Let $e : \mathbb{N} \to \mathbb{R}_{\ge 0}$ be any computable nonnegative function satisfying $e(d) / \log d \to 0$ as $d \to \infty$, and let $F$ be any one of the five functionals
\begin{equation}
  E_C, \qquad D_\to, \qquad K_\to, \qquad J_\to, \qquad D_{\mathrm{disc}}^\infty. \label{eq:1.10}
\end{equation}
Then:
\begin{enumerate}
  \item \emph{(Hardness on full-rank flat-marginal states.)} There is a Turing reduction from the halting problem $0'$ to any additive $e(d)$-estimator for $F$ restricted to full-rank real rational bipartite states with both marginals maximally mixed. In particular, no algorithm uniformly estimates $F(\rho)$ within $e(d)$ bits per copy (or even within $1$ bit per copy) on this class.
  \item \emph{(Hardness for entanglement cost on flat-marginal projections.)} For $F = E_C$, the same Turing reduction from $0'$ holds when the estimator is restricted to real rational normalized orthogonal projections with both marginals maximally mixed.
  \item \emph{(Exact Turing upper bound and Turing degree $0'$.)} Conversely, for every rational bipartite density matrix $\rho_{AB} \in \mathbb{Q}(i)^{(d_A d_B)\times(d_A d_B)}$ and every strictly positive rational tolerance $\varepsilon > 0$, a Turing machine with oracle $0'$ computes a rational number within $\varepsilon$ of $F(\rho_{AB})$. In particular, $E_C$ and $D_{\mathrm{disc}}^\infty$ are uniformly upper semicomputable, while $D_\to$, $K_\to$, and $J_\to$ are uniformly lower semicomputable. For every strictly positive computable function $e : \mathbb{N} \to \mathbb{R}_{>0}$ with $e(d) = o(\log d)$ (or for arbitrary requested rational tolerance $\varepsilon > 0$), computing an additive $e(d)$-estimate of $F$ has exact Turing degree $0'$.
\end{enumerate}
\end{theorem}

\begin{theorem}[All-blocklength collapse promise and sub-square-root logarithmic error hardness]\label{thm:promise}
Fix any rational $\delta > 0$. Let $\mathcal{C}_\delta$ denote the class of full-rank real rational bipartite states $\rho_{AB}$ with both marginals maximally mixed that satisfy the simultaneous all-blocklength agreement promise
\begin{equation}
  0 \le J_n(\rho_{AB}) - D_n(\rho_{AB}) \le \delta \qquad \text{for every integer } n \ge 1. \label{eq:1.11}
\end{equation}
Because $D_n(\rho) \le K_n(\rho) \le J_n(\rho)$ for every bipartite state and every $n \ge 1$, every state in $\mathcal{C}_\delta$ satisfies $|D_n(\rho) - K_n(\rho)| \le \delta$ and $|K_n(\rho) - J_n(\rho)| \le \delta$ at every finite blocklength, as well as $0 \le J_\to(\rho) - D_\to(\rho) \le \delta$. Let $e : \mathbb{N} \to \mathbb{R}_{\ge 0}$ be any computable nonnegative function with $e(d) / \sqrt{\log d} \to 0$ as $d \to \infty$ (in particular, any constant error $e(d) = C$). Then for each $F \in \{D_\to, K_\to, J_\to, D_{\mathrm{disc}}^\infty\}$, there is a Turing reduction from the halting problem $0'$ to any additive $e(d)$-estimator for $F$ restricted to $\mathcal{C}_\delta$. Whenever $e(d) > 0$ for all $d$, this estimation problem has exact Turing degree $0'$.
\end{theorem}

Two technical pillars drive Theorems~\ref{thm:main-degree} and~\ref{thm:promise}. Both are of independent interest, so we state them separately.

\begin{theorem}[Exact block-level sharing reduction from entanglement of formation to one-way rates]\label{thm:sharing}
Let $\rho_{BE}$ be any bipartite quantum state on $\mathcal{H}_B \otimes \mathcal{H}_E$, and let $|\phi\rangle_{RBE}$ be any purification of $\rho_{BE}$. Fix any isometric embedding of $\mathcal{H}_E$ into a register of $b' \ge 1$ qubits, and let $L \ge 2$ be an integer with $m = 2L + 1$ and $s = 2L b'$. Let $\eta_L(\rho)$ be the bipartite state between Alice ($R K'$) and Bob ($Y_{\mathrm{ret}} F$) obtained by sharing $E$ together with a maximally mixed $s$-qubit auxiliary register $K$ (purified by $K'$) via the uniform real-Clifford $(m-1)$-out-of-$m$ sharing map of \cite[Section~II.A]{Wan26c}, routing $B$, the single omitted share, and a duplicate classical flag to Eve. Set $e_n := \frac{1}{n} E_F(\rho_{BE}^{\otimes n})$ and $a := (m - 2)b' = (2L - 1)b'$. Then for every integer $n \ge 1$ simultaneously,
\begin{equation}
  a - e_n \le D_n(\eta_L(\rho)) \le K_n(\eta_L(\rho)) \le J_n(\eta_L(\rho)) \le a - e_n + \frac{e_n + 1}{L}. \label{eq:1.12}
\end{equation}
Letting $n \to \infty$ gives
\begin{equation}
  a - E_C(\rho_{BE}) \le D_\to(\eta_L(\rho)) \le K_\to(\eta_L(\rho)) \le J_\to(\eta_L(\rho)) \le a - E_C(\rho_{BE}) + \frac{E_C(\rho_{BE}) + 1}{L}. \label{eq:1.13}
\end{equation}
Applying independent depolarizing noise of rational probability $t \in (0, 1)$ to Bob's complete register $Y_{\mathrm{ret}} F$ yields a state $\eta_{L,t}(\rho)$ satisfying, for every $n \ge 1$ simultaneously,
\begin{equation}
  a - e_n - 2t \log d_{\mathrm{Bob}} - h_2(t) \le D_n(\eta_{L,t}(\rho)) \le K_n(\eta_{L,t}(\rho)) \le J_n(\eta_{L,t}(\rho)) \le a - e_n + \frac{e_n + 1}{L}, \label{eq:1.14}
\end{equation}
where $d_{\mathrm{Bob}} = \dim(Y_{\mathrm{ret}} F)$. Moreover:
\begin{enumerate}
  \item \emph{(Real rationality.)} If $|\phi\rangle\langle\phi|_{RBE}$ is real rational and $\mathcal{H}_E$ is embedded via a real rational isometry (such as computational-basis zero-padding), then both $\eta_L(\rho)$ and $\eta_{L,t}(\rho)$ are real rational.
  \item \emph{(Flat marginals and full rank.)} Bob's marginal of $\eta_L(\rho)$ and $\eta_{L,t}(\rho)$ is always maximally mixed. If $\rho_R := \mathrm{Tr}_{BE}(|\phi\rangle\langle\phi|)$ is maximally mixed, then both $\eta_L(\rho)$ and $\eta_{L,t}(\rho)$ have both marginals maximally mixed. If $\rho_R \succ 0$ has full rank on $\mathcal{H}_R$ (in particular, whenever $\rho_R$ is maximally mixed), then $\eta_{L,t}(\rho)$ has full rank.
\end{enumerate}
\end{theorem}

\begin{theorem}[Linear fixed-point test and Pauli-invariant reduction to entanglement cost]\label{thm:linear-fpt}
Let $T$ be a finite-action subgroup test with $k$ types and maximum incidence parameter $\Delta_0$ as in \cite[Section~III]{Wan26c} (sourced from \cite{BCLV24,BCV24,LTV25}), and let $A_n(T) \in [0, 1]$ denote the maximum mean acceptance probability of $T$ over actions on $n$ sites. For every admissible integer $\ell \ge 10$ (with $p = 1/\ell$, $q = p^5$, $z = q^2$, $b = 2/z^4$, $\tau = p b z^3 = 2\ell^9$), there is a computable finite family $\{N_r\}_{r \in \Sigma}$ of real rational channels sharing a common multi-qubit input register $A$ and common output dimension $d_B$, together with a computable baseline $B_* = B_*(T, \ell)$ independent of $n$, such that:
\begin{enumerate}
  \item \emph{(Exact independent-input Pauli entropy invariance.)} For every $n \ge 1$, every word $r^n = (r_1, \dots, r_n) \in \Sigma^n$, every state $\omega$ on $A^{\otimes n}$, and every product of local Pauli unitaries $P = \bigotimes_{j=1}^n P_j$ on $A^{\otimes n}$,
  \begin{equation}
    S\!\left(\Big(\bigotimes_{j=1}^n N_{r_j}\Big)(P \omega P^*)\right) = S\!\left(\Big(\bigotimes_{j=1}^n N_{r_j}\Big)(\omega)\right). \label{eq:1.15}
  \end{equation}
  \item \emph{(Exact separation by finite-action acceptance.)} Set $H(r^n) := \min_\omega S\big((\bigotimes_{j=1}^n N_{r_j})(\omega)\big)$. For every admissible $\ell$ and every $n \ge 1$,
  \begin{equation}
    \min_{r^n \in \Sigma^n} \frac{1}{n} H(r^n) \le B_* + \tau\big(1 - A_n(T)\big) + 1 + 2 k \Delta_0^4. \label{eq:1.16}
  \end{equation}
  For all sufficiently large $\ell$ (depending only on $T$) and uniformly over all $n \ge 1$,
  \begin{equation}
    \min_{r^n \in \Sigma^n} \frac{1}{n} H(r^n) \ge B_* + \tau\big(1 - A_n(T)\big) - O_T(1). \label{eq:1.17}
  \end{equation}
  \item \emph{(Exact correspondence with entanglement of formation.)} Let $\lambda$ be any rational probability distribution on $\Sigma$ realized uniformly on an index register $C$. Let $V_\lambda$ be a real rational Stinespring isometry of the index-erasing channel $N_\lambda(|i\rangle\langle j| \otimes X) = \mathbf{1}_{i=j} N_{r(i)}(X)$, and set $\rho_\lambda := V_\lambda (I_{CA} / \dim(CA)) V_\lambda^*$. Then $\rho_\lambda$ is a real rational normalized projection satisfying
  \begin{equation}
    \frac{1}{n} E_F(\rho_\lambda^{\otimes n}) = \frac{1}{n} \mathbb{E}_{r^n \sim \lambda^n} [H(r^n)] \qquad \text{for every } n \ge 1. \label{eq:1.18}
  \end{equation}
  Consequently $E_C(\rho_\lambda) = \lim_{n \to \infty} \frac{1}{n}\mathbb{E}_{\lambda^n}[H(r^n)]$, whose infimum over rational distributions $\lambda$ equals $h_* := \inf_{n \ge 1, \, r^n \in \Sigma^n} H(r^n)/n$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Unbounded non-computable regularization blocklengths]\label{cor:blocklength}
\leavevmode
\begin{enumerate}
  \item Fix any rational $\delta > 0$, any rational $M > 0$, and any computable function $N : \mathcal{C}_\delta \to \mathbb{N}$ that halts on every state in $\mathcal{C}_\delta$. Then there exists a state $\rho \in \mathcal{C}_\delta$ such that
  \begin{equation}
    D_\to(\rho) - \max_{1 \le n \le N(\rho)} J_n(\rho) > M. \label{eq:1.19}
  \end{equation}
  In particular, throughout $1 \le n \le N(\rho)$, all three one-way block functionals $D_n(\rho), K_n(\rho), J_n(\rho)$ remain within $\delta$ of one another while falling more than $M$ bits per copy below their respective asymptotic limits $D_\to(\rho), K_\to(\rho), J_\to(\rho)$. At the same time, the normalized $n$-copy one-sided measurement discord exceeds $D_{\mathrm{disc}}^\infty(\rho)$ by more than $M$ bits per copy.
  \item Let $\mathcal{C}_{\mathrm{cost}}$ be either the class of full-rank flat-marginal real rational states or the class of flat-marginal real rational normalized orthogonal projections. For every rational $M > 0$ and every computable function $N : \mathcal{C}_{\mathrm{cost}} \to \mathbb{N}$ total on $\mathcal{C}_{\mathrm{cost}}$, there exists $\rho \in \mathcal{C}_{\mathrm{cost}}$ such that
  \begin{equation}
    \min_{1 \le n \le N(\rho)} \frac{1}{n} E_F(\rho^{\otimes n}) - E_C(\rho) > M. \label{eq:1.20}
  \end{equation}
\end{enumerate}
\end{corollary}

Our final theorem establishes the operational entanglement-dilution analogue of the range-projection overlap strong converse and $1/2$ minimax non-approximability of \cite[Proposition~6 and Corollary~7, pp.~26--28]{Wan26c}. It moves the threshold from minimum output entropy $h_\infty$ to LOCC entanglement cost $E_C$ via Proposition~\ref{prop:ef-gn}, the environment index flag \eqref{eq:6.9}, and an Azuma--Hoeffding word-typicality test.

\begin{theorem}[Exponential strong converse and sharp $1/2$ minimax error for dilution fidelity]\label{thm:dilution}
For any bipartite state $\rho$ and rate $R \ge 0$, let $F_n(\rho, R) \in (0, 1]$ denote the supremal squared fidelity with $\rho^{\otimes n}$ attainable by LOCC from $\lfloor n R \rfloor$ Bell pairs. Define the exponential dilution fidelity base
\[
  B(\rho, R) := \lim_{n \to \infty} F_n(\rho, R)^{1/n} = \sup_{n \ge 1} F_n(\rho, R)^{1/n} \in [0, 1].
\]
Let $\mathcal{C}_{\mathrm{proj}}$ be the family of flat-marginal real rational normalized orthogonal projections generated by the hard states of Theorem~\ref{thm:linear-fpt} and Lemma~\ref{lem:flat-embed} (closed under positive tensor powers). Then:
\begin{enumerate}
  \item Every state $\rho \in \mathcal{C}_{\mathrm{proj}}$ obeys an exponential strong converse for LOCC entanglement dilution: $B(\rho, R) < 1$ for every rate $0 \le R < E_C(\rho)$, while $B(\rho, R) = 1$ for every $R > E_C(\rho)$.
  \item No algorithm can uniformly estimate $B(\rho, R)$ from $(\rho, R) \in \mathcal{C}_{\mathrm{proj}} \times \mathbb{Q}_{\ge 0}$ within any constant additive error $\xi < 1/2$. Because the constant output $1/2$ achieves error at most $1/2$, the minimax uniform additive error for estimating $B(\rho, R)$ is exactly $1/2$.
\end{enumerate}
\end{theorem}

\subsection{Relation to Prior Work and Scope Boundaries}

Our theorems connect two lines of recent progress. On the channel side, Wang \cite{Wan26b} proved undecidability of positivity of quantum and private capacities, and Xiao \cite{Xia26} proved fixed-accuracy uncomputability of quantum capacity on positive-definite Choi matrices. Wang \cite{Wan26c} then proved that estimating the quantum, private, or classical capacity of a memoryless channel is Turing equivalent to halting even at fixed additive accuracy and under an all-blocklength collapse promise. On the state side, the AI-generated preprint \cite[Theorem~1.2]{San26} proved $\mathrm{RE}$-completeness of deciding exact positivity ($D_\to > 0$ and $K_\to > 0$) on finite rational-complex states via Choi-state reductions. Its quantitative bound \cite[Theorem~5.2, Eqs.~(38)--(39)]{San26} can lose an exponential $1/(n d^n \|\rho\|_\infty)$ factor, so it gives neither fixed-additive-error hardness nor any result on entanglement cost, common randomness, or discord. Meanwhile, Wang \cite{Wan26a} proved extensive nonadditivity and locking of entanglement cost, which is distinct from noncomputability. By contrast, two-qubit states satisfy $E_C = E_F$ \cite{DSYAW26}, and exact PPT operations reduce entanglement cost to a single-letter semidefinite program \cite{MSL26}. Theorem~\ref{thm:main-degree} shows that general finite-dimensional bipartite states under LOCC jump all the way to exact Turing degree $0'$.

Several parts of this paper establish bipartite-state analogues of channel results in \cite{Wan26c}. Theorem~\ref{thm:sharing} parallels \cite[Proposition~2]{Wan26c}, using the same Pauli elimination, purity bound, and cyclic averaging while replacing $h_n$ with $E_F$ via Alice steering. The real-Clifford flag compression in Section~\ref{sec:promise} builds on \cite[Section~II.B]{Wan26c}, Corollary~\ref{cor:blocklength} and Theorem~\ref{thm:upper-bound} parallel the blocklength and Turing-degree corollaries of \cite{Wan26c}, and Theorem~\ref{thm:dilution} is the operational dilution-fidelity analogue of \cite[Proposition~6 and Corollary~7, pp.~26--28]{Wan26c}. The separation bounds in Theorem~\ref{thm:linear-fpt}(2)---and hence Theorems~\ref{thm:main-degree}, \ref{thm:promise}, and~\ref{thm:dilution}---import \cite[Sections~III--VII and Appendices~A--B]{Wan26c} (Lemmas~3, 4, 10, and~11 and Eqs.~(1), (5), and~(8)--(12)) directly as established inputs.

Six new ingredients bridge channels to bipartite states:
\begin{enumerate}
  \item the linear fixed-point labels and exact local-Pauli entropy invariance of Lemma~\ref{lem:pauli-inv}, which remove all value-sensitive equality tests from \cite{Wan26c};
  \item the exact blockwise identity $E_F(\rho_\lambda^{\otimes n})/n = g_n(\lambda)$ and TV-Lipschitz rational-net reduction of Proposition~\ref{prop:ef-gn} and Lemma~\ref{lem:tv-lip};
  \item the explicit Moore--Penrose steering lower bound for $D_n$ and continuity-free Bob depolarization of Theorem~\ref{thm:sharing};
  \item the flat-marginal Pauli-key-exchange and full-rank constructions of Lemmas~\ref{lem:flat-embed} and~\ref{lem:full-rank} and \eqref{eq:4.14};
  \item the uniform flag-rounding coupling \eqref{eq:6.4}--\eqref{eq:6.5}, which yields $o(\sqrt{\log d})$ hardness under the all-blocklength promise;
  \item the environment-indexed word-typicality strong converse for LOCC dilution fidelity at threshold $E_C$ in Section~\ref{sec:dilution-proof}.
\end{enumerate}

\begin{remark}[Explicit scope boundaries]\label{rem:scope}
Our theorems concern uniform estimation over finite-dimensional real rational bipartite states of unbounded local dimension. We make no claim regarding two-way distillable entanglement $D_\leftrightarrow(\rho)$ (including the $E_D$ part of \cite{OQP26}), two-way distillable secret key $K_\leftrightarrow(\rho)$, squashed entanglement $E_{\mathrm{sq}}(\rho)$, regularized relative entropy of entanglement $E_R^\infty(\rho)$, or entanglement of purification $E_P(\rho)$ and its regularization $E_P^\infty$. We also make no claim that a single fixed rational state has a noncomputable rate, nor do we assert a strong converse for arbitrary mixed states outside $\mathcal{C}_{\mathrm{proj}}$. Single-copy entanglement of formation $E_F(\rho)$ is computable for every rational state by finite-dimensional nets (Section~\ref{sec:upper-bound}). For $J_\to$ and $D_{\mathrm{disc}}^\infty$ alone, the Koashi--Winter monogamy identity \cite[Theorem~1]{KW04} already links them to $E_C$ on purifications. Theorem~\ref{thm:sharing} goes further: it sandwiches $D_n$, $K_n$, and $J_n$ simultaneously at every finite blocklength $n$ and treats all three one-way rates uniformly.
\end{remark}

\section{Effective Real-Rational Constructions}\label{sec:rational}

We record the elementary exact-arithmetic factorizations and bit-size bounds ensuring that every channel Choi matrix, Stinespring isometry $V_\lambda$, purification density matrix, and classical-flagged state density matrix used in Sections~\ref{sec:pauli-to-ec}--\ref{sec:hardness} has exact real rational entries computable from the input data. Some coherent purification vectors carry scalar normalization factors such as $1/\sqrt{r}$, while their density matrices stay strictly real rational.

\begin{lemma}[Self-contained real rational PSD factorization and bit-size bound]\label{lem:psd-factor}
Let $G \in \mathbb{Q}^{u \times u}$ be a nonzero symmetric positive semidefinite matrix whose entries have integer numerators and positive denominators of bit length at most $H$. Then an algorithm computes a real rational matrix $W \in \mathbb{Q}^{u \times r}$ with $G = W W^t$ whose entry bit lengths are bounded by $O(u^3 H + u \log(2u))$. Using Lagrange's four-square theorem we may take $r \le 4 \operatorname{rank}(G)$; avoiding any number-theoretic input via base-$4$ digit expansion we may take $r \le 3 u \big(1 + O(u^3 H + u \log(2u))\big)$.
\end{lemma}

\begin{proof}
Since $G \succeq 0$ is nonzero, some diagonal entry is strictly positive; otherwise every $2 \times 2$ principal minor $-G_{ij}^2 \ge 0$ would force $G = 0$. Pick the first index $i$ with $G_{ii} = a/c > 0$ ($a, c \in \mathbb{Z}_{>0}$) and let $v := G_{\bullet i} \in \mathbb{Q}^u$ be its $i$th column. Eliminating pivot $i$ gives the Schur complement
\begin{equation}
  G' := G - \frac{c}{a} v v^t \in \mathbb{Q}^{u \times u}. \label{eq:2.1}
\end{equation}
Then $G'$ is symmetric positive semidefinite, vanishes on row and column $i$, and has $\operatorname{rank}(G') = \operatorname{rank}(G) - 1$. To factor $(c/a) v v^t$ over $\mathbb{Q}$, write
\begin{equation}
  \frac{c}{a} v v^t = \frac{ac}{a^2} v v^t. \label{eq:2.2}
\end{equation}
One option is to expand $ac = \sum_{j=1}^4 t_j^2$ ($t_j \in \mathbb{Z}_{\ge 0}$, found by exhaustive search over $0 \le t_j \le \sqrt{ac}$), which gives $(c/a) v v^t = \sum_{j=1}^4 (\frac{t_j}{a} v)(\frac{t_j}{a} v)^t$. Alternatively, without Lagrange's theorem, expand $ac = \sum_{m=0}^{M} d_m 4^m$ in base $4$ with digits $d_m \in \{0, 1, 2, 3\}$ and $M = \lfloor \log_4(ac) \rfloor$. That expresses $ac$ as a sum of at most $3(M + 1)$ squares of powers of $2$:
\begin{equation}
  \frac{c}{a} v v^t = \sum_{m=0}^{M} \sum_{s=1}^{d_m} \left(\frac{2^m}{a} v\right)\left(\frac{2^m}{a} v\right)^t. \label{eq:2.3}
\end{equation}
We iterate this step at most $\operatorname{rank}(G) \le u$ times until the remainder vanishes, which yields $W \in \mathbb{Q}^{u \times r}$ with $G = W W^t$.

To bound bit lengths, let $D \in \mathbb{Z}_{>0}$ be the product of all denominators of $G$. Then $\log D \le u^2 H$, and the integer matrix $DG$ has entries of magnitude at most $2^{(u^2 + 1)H}$. Every minor of $DG$ of order $s \le u$ therefore has magnitude at most $s!\, 2^{s(u^2+1)H} \le u!\, 2^{u(u^2+1)H}$. At any stage with previously eliminated pivot set $P$ ($|P| < u$), Jacobi's determinantal identity for Schur complements writes each surviving entry $G^{(P)}_{ij}$ as the ratio of the bordered minor $\det((DG)_{(P,i),(P,j)})$ to $D \det((DG)_{P,P})$ (with empty determinant $1$). Hence every intermediate entry, pivot integer $a, c$, and factor column entry has numerator and denominator of bit length $O(u^3 H + u \log(2u))$.
\end{proof}

\begin{lemma}[Real rational Stinespring isometries, purifications, and Clifford conjugations]\label{lem:rational-ops}
\leavevmode
\begin{enumerate}
  \item \emph{(Real rational Stinespring isometry.)} Let $\mathcal{N} : \mathcal{L}(\mathcal{H}_{\mathrm{in}}) \to \mathcal{L}(\mathcal{H}_{\mathrm{out}})$ be a quantum channel whose unnormalized Choi matrix $J_{\mathcal{N}} = \sum_{a,b} |a\rangle\langle b| \otimes \mathcal{N}(|a\rangle\langle b|)$ has real rational entries. Factor $J_{\mathcal{N}} = W W^t$ by Lemma~\ref{lem:psd-factor} and reshape each column $W_{\bullet j}$ into a matrix $K_j \in \mathbb{Q}^{d_{\mathrm{out}} \times d_{\mathrm{in}}}$. Then $\mathcal{N}(X) = \sum_{j=1}^r K_j X K_j^t$ and $\sum_{j=1}^r K_j^t K_j = I_{\mathrm{in}}$. Thus $V := \sum_{j=1}^r K_j \otimes |j\rangle_E : \mathcal{H}_{\mathrm{in}} \to \mathcal{H}_{\mathrm{out}} \otimes \mathcal{H}_E$ is a real rational isometry with $\mathrm{Tr}_E(V X V^t) = \mathcal{N}(X)$, and $\rho := V (I_{\mathrm{in}} / d_{\mathrm{in}}) V^t$ is a real rational normalized orthogonal projection of rank $d_{\mathrm{in}}$.
  \item \emph{(Purifications: rational amplitude versus flat-marginal rational density.)} For any real rational density matrix $\rho_{BE} \in \mathbb{Q}^{(d_B d_E)\times(d_B d_E)}$, factoring $\rho_{BE} = W W^t$ via Lemma~\ref{lem:psd-factor} gives a real rational purification vector $|\phi\rangle_{RBE} = \sum_{j=1}^r |j\rangle_R \otimes W_{\bullet j}$ with $\| |\phi\rangle \|^2 = \mathrm{Tr}(\rho_{BE}) = 1$. Whenever $\rho_{BE} = V (I_r / r) V^t$ is a real rational normalized projection of rank $r$ with real rational isometry $V : \mathbb{C}^r \to \mathcal{H}_B \otimes \mathcal{H}_E$, the purification
  \begin{equation}
    |\phi_{\mathrm{flat}}\rangle_{RBE} := \frac{1}{\sqrt{r}} \sum_{j=1}^r |j\rangle_R \otimes V|j\rangle_{BE} \label{eq:2.4}
  \end{equation}
  has maximally mixed $R$-marginal $\mathrm{Tr}_{BE}(|\phi_{\mathrm{flat}}\rangle\langle\phi_{\mathrm{flat}}|) = I_r / r$. Although its amplitudes carry the common scalar $1/\sqrt{r}$, its density matrix $|\phi_{\mathrm{flat}}\rangle\langle\phi_{\mathrm{flat}}| = \frac{1}{r} \sum_{j,k} |j\rangle\langle k|_R \otimes (V|j\rangle\langle k|V^t)_{BE}$ is strictly real rational.
  \item \emph{(Real Clifford conjugations.)} Every element $U$ of the $s$-qubit real Clifford group (generated by Hadamard gates, invertible binary linear basis permutations, and controlled-phase gates $\mathrm{diag}(1,1,1,-1)$, as in \cite[Section~II.A, p.~5]{Wan26c}) is an integer matrix divided by a power of $\sqrt{2}$. Hence $U X U^t$ is strictly real rational for every real rational matrix $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), write $J_{\mathcal{N}} = \sum_{j=1}^r W_{\bullet j} W_{\bullet j}^t$ and reshape $W_{\bullet j} = \sum_a |a\rangle \otimes K_j |a\rangle$. Then $\sum_j K_j |a\rangle\langle b| K_j^t = \mathcal{N}(|a\rangle\langle b|)$ for all basis indices $a, b$, so $\mathcal{N}(X) = \sum_j K_j X K_j^t$. Trace preservation gives
\[
  \sum_{j=1}^r \mathrm{Tr}(K_j^t K_j |a\rangle\langle b|) = \mathrm{Tr}(\mathcal{N}(|a\rangle\langle b|)) = \delta_{ab}.
\]
Thus $\sum_j K_j^t K_j = I_{\mathrm{in}}$ and $V^t V = I_{\mathrm{in}}$, so $V V^t$ is a real rational orthogonal projector of rank $d_{\mathrm{in}}$ and $\rho = V V^t / d_{\mathrm{in}}$.

Part (2) follows directly from $\mathrm{Tr}_R(|\phi\rangle\langle\phi|) = \sum_j W_{\bullet j} W_{\bullet j}^t = \rho_{BE}$ and, for \eqref{eq:2.4},
\[
  \mathrm{Tr}_{BE}(|\phi_{\mathrm{flat}}\rangle\langle\phi_{\mathrm{flat}}|) = \frac{1}{r}\sum_{j,k} |j\rangle\langle k| \langle k | V^t V | j \rangle = \frac{I_r}{r}.
\]

For (3), the generator families consist of integer matrices (permutations and controlled phases) and $H = \frac{1}{\sqrt{2}}\begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix}$. Every product $U$ therefore has the form $2^{-m/2} M$ with $M \in \mathbb{Z}^{2^s \times 2^s}$, so $U X U^t = 2^{-m} M X M^t$ is real rational.
\end{proof}

\section{From Local-Pauli-Invariant Channel Families to Entanglement Cost}\label{sec:pauli-to-ec}

Here we prove Theorem~\ref{thm:linear-fpt}(3) along with the flat-marginal and full-rank reductions for entanglement cost. Both directions of Proposition~\ref{prop:ef-gn} follow the pullback-and-twirling template of \cite[Eq.~(17)]{MSW04} and \cite[Lemma~4, p.~6]{Wan26a}, which show $E_F = h_{\min}$ for channels with full input covariance $\mathcal{T}(U\gamma U^*) = W_U \mathcal{T}(\gamma) W_U^*$. Our labeled-channel construction needs only the strictly weaker per-word output-entropy invariance \eqref{eq:1.15} across separate index words rather than full channel covariance.

Let $\Sigma$ be a finite nonempty alphabet. Let $\{N_r : \mathcal{L}(\mathcal{H}_A) \to \mathcal{L}(\mathcal{H}_B)\}_{r \in \Sigma}$ be a finite family of real rational quantum channels sharing a common multi-qubit input space $\mathcal{H}_A = (\mathbb{C}^2)^{\otimes q_A}$ and common output space $\mathcal{H}_B$ of dimension $d_B \ge 2$ (obtained by padding smaller output spaces). For each $n \ge 1$ and word $r^n = (r_1, \dots, r_n) \in \Sigma^n$, define the minimum output entropy
\begin{equation}
  H(r^n) := \min_{\omega} S\!\left(\Big(\bigotimes_{j=1}^n N_{r_j}\Big)(\omega)\right), \label{eq:3.1}
\end{equation}
minimized over all density operators (or, by concavity of von Neumann entropy, pure states) on $\mathcal{H}_A^{\otimes n}$. Assume the family obeys \emph{independent-input Pauli entropy invariance} \eqref{eq:1.15}: for every $n \ge 1$, every $r^n \in \Sigma^n$, every state $\omega$ on $\mathcal{H}_A^{\otimes n}$, and every tensor product $P = \bigotimes_{j=1}^n P_j$ of Pauli operators on the qubits of $\mathcal{H}_A^{\otimes n}$,
\begin{equation}
  S\!\left(\Big(\bigotimes_{j=1}^n N_{r_j}\Big)(P \omega P^*)\right) = S\!\left(\Big(\bigotimes_{j=1}^n N_{r_j}\Big)(\omega)\right). \label{eq:3.2}
\end{equation}
Set the asymptotic infimum over all words to be
\begin{equation}
  h_* := \inf_{n \ge 1, \, r^n \in \Sigma^n} \frac{1}{n} H(r^n). \label{eq:3.3}
\end{equation}
For any probability distribution $\lambda$ on $\Sigma$, define
\begin{equation}
  g_n(\lambda) := \frac{1}{n} \mathbb{E}_{r^n \sim \lambda^n} [H(r^n)], \qquad g(\lambda) := \lim_{n \to \infty} g_n(\lambda). \label{eq:3.4}
\end{equation}

\begin{lemma}[Subadditivity, TV-Lipschitz continuity, and rational-net infimum]\label{lem:tv-lip}
For every probability distribution $\lambda$ on $\Sigma$, the sequence $n g_n(\lambda)$ is subadditive, so the limit $g(\lambda) = \inf_{n \ge 1} g_n(\lambda)$ exists. Moreover:
\begin{enumerate}
  \item For all distributions $\lambda, \lambda'$ on $\Sigma$ and every $n \ge 1$,
  \begin{equation}
    |g_n(\lambda) - g_n(\lambda')| \le (2 \log d_B)\, d_{\mathrm{TV}}(\lambda, \lambda'), \qquad |g(\lambda) - g(\lambda')| \le (2 \log d_B)\, d_{\mathrm{TV}}(\lambda, \lambda'), \label{eq:3.5}
  \end{equation}
  where $d_{\mathrm{TV}}(\lambda, \lambda') = \frac{1}{2}\sum_{r \in \Sigma} |\lambda(r) - \lambda'(r)|$.
  \item The infimum over rational distributions equals $h_*$:
  \begin{equation}
    h_* = \inf_{\lambda \in \Delta_{\mathbb{Q}}(\Sigma)} g(\lambda). \label{eq:3.6}
  \end{equation}
  In particular, for any $\eta > 0$ and denominator $M \ge \lceil (2 \log d_B) |\Sigma| / \eta \rceil$, the finite grid $\Delta_M(\Sigma) := \{\lambda \in \Delta(\Sigma) : M\lambda(r) \in \mathbb{Z}_{\ge 0}\ \forall r\}$ obeys $\min_{\lambda \in \Delta_M(\Sigma)} g(\lambda) \in [h_*, \, h_* + \eta]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any $n_1, n_2 \ge 1$ and words $r^{n_1} \in \Sigma^{n_1}$, $\tilde{r}^{n_2} \in \Sigma^{n_2}$, tensor-product inputs $\omega_1 \otimes \omega_2$ show $H(r^{n_1}\tilde{r}^{n_2}) \le H(r^{n_1}) + H(\tilde{r}^{n_2})$. We take expectations under $\lambda^{n_1 + n_2} = \lambda^{n_1} \otimes \lambda^{n_2}$ to get $(n_1 + n_2) g_{n_1 + n_2}(\lambda) \le n_1 g_{n_1}(\lambda) + n_2 g_{n_2}(\lambda)$. Fekete's lemma then yields $g(\lambda) = \lim_{n \to \infty} g_n(\lambda) = \inf_{n \ge 1} g_n(\lambda)$.

For (1), suppose $r^n, \tilde{r}^n \in \Sigma^n$ differ only at coordinate $j$. Pick a state $\omega$ attaining $H(r^n)$. Write $B_{-j}$ for the output registers outside index $j$, and write $B_j, \tilde{B}_j$ for the $j$th output under $N_{r_j}$ and $N_{\tilde{r}_j}$. Since $\mathrm{Tr}_{B_j}$ and $\mathrm{Tr}_{\tilde{B}_j}$ produce the identical reduced state on $B_{-j}$,
\begin{equation}
  H(\tilde{r}^n) - H(r^n) \le S(B_{-j} \tilde{B}_j) - S(B_{-j} B_j) = S(\tilde{B}_j | B_{-j}) - S(B_j | B_{-j}) \le 2 \log d_B, \label{eq:3.7}
\end{equation}
because $|S(X|Y)| \le \log \dim X$ for every bipartite state. By symmetry, $|H(\tilde{r}^n) - H(r^n)| \le (2 \log d_B)\, d_{\mathrm{Ham}}(r^n, \tilde{r}^n)$ for all words, where $d_{\mathrm{Ham}}$ is the Hamming distance. Couple $(r_j, \tilde{r}_j)$ independently across $j = 1, \dots, n$ via an optimal coupling of $(\lambda, \lambda')$ with $\Pr(r_j \neq \tilde{r}_j) = d_{\mathrm{TV}}(\lambda, \lambda')$. This gives $|g_n(\lambda) - g_n(\lambda')| \le (2 \log d_B) d_{\mathrm{TV}}(\lambda, \lambda')$. Letting $n \to \infty$ gives the second inequality in \eqref{eq:3.5}.

For (2), we immediately have $g_n(\lambda) \ge h_*$ for every $\lambda$ and $n$, so $\inf_{\lambda \in \Delta_{\mathbb{Q}}(\Sigma)} g(\lambda) \ge h_*$. For the reverse bound, fix $\varepsilon > 0$ and pick $j \ge 1$ and $w \in \Sigma^j$ with $H(w)/j \le h_* + \varepsilon$. Let $\lambda \in \Delta_{\mathbb{Q}}(\Sigma)$ be the empirical histogram of $w$. For any $t \ge 1$, the $t$-fold concatenation $w^t \in \Sigma^{jt}$ has $H(w^t) \le t H(w)$ by subadditivity, and its empirical histogram is still $\lambda$. Let $R^{jt} \sim \lambda^{jt}$ be an i.i.d.\ random word of length $jt$, with empirical distribution $\hat{\lambda}_{jt}$. Because $H$ is invariant under permuting the $jt$ coordinates, some permutation $\pi$ of $[jt]$ makes $\pi(R^{jt})$ differ from $w^t$ in exactly $jt\, d_{\mathrm{TV}}(\hat{\lambda}_{jt}, \lambda)$ coordinates. Hence
\begin{equation}
  H(R^{jt}) = H(\pi(R^{jt})) \le H(w^t) + (2 \log d_B)\, jt\, d_{\mathrm{TV}}(\hat{\lambda}_{jt}, \lambda). \label{eq:3.8}
\end{equation}
Divide by $jt$ and take expectations to obtain $g_{jt}(\lambda) \le H(w)/j + (2\log d_B)\,\mathbb{E}[d_{\mathrm{TV}}(\hat{\lambda}_{jt}, \lambda)]$. By the law of large numbers, $\mathbb{E}[d_{\mathrm{TV}}(\hat{\lambda}_{jt}, \lambda)] \to 0$ as $t \to \infty$, so $g(\lambda) \le H(w)/j \le h_* + \varepsilon$. Since $\varepsilon > 0$ was arbitrary, \eqref{eq:3.6} holds. Finally, round any $\lambda' \in \Delta(\Sigma)$ to $\lambda \in \Delta_M(\Sigma)$ by setting $m_r = \lfloor M \lambda'(r) \rfloor$ and incrementing $M - \sum_r m_r < |\Sigma|$ coordinates by $1$. Then $\sum_r |\lambda'(r) - \lambda(r)| \le 2|\Sigma|/M$, so $d_{\mathrm{TV}}(\lambda', \lambda) \le |\Sigma|/M$, and \eqref{eq:3.5} gives $g(\lambda) \le g(\lambda') + (2\log d_B)|\Sigma|/M \le g(\lambda') + \eta$.
\end{proof}

\begin{proposition}[Exact blockwise identity $E_F(\rho_\lambda^{\otimes n})/n = g_n(\lambda)$]\label{prop:ef-gn}
Let $\lambda \in \Delta_M(\Sigma)$ have rational probabilities $\lambda(r) = m_r / M$ ($m_r \in \mathbb{Z}_{\ge 0}$, $\sum_r m_r = M$). Partition $\{1, \dots, M\}$ into bins of sizes $m_r$ (omitting letters with $m_r = 0$) to define a map $i \mapsto r(i) \in \Sigma$. Set $\mathcal{H}_C = \mathbb{C}^M$, and let $N_\lambda : \mathcal{L}(\mathcal{H}_C \otimes \mathcal{H}_A) \to \mathcal{L}(\mathcal{H}_B)$ be the real rational channel
\begin{equation}
  N_\lambda(|i\rangle\langle j| \otimes X) := \mathbf{1}_{i=j}\, N_{r(i)}(X), \label{eq:3.9}
\end{equation}
which measures the index in $C$, applies $N_{r(i)}$ on $A$, and discards $C$. Let $V_\lambda : \mathcal{H}_C \otimes \mathcal{H}_A \to \mathcal{H}_B \otimes \mathcal{H}_E$ be a real rational Stinespring isometry of $N_\lambda$ produced by Lemma~\ref{lem:rational-ops}(1), and set
\begin{equation}
  \rho_\lambda := V_\lambda \!\left(\frac{I_{CA}}{M d_A}\right)\! V_\lambda^t. \label{eq:3.10}
\end{equation}
Then $\rho_\lambda$ is a real rational normalized orthogonal projection of rank $M d_A$, and for every integer $n \ge 1$,
\begin{equation}
  \frac{1}{n} E_F(\rho_\lambda^{\otimes n}) = g_n(\lambda), \qquad E_C(\rho_\lambda) = g(\lambda). \label{eq:3.11}
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:rational-ops}(1) ensures that $\rho_\lambda$ is a real rational normalized projection of rank $M d_A$. Fix $n \ge 1$.

We first prove the lower bound $E_F(\rho_\lambda^{\otimes n}) \ge n g_n(\lambda)$. Let $\{(q_\alpha, |\psi_\alpha\rangle)\}$ be any finite pure-state ensemble with $\sum_\alpha q_\alpha |\psi_\alpha\rangle\langle\psi_\alpha| = \rho_\lambda^{\otimes n}$, discarding zero-weight terms so that $q_\alpha > 0$ for all $\alpha$. Every $|\psi_\alpha\rangle$ lies in $\operatorname{supp}(\rho_\lambda^{\otimes n}) = \operatorname{im}(V_\lambda^{\otimes n})$, and because $V_\lambda^{\otimes n}$ is an isometry, each $|\psi_\alpha\rangle$ has a unique unit preimage $|\phi_\alpha\rangle \in (\mathcal{H}_C \otimes \mathcal{H}_A)^{\otimes n}$ satisfying $|\psi_\alpha\rangle = V_\lambda^{\otimes n}|\phi_\alpha\rangle$. Pulling back gives
\begin{equation}
  \sum_\alpha q_\alpha |\phi_\alpha\rangle\langle\phi_\alpha| = \frac{I_{(CA)^n}}{(M d_A)^n}. \label{eq:3.12}
\end{equation}
Decompose $|\phi_\alpha\rangle$ in the computational basis $\{|i^n\rangle\}_{i^n \in [M]^n}$ of $\mathcal{H}_C^{\otimes n}$ as $|\phi_\alpha\rangle = \sum_{i^n} \sqrt{p_\alpha(i^n)} |i^n\rangle \otimes |\chi_{\alpha, i^n}\rangle$, where $|\chi_{\alpha, i^n}\rangle \in \mathcal{H}_A^{\otimes n}$ are unit vectors and $p_\alpha(i^n) = \langle \phi_\alpha | (|i^n\rangle\langle i^n| \otimes I_{A^n}) | \phi_\alpha \rangle$. Then
\begin{equation}
  \mathrm{Tr}_{E^n}(|\psi_\alpha\rangle\langle\psi_\alpha|) = N_\lambda^{\otimes n}(|\phi_\alpha\rangle\langle\phi_\alpha|) = \sum_{i^n \in [M]^n} p_\alpha(i^n) \Big(\bigotimes_{t=1}^n N_{r(i_t)}\Big)(|\chi_{\alpha, i^n}\rangle\langle\chi_{\alpha, i^n}|). \label{eq:3.13}
\end{equation}
By concavity of von Neumann entropy and \eqref{eq:3.1},
\begin{equation}
  S\big(\mathrm{Tr}_{E^n}(|\psi_\alpha\rangle\langle\psi_\alpha|)\big) \ge \sum_{i^n \in [M]^n} p_\alpha(i^n) H(r(i^n)). \label{eq:3.14}
\end{equation}
Take the inner product of \eqref{eq:3.12} with $|i^n\rangle\langle i^n| \otimes I_{A^n}$ to get $\sum_\alpha q_\alpha p_\alpha(i^n) = M^{-n}$ for every $i^n \in [M]^n$. Now average \eqref{eq:3.14} over $\alpha$ with weights $q_\alpha$:
\begin{equation}
  \sum_\alpha q_\alpha S\big(\mathrm{Tr}_{E^n}(|\psi_\alpha\rangle\langle\psi_\alpha|)\big) \ge \frac{1}{M^n} \sum_{i^n \in [M]^n} H(r(i^n)) = \mathbb{E}_{r^n \sim \lambda^n} [H(r^n)] = n g_n(\lambda). \label{eq:3.15}
\end{equation}
Minimizing over all pure-state ensembles gives $E_F(\rho_\lambda^{\otimes n}) \ge n g_n(\lambda)$.

For the reverse inequality $E_F(\rho_\lambda^{\otimes n}) \le n g_n(\lambda)$, choose for each $i^n \in [M]^n$ a pure state $|\omega_{i^n}\rangle \in \mathcal{H}_A^{\otimes n}$ attaining $H(r(i^n))$. Let $\mathcal{P}_{A^n}$ be the finite group of $n q_A$-qubit Pauli strings modulo global phase, of order $d_A^{2n}$. The uniform Pauli twirl depolarizes every state on $\mathcal{H}_A^{\otimes n}$ completely:
\begin{equation}
  \frac{1}{d_A^{2n}} \sum_{P \in \mathcal{P}_{A^n}} P |\omega_{i^n}\rangle\langle\omega_{i^n}| P^* = \frac{I_{A^n}}{d_A^n}. \label{eq:3.16}
\end{equation}
Consider the pure-state ensemble $\{ (M^{-n} d_A^{-2n}, \, V_\lambda^{\otimes n}(|i^n\rangle \otimes P|\omega_{i^n}\rangle)) \}_{i^n \in [M]^n, \, P \in \mathcal{P}_{A^n}}$. Its average density matrix equals
\begin{equation}
  V_\lambda^{\otimes n} \!\left(\frac{1}{M^n} \sum_{i^n} |i^n\rangle\langle i^n| \otimes \frac{I_{A^n}}{d_A^n}\right)\! (V_\lambda^{\otimes n})^t = V_\lambda^{\otimes n}\!\left(\frac{I_{(CA)^n}}{(M d_A)^n}\right)\! (V_\lambda^{\otimes n})^t = \rho_\lambda^{\otimes n}. \label{eq:3.17}
\end{equation}
By local-Pauli entropy invariance \eqref{eq:3.2}, the $B^n$-marginal of $V_\lambda^{\otimes n}(|i^n\rangle \otimes P|\omega_{i^n}\rangle)$ has entropy
\begin{equation}
  S\!\left(\Big(\bigotimes_{t=1}^n N_{r(i_t)}\Big)(P |\omega_{i^n}\rangle\langle\omega_{i^n}| P^*)\right) = S\!\left(\Big(\bigotimes_{t=1}^n N_{r(i_t)}\Big)(|\omega_{i^n}\rangle\langle\omega_{i^n}|)\right) = H(r(i^n)), \label{eq:3.18}
\end{equation}
independent of $P$. Average over $(i^n, P)$ to obtain $E_F(\rho_\lambda^{\otimes n}) \le M^{-n}\sum_{i^n} H(r(i^n)) = n g_n(\lambda)$. Both directions together prove $\frac{1}{n} E_F(\rho_\lambda^{\otimes n}) = g_n(\lambda)$ for every $n \ge 1$. Taking $n \to \infty$ with \cite[Theorem~1]{HHT01} yields $E_C(\rho_\lambda) = g(\lambda)$.
\end{proof}

Next we enforce maximally mixed marginals (preserving normalized projectors) and full rank for entanglement cost without changing $E_C$, or with arbitrarily small controlled error.

\begin{lemma}[Flat-marginal Pauli-key-exchange embedding preserving $E_C$]\label{lem:flat-embed}
Let $\rho_{AB}$ be any real rational bipartite state. Embed $\mathcal{H}_A$ and $\mathcal{H}_B$ locally into multi-qubit spaces $\mathcal{H}_{A_0}$ and $\mathcal{H}_{B_0}$ of dimensions $d_{A_0} = 2^{q_A}$ and $d_{B_0} = 2^{q_B}$, and extend $\rho_{AB}$ by zero to $\rho_0$ on $A_0 B_0$. Let $\{P_i\}_{i=1}^{d_{A_0}^2}$ and $\{Q_j\}_{j=1}^{d_{B_0}^2}$ be sets of real Pauli representatives (elements of $\{I, X, Z, XZ\}^{\otimes q}$, where $XZ = -iY$ is real orthogonal) spanning the Pauli groups modulo phase on $A_0$ and $B_0$. On $(A_0 J) : (B_0 I)$, where Alice holds $A_0 J$ ($\dim J = d_{B_0}^2$) and Bob holds $B_0 I$ ($\dim I = d_{A_0}^2$), define
\begin{equation}
  \rho_{\mathrm{flat}} := \frac{1}{d_{A_0}^2 d_{B_0}^2} \sum_{i=1}^{d_{A_0}^2} \sum_{j=1}^{d_{B_0}^2} (P_i \otimes Q_j)\rho_0 (P_i \otimes Q_j)^t \otimes |j\rangle\langle j|_J \otimes |i\rangle\langle i|_I. \label{eq:3.19}
\end{equation}
Then $\rho_{\mathrm{flat}}$ is a real rational bipartite state with both marginals maximally mixed, satisfies $E_C(\rho_{\mathrm{flat}}) = E_C(\rho_{AB})$, and is a normalized orthogonal projection whenever $\rho_{AB}$ is a normalized orthogonal projection.
\end{lemma}

\begin{proof}
Every $P_i$ and $Q_j$ is real orthogonal, so $\rho_{\mathrm{flat}}$ is real rational. Trace out $B_0 I$ to find
\begin{equation}
  \mathrm{Tr}_{B_0 I}(\rho_{\mathrm{flat}}) = \frac{1}{d_{B_0}^2} \sum_{j=1}^{d_{B_0}^2} \left(\frac{1}{d_{A_0}^2} \sum_{i=1}^{d_{A_0}^2} P_i \rho_{0, A_0} P_i^t\right) \otimes |j\rangle\langle j|_J = \frac{I_{A_0}}{d_{A_0}} \otimes \frac{I_J}{d_{B_0}^2}. \label{eq:3.20}
\end{equation}
Symmetrically, $\mathrm{Tr}_{A_0 J}(\rho_{\mathrm{flat}}) = (I_{B_0}/d_{B_0}) \otimes (I_I / d_{A_0}^2)$. The blocks indexed by $(i, j)$ sit on mutually orthogonal classical flag subspaces $|j\rangle_J \otimes |i\rangle_I$ with equal weights $(d_{A_0} d_{B_0})^{-2}$ and unitarily congruent nonzero spectra. Hence if $\rho_{AB}$ (and therefore $\rho_0$) is a normalized orthogonal projection, so is $\rho_{\mathrm{flat}}$.

Moreover, $\rho_{\mathrm{flat}}$ and $\rho_{AB}$ are reversibly interconvertible by exact one-copy LOCC. Starting from $\rho_{AB}$, Alice embeds into $A_0$ and Bob embeds into $B_0$. Alice samples uniform $i$, applies $P_i$, and sends $i$ classically to Bob, who stores $|i\rangle_I$; Bob samples uniform $j$, applies $Q_j$, and sends $j$ classically to Alice, who stores $|j\rangle_J$. In reverse, starting from $\rho_{\mathrm{flat}}$, Alice measures $J$ and sends $j$ to Bob, Bob measures $I$ and sends $i$ to Alice, they undo $P_i^t \otimes Q_j^t$, and both project back onto $\mathcal{H}_A \otimes \mathcal{H}_B$. Composing asymptotic LOCC preparation protocols gives $E_C(\rho_{\mathrm{flat}}) = E_C(\rho_{AB})$ directly, without invoking additivity across classical flags.
\end{proof}

\begin{lemma}[Full-rank white-noise perturbation for $E_C$]\label{lem:full-rank}
Let $\rho_{\mathrm{flat}}$ be a real rational bipartite state on $\mathcal{H}_{A'} \otimes \mathcal{H}_{B'}$ with flat marginals and dimensions $d_{A'}, d_{B'}$, and set $d_{\min} := \min(d_{A'}, d_{B'})$. For any rational $t \in (0, 1)$, the mixture
\begin{equation}
  \rho_{\mathrm{full}, t} := (1 - t)\rho_{\mathrm{flat}} + t \frac{I_{A' B'}}{d_{A'} d_{B'}} \label{eq:3.21}
\end{equation}
is a full-rank real rational state with both marginals maximally mixed, and satisfies
\begin{equation}
  \big|E_C(\rho_{\mathrm{full}, t}) - E_C(\rho_{\mathrm{flat}})\big| \le 2 u \log d_{\min} + (1 + u) h_2\!\left(\frac{u}{1 + u}\right), \qquad u := \sqrt{t(2 - t)}. \label{eq:3.22}
\end{equation}
In particular, for any prescribed rational $\eta > 0$, an algorithm computes a rational $t \in (0, 1)$ making the right-hand side of \eqref{eq:3.22} strictly less than $\eta$.
\end{lemma}

\begin{proof}
Full rank, real rationality, and flat marginals are immediate from \eqref{eq:3.21}. The trace distance obeys
\begin{equation}
  \frac{1}{2}\left\|\rho_{\mathrm{full}, t} - \rho_{\mathrm{flat}}\right\|_1 = \frac{t}{2}\left\|\frac{I_{A' B'}}{d_{A'} d_{B'}} - \rho_{\mathrm{flat}}\right\|_1 \le \frac{t}{2}(1 + 1) = t. \label{eq:3.23}
\end{equation}
Winter's uniform continuity bound for entanglement cost \cite[Corollary~4, p.~3]{Win16} with $\varepsilon = t$ and $u = \sqrt{t(2 - t)}$ gives \eqref{eq:3.22} verbatim. The right-hand side is computable and vanishes as $t \downarrow 0$, so testing $t = 2^{-k}$ ($k = 1, 2, \dots$) with certified rational upper bounds on $\log$ halts with a rational $t$ giving error strictly below $\eta$.
\end{proof}

\section{Exact Block-Level Sharing Reduction to One-Way Rates}\label{sec:sharing}

We now prove Theorem~\ref{thm:sharing}, which converts entanglement of formation $e_n = \frac{1}{n} E_F(\rho_{BE}^{\otimes n})$ into all three one-way functionals $D_n, K_n, J_n$ simultaneously at every blocklength $n$, paired with a continuity-free Bob-depolarization bound.

\subsection{Proof of the Sharing Sandwich \texorpdfstring{\eqref{eq:1.12}--\eqref{eq:1.13}}{(1.12)--(1.13)}}

Let $\rho_{BE}$ be any bipartite state and $|\phi\rangle_{RBE}$ any purification of $\rho_{BE}$. Embed $\mathcal{H}_E$ into a register of $b' \ge 1$ qubits, and fix $L \ge 2$, $m = 2L + 1$, and $s = 2L b'$. Introduce an auxiliary $s$-qubit register $K$ maximally entangled with an identical $s$-qubit register $K'$ held by Alice, in the pure state $|\Phi_{K'K}\rangle = 2^{-s/2} \sum_{x \in \{0,1\}^s} |x\rangle_{K'} |x\rangle_K$.

Apply the flagged real-Clifford secret-sharing map of \cite[Section~II.A, pp.~4--5]{Wan26c} to the $m b'$-qubit register $EK$. Independently sample a uniform element $U$ of the $s$-qubit real Clifford group on $K$ and a uniform omission index $j \in \{0, \dots, m-1\}$. Apply $U$ to $K$, then apply the computational-basis permutation encoder $W$ mapping $(x, k_1, \dots, k_{m-1}) \mapsto (x + k_1, \dots, x + k_{m-1}, x + \sum_{i=1}^{m-1} k_i)$ over $\mathbb{F}_2^{b'}$. Write $W_U := W(I_E \otimes U)$, which splits $EK$ into $m$ shares of $b'$ qubits each. Send the $m - 1 = 2L$ retained shares (register $Y_{\mathrm{ret}}$, of $s = 2L b'$ qubits) and a classical flag register $F$ recording $(U, j)$ to Bob. Send $B$, the single omitted share $G_0$, and a coherent copy $F'$ of the flag to Eve. Alice holds $A_{\mathrm{sh}} := R K'$, and Bob holds $B_{\mathrm{sh}} := Y_{\mathrm{ret}} F$. Tracing out Eve ($B G_0 F'$) defines the bipartite state $\eta_L(\rho)$ on $A_{\mathrm{sh}} : B_{\mathrm{sh}}$.

We verify real rationality and flat marginals first. Suppose $|\phi\rangle\langle\phi|_{RBE}$ is real rational and $\mathcal{H}_E$ is embedded into $b'$ qubits by a real rational isometry (such as computational-basis zero-padding). Then $|\Phi_{K'K}\rangle\langle\Phi_{K'K}|$ is real rational, every real Clifford conjugation preserves real rationality by Lemma~\ref{lem:rational-ops}(3), the permutation encoder $W$ is real rational, and the flag weights are uniform rationals. Tracing out Eve ($B G_0 F'$) dephases $F$ into a uniform classical mixture of real rational blocks, so $\eta_L(\rho)$ is real rational. For Bob's marginal, before encoding and conditioned on $(U, j)$, the state on $EK$ is $\rho_E \otimes (I_K / 2^s)$ independently of $F$. As shown in \cite[proof of Proposition~2, p.~5]{Wan26c}, since $K$ is maximally mixed, tracing out $G_0$ kills every nonidentity Pauli term on $E$ term by term and leaves $Y_{\mathrm{ret}}$ maximally mixed ($I_{Y_{\mathrm{ret}}}/2^s$) for every flag $(U, j)$. Because $(U, j)$ is uniform, Bob's marginal $\mathrm{Tr}_{A_{\mathrm{sh}}}(\eta_L) = (I_{Y_{\mathrm{ret}}}/2^s) \otimes (I_F/|F|)$ is always maximally mixed. Alice's marginal is $\mathrm{Tr}_{B_{\mathrm{sh}}}(\eta_L) = \rho_R \otimes (I_{K'}/2^s)$, which is maximally mixed whenever $\rho_R = I_R / d_R$.

Fix $n \ge 1$ and write $e_n = \frac{1}{n} E_F(\rho_{BE}^{\otimes n})$ and $a = (m - 2)b' = (2L - 1)b'$. We prove the four inequalities in \eqref{eq:1.12} in order.

\medskip\noindent\textbf{Step 1: Lower bound $D_n(\eta_L(\rho)) \ge a - e_n$.}
Pick a pure-state ensemble $\{(p_x, |\psi_x\rangle_{B^n E^n})\}_{x=1}^M$ of $\rho_{BE}^{\otimes n}$ attaining $E_F(\rho_{BE}^{\otimes n}) = \sum_x p_x S(\mathrm{Tr}_{E^n}|\psi_x\rangle\langle\psi_x|) = n e_n$, with $p_x > 0$ for all $x$. Apply Carath\'eodory's theorem on the support of $\rho_{BE}^{\otimes n}$ (which has rank $h \le d_R^n$) together with the entropy objective coordinate as in Lemma~\ref{lem:finite-block-comp}; this lets us choose $M \le h^2 + 1 \le d_R^{2n} + 1$. Including the null outcome $Q_0$ below, the instrument has $M + 1 \le d_R^{2n} + 2 \le (d_R 2^s)^{2n} = (\dim A_{\mathrm{sh}})^{2n}$ outcomes (since $s = 2Lb' \ge 4$), meeting the cardinality bound in \eqref{eq:1.4} directly without restricting the purification.

We build an explicit Alice-side steering POVM $\{Q_x\}_{x=0}^M$ on $R^n$ that steers $\phi_{RBE}^{\otimes n}$ to this ensemble. Let $\Psi$ be the matrix whose columns are $\sqrt{p_x}|\psi_x\rangle_{B^n E^n}$ (rows indexed by $B^n E^n$, columns by $x \in [M]$), and let $\Phi$ be the coefficient matrix of $|\phi\rangle_{RBE}^{\otimes n} = \sum_{r, w} \Phi_{w, r} |r\rangle_{R^n} |w\rangle_{B^n E^n}$ (rows indexed by $B^n E^n$, columns by $R^n$). Then $\Psi \Psi^* = \rho_{BE}^{\otimes n} = \Phi \Phi^*$. Set $C := \Phi^+ \Psi$, where $\Phi^+$ is the Moore--Penrose pseudoinverse of $\Phi$. Because $\operatorname{im}(\Psi) \subseteq \operatorname{im}(\Phi)$, we have $\Phi C = \Psi$. Since $\Phi^*\Phi$ and $\Phi\Phi^*$ share the same nonzero spectrum,
\begin{equation}
  C C^* = \Phi^+ \Psi \Psi^* (\Phi^+)^* = \Phi^+ \Phi \Phi^* (\Phi^+)^* = \Pi_{\operatorname{im}(\Phi^*)}, \label{eq:4.1}
\end{equation}
where $\Pi_{\operatorname{im}(\Phi^*)}$ is the orthogonal projector onto $\operatorname{im}(\Phi^*) = \operatorname{supp}(\rho_{R^n}^t) \subseteq \mathcal{H}_{R^n}$. Define rank-one operators $Q_x := \overline{C_{\bullet x}}\overline{C_{\bullet x}}^*$ on $\mathcal{H}_{R^n}$ for $1 \le x \le M$. Then $\sum_{x=1}^M Q_x = \overline{C C^*} = \overline{\Pi_{\operatorname{im}(\Phi^*)}} = \Pi_{\operatorname{supp}(\rho_{R^n})}$. Set $Q_0 := I_{R^n} - \overline{\Pi_{\operatorname{im}(\Phi^*)}}$. This gives an exact POVM $\sum_{x=0}^M Q_x = I_{R^n}$ whose outcome $0$ has probability $0$ on $|\phi\rangle^{\otimes n}$. On each outcome $x \ge 1$, the unnormalized post-measurement state on $B^n E^n$ is
\begin{equation}
  \langle \overline{C_{\bullet x}} |_{R^n} |\phi\rangle^{\otimes n} = \Phi C_{\bullet x} = \Psi_{\bullet x} = \sqrt{p_x} |\psi_x\rangle_{B^n E^n}. \label{eq:4.2}
\end{equation}

Let Alice apply the one-Kraus-operator instrument $\mathcal{T}_x(\cdot) = (Q_x^{1/2} \otimes I_{K'^n})(\cdot)(Q_x^{1/2} \otimes I_{K'^n})$ on $R^n K'^n$, leaving $K'^n$ untouched. Because this instrument acts on $R^n$ and commutes with the sharing map on $E^n K^n$, outcome $x \ge 1$ occurs with probability $p_x$, and the conditional post-measurement state before sharing is $|\psi_x\rangle_{B^n E^n} \otimes |\Phi_{K'K}\rangle^{\otimes n}$. This state is pure across $K'^n : B^n E^n K^n$, with $R^n$ decoupled in a pure state.

Fix any flag value $f^n = (U^n, j^n)$ and outcome $x \ge 1$. Tracing out $K'^n$ leaves the product state $|\psi_x\rangle\langle\psi_x|_{B^n E^n} \otimes (I_{K^n}/2^{ns})$ on $B^n E^n K^n$, where $K^n$ is maximally mixed and independent of $B^n E^n$. Apply the Pauli-elimination observation of \cite[proof of Proposition~2, p.~5]{Wan26c} to this marginal (with reference $B^n$ alone). First, the retained shares $Y_{\mathrm{ret}}^n$ are maximally mixed, so $S(Y_{\mathrm{ret}}^n | F^n = f^n, x) = ns = 2 n L b'$. Second, the omitted shares $G_0^n$ are maximally mixed and independent of $B^n$, so $S(B^n G_0^n | F^n = f^n, x) = n b' + S(\mathrm{Tr}_{E^n} |\psi_x\rangle\langle\psi_x|)$. At fixed $(f^n, x)$, the post-encoding joint state on $A_{\mathrm{sh}}^n Y_{\mathrm{ret}}^n B^n G_0^n$ is pure because $R^n$ is pure and $W_{U^n}$ is an isometry. Complementary marginals therefore have equal entropy:
\begin{equation}
  S(A_{\mathrm{sh}}^n Y_{\mathrm{ret}}^n \mid F^n = f^n, x) = S(B^n G_0^n \mid F^n = f^n, x) = n b' + S(\mathrm{Tr}_{E^n} |\psi_x\rangle\langle\psi_x|). \label{eq:4.3}
\end{equation}
Since $F^n$ is classical and independent of $x$, its entropy $H(F^n)$ cancels identically in $I_c(A_{\mathrm{sh}}^n \rangle Y_{\mathrm{ret}}^n F^n) = S(Y_{\mathrm{ret}}^n | F^n) - S(A_{\mathrm{sh}}^n Y_{\mathrm{ret}}^n | F^n)$. For each outcome $x$,
\begin{equation}
  I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_x} = 2 n L b' - n b' - S(\mathrm{Tr}_{E^n} |\psi_x\rangle\langle\psi_x|) = n(2L - 1)b' - S(\mathrm{Tr}_{E^n} |\psi_x\rangle\langle\psi_x|). \label{eq:4.4}
\end{equation}
We average \eqref{eq:4.4} over $x$ with weights $p_x$ and divide by $n$:
\begin{equation}
  D_n(\eta_L(\rho)) \ge \frac{1}{n} \sum_{x=1}^M p_x I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_x} = (2L - 1)b' - e_n = a - e_n. \label{eq:4.5}
\end{equation}

\medskip\noindent\textbf{Step 2: Hierarchy $D_n(\sigma) \le K_n(\sigma) \le J_n(\sigma)$ for every bipartite state $\sigma_{AB}$.}
This follows directly from the one-block definitions \eqref{eq:1.4}, \eqref{eq:1.6}, and \eqref{eq:1.8}. Let $|\Psi_1\rangle_{ABE}$ purify $\sigma_{AB}$, so $|\Psi_n\rangle := |\Psi_1\rangle^{\otimes n}$ purifies $\sigma_{AB}^{\otimes n}$. Let $\mathcal{T} = \{A_t\}_{t=1}^L$ be a one-Kraus-operator instrument on $A^n$ attaining $D^{(1)}(\sigma^{\otimes n}) = \sum_{t : \lambda_t > 0} \lambda_t I_c(A^n \rangle B^n)_{\sigma_t}$. For each $t$ with $\lambda_t > 0$, the post-measurement state $|\Psi_{n,t}\rangle_{A^n B^n E^n} = \lambda_t^{-1/2}(A_t \otimes I_{B^n E^n})|\Psi_n\rangle$ is pure. Measure $A^n$ in an orthonormal eigenbasis $\{|u_{t,y}\rangle\}_y$ of $\mathrm{Tr}_{B^n E^n}|\Psi_{n,t}\rangle\langle\Psi_{n,t}|$; for any $t$ with $\lambda_t = 0$, take any orthonormal basis of $A^n$. This defines the refined POVM $Q_{t,y} := A_t^* |u_{t,y}\rangle\langle u_{t,y}| A_t$ on $A^n$ with classical outcome $X = (T, Y)$ and deterministic public variable $T$. Conditioned on $X = (t, y)$ (with positive probability), the state on $B^n E^n$ is pure, so $S(B^n | X = (t,y)) = S(E^n | X = (t,y))$. Conditioned on $T = t$ alone ($\lambda_t > 0$), purity of $|\Psi_{n,t}\rangle$ gives $S(E^n | T = t) = S(A^n B^n)_{\sigma_t}$. Hence
\begin{equation}
\begin{aligned}
  I(X : B^n \mid T) - I(X : E^n \mid T)
  &= S(B^n \mid T) - S(E^n \mid T) \\
  &= \sum_{t : \lambda_t > 0} \lambda_t \big[S(B^n)_{\sigma_t} - S(A^n B^n)_{\sigma_t}\big] = D^{(1)}(\sigma^{\otimes n}).
\end{aligned} \label{eq:4.6}
\end{equation}
Thus $D_n(\sigma) \le K_n(\sigma)$. Next, pick a POVM $Q = \{Q_x\}$ on $A^n$ and channel $T|X$ attaining $K^{(1)}(\Psi_1^{\otimes n})$. Nonnegativity of conditional mutual information $I(X : E^n \mid T) \ge 0$ and the chain rule give
\begin{equation}
  I(X : B^n \mid T) - I(X : E^n \mid T) \le I(X : B^n \mid T) \le I(X T : B^n). \label{eq:4.7}
\end{equation}
Realizing $(X, T)$ as the single POVM $\{ p(t|x) Q_x \}_{x,t}$ on $A^n$ shows $I(X T : B^n) \le J^{(1)}(\sigma^{\otimes n})$, so $K_n(\sigma) \le J_n(\sigma)$.

\medskip\noindent\textbf{Step 3: Upper bound $J_n(\eta_L(\rho)) \le a - e_n + (e_n + 1)/L$.}
Let $Q = \{Q_x\}$ be any POVM on Alice's system $A_{\mathrm{sh}}^n = R^n K'^n$. Refining each $Q_x$ into its spectral rank-one components can only increase $I(X : B_{\mathrm{sh}}^n)$ by data processing, so we assume every $Q_x$ has rank one. Because $F^n$ is independent of $X$ and $\dim Y_{\mathrm{ret}}^n = 2^{ns}$ ($s = 2L b'$),
\begin{equation}
  I(X : Y_{\mathrm{ret}}^n F^n) = I(X : Y_{\mathrm{ret}}^n \mid F^n) = S(Y_{\mathrm{ret}}^n \mid F^n) - S(Y_{\mathrm{ret}}^n \mid F^n X) \le n s - \sum_x p_x S(Y_{\mathrm{ret}}^n \mid F^n, X = x). \label{eq:4.8}
\end{equation}

Fix any outcome $x$ with $p_x > 0$. Because $Q_x$ has rank one on $R^n K'^n$, the conditional state on $B^n E^n K^n$ right before sharing is a pure state $|\psi_x\rangle_{B^n E^n K^n}$, independent of $F^n = (U^n, j^n)$. Write $\tau_{x, B^n E^n} := \mathrm{Tr}_{K^n}(|\psi_x\rangle\langle\psi_x|)$ and $\tau_{x, B^n} := \mathrm{Tr}_{E^n K^n}(|\psi_x\rangle\langle\psi_x|)$.

For fixed unitaries $U^n$ and omissions $j^n = (j_1, \dots, j_n) \in \{0, \dots, m-1\}^n$, follow \cite[proof of Proposition~2, pp.~5--6]{Wan26c}: let $G_t$ ($0 \le t < L$) collect share $j_i + t \pmod m$ at copy $i$, and let $T$ collect the remaining $L + 1$ shares at each copy. Since $W_{U^n}$ is an isometry on $E^n K^n$ acting trivially on $B^n$, the post-encoding joint state on $B^n G_0 \cdots G_{L-1} T$ is pure. By the chain rule, strong subadditivity (dropping earlier groups from the conditioning sets), and purity of $B^n G_0 \cdots G_{L-1} T$,
\begin{equation}
  \sum_{t=0}^{L-1} S(B^n G_t) \ge (L - 1) S(B^n) + S(B^n G_0 \cdots G_{L-1}) = (L - 1) S(\tau_{x, B^n}) + S(\sigma_{x, T}), \label{eq:4.9}
\end{equation}
where $\sigma_{x, T}$ is the reduced state on $T$. Notice that we keep the actual reference entropy $S(\tau_{x, B^n})$ instead of replacing it by an unconstrained minimum. Because $Y_{\mathrm{ret}}^n$ complements $B^n G_0$ inside the pure state on $B^n G_0 Y_{\mathrm{ret}}^n$, we have $S(Y_{\mathrm{ret}}^n) = S(B^n G_0)$. As $j^n$ varies uniformly over $\{0, \dots, m-1\}^n$, shifting $j^n \mapsto j^n + (t, \dots, t) \pmod m$ maps $G_0$ to $G_t$ without altering the pre-routing state, so every term in \eqref{eq:4.9} has the same expectation over $j^n$. Next, fix $j^n$; this fixes the subset $T$ of $L + 1$ shares per copy independently of $U^n$. Because $s = 2Lb' \ge 4b'$ ($L \ge 2$), the purity bound of \cite[Proposition~2, pp.~5--6]{Wan26c} applies to any joint state on $(EK)^n$ and gives
\begin{equation}
  \mathbb{E}_{U^n} S(\sigma_{x, T}) \ge n L b' - n. \label{eq:4.10}
\end{equation}
Divide \eqref{eq:4.9} by $L$ and average over $(U^n, j^n)$:
\begin{equation}
  S(Y_{\mathrm{ret}}^n \mid F^n, X = x) = \frac{1}{L} \sum_{t=0}^{L-1} \mathbb{E}_{U^n, j^n} S(B^n G_t) \ge n b' + \left(1 - \frac{1}{L}\right) S(\tau_{x, B^n}) - \frac{n}{L}. \label{eq:4.11}
\end{equation}

Now average \eqref{eq:4.11} over $x$ with weights $p_x$. Before Alice's measurement, the $(BE)^n$-marginal of $|\phi\rangle_{RBE}^{\otimes n} \otimes |\Phi_{K'K}\rangle^{\otimes n}$ is $\rho_{BE}^{\otimes n}$, so $\sum_x p_x \tau_{x, B^n E^n} = \rho_{BE}^{\otimes n}$. Decompose each state $\tau_{x, B^n E^n} = \sum_y q_{y|x} |\varphi_{x,y}\rangle\langle\varphi_{x,y}|$ into pure states on $B^n E^n$. By concavity of von Neumann entropy on $B^n$,
\begin{equation}
  \sum_x p_x S(\tau_{x, B^n}) \ge \sum_{x, y} p_x q_{y|x} S\!\left(\mathrm{Tr}_{E^n} |\varphi_{x,y}\rangle\langle\varphi_{x,y}|\right) \ge E_F(\rho_{BE}^{\otimes n}) = n e_n, \label{eq:4.12}
\end{equation}
since $\{(p_x q_{y|x}, |\varphi_{x,y}\rangle)\}$ is a pure-state ensemble of $\rho_{BE}^{\otimes n}$. Substitute \eqref{eq:4.11} and \eqref{eq:4.12} into \eqref{eq:4.8} and recall $s = 2L b'$ and $a = (2L - 1)b'$:
\begin{equation}
  \frac{1}{n} I(X : Y_{\mathrm{ret}}^n F^n) \le 2 L b' - b' - \left(1 - \frac{1}{L}\right) e_n + \frac{1}{L} = a - e_n + \frac{e_n + 1}{L}. \label{eq:4.13}
\end{equation}
Maximizing over $Q$ gives $J_n(\eta_L(\rho)) \le a - e_n + (e_n + 1)/L$, which proves \eqref{eq:1.12}. Letting $n \to \infty$ gives \eqref{eq:1.13}.

\subsection{Continuity-Free Full-Rank Bob Depolarization (Proof of \texorpdfstring{\eqref{eq:1.14}}{(1.14)})}

Let $\eta = \eta_L(\rho)$ on $A_{\mathrm{sh}} : B_{\mathrm{sh}}$ with $d_{\mathrm{Bob}} = \dim B_{\mathrm{sh}} = 2^s |F|$. For any rational $t \in (0, 1)$, let $\mathcal{D}_t(X) := (1 - t) X + t (\mathrm{Tr}\, X) I_{B_{\mathrm{sh}}} / d_{\mathrm{Bob}}$ be the depolarizing channel on Bob's complete register $B_{\mathrm{sh}}$, and put $\eta_{L,t}(\rho) := (\mathrm{id}_{A_{\mathrm{sh}}} \otimes \mathcal{D}_t)(\eta_L(\rho))$.

Bob's marginal of $\eta_{L,t}(\rho)$ stays maximally mixed, and Alice's marginal $\rho_R \otimes (I_{K'}/2^s)$ is unchanged. Whenever $\eta_L(\rho)$ is real rational, so is $\eta_{L,t}(\rho)$. Whenever $\rho_R \succ 0$ has full rank on $\mathcal{H}_R$ (in particular, when $\rho_R = I_R/d_R$),
\begin{equation}
  \eta_{L,t}(\rho) = (1 - t)\eta_L(\rho) + t \left(\rho_R \otimes \frac{I_{K'}}{2^s} \otimes \frac{I_{B_{\mathrm{sh}}}}{d_{\mathrm{Bob}}}\right) \succeq t \left(\rho_R \otimes \frac{I_{K'}}{2^s} \otimes \frac{I_{B_{\mathrm{sh}}}}{d_{\mathrm{Bob}}}\right) \succ 0. \label{eq:4.14}
\end{equation}
Hence $\eta_{L,t}(\rho)$ has full rank, and both marginals are maximally mixed when $\rho_R = I_R/d_R$.

For the upper bound in \eqref{eq:1.14}, applying $\mathcal{D}_t^{\otimes n}$ locally on Bob's side cannot increase the Holevo information $I(X : B_{\mathrm{sh}}^n)$ for any Alice POVM by data processing. Thus $J_n(\eta_{L,t}(\rho)) \le J_n(\eta_L(\rho)) \le a - e_n + (e_n + 1)/L$ for every $n \ge 1$.

For the lower bound in \eqref{eq:1.14}, fix $n \ge 1$ and apply the same Alice steering instrument $\mathcal{T} = \{\mathcal{T}_x\}$ from Step~1 to $\eta_{L,t}(\rho)^{\otimes n}$. Because $\mathcal{T}$ acts on Alice's side and commutes with $\mathcal{D}_t^{\otimes n}$ on Bob's side, the outcome probabilities $p_x$ do not change. On each outcome $x$, the post-measurement state is $(\mathrm{id}_{A_{\mathrm{sh}}^n} \otimes \mathcal{D}_t^{\otimes n})(\sigma_x)$, where $\sigma_x$ is the corresponding post-measurement state of $\eta_L(\rho)^{\otimes n}$ obeying $\sum_x p_x I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_x} = n(a - e_n)$.

Expand $\mathcal{D}_t^{\otimes n}(\sigma_x) = \sum_{S \subseteq [n]} t^{|S|} (1 - t)^{n - |S|} \sigma_{x, S}$, where $\sigma_{x, S} := \mathrm{Tr}_{B_S}(\sigma_x) \otimes (I_{B_S} / d_{\mathrm{Bob}}^{|S|})$ replaces Bob's copies in $S$ by independent maximally mixed states. For each fixed $S \subseteq [n]$, since $B_S$ is decoupled and maximally mixed in $\sigma_{x, S}$, we have $I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_{x, S}} = I_c(A_{\mathrm{sh}}^n \rangle B_{S^c})_{\sigma_x}$. The exact drop in coherent information is therefore
\begin{equation}
  I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_x} - I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_{x, S}}
  = S(A_{\mathrm{sh}}^n \mid B_{S^c})_{\sigma_x} - S(A_{\mathrm{sh}}^n \mid B_{S^c} B_S)_{\sigma_x}
  = I(A_{\mathrm{sh}}^n : B_S \mid B_{S^c})_{\sigma_x}. \label{eq:4.15}
\end{equation}
Notice that $I(A_{\mathrm{sh}}^n : B_S \mid B_{S^c})_{\sigma_x} = S(B_S \mid B_{S^c})_{\sigma_x} - S(B_S \mid A_{\mathrm{sh}}^n B_{S^c})_{\sigma_x} \le 2 |S| \log d_{\mathrm{Bob}}$. Introduce a classical register $Z$ recording the random subset $S \subseteq [n]$, which has $\mathbb{E}[|S|] = n t$ and $H(Z) = n h_2(t)$. For the flagged state $\tilde{\sigma}_x = \sum_S \Pr(S) \sigma_{x, S} \otimes |S\rangle\langle S|_Z$,
\begin{equation}
  I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n Z)_{\tilde{\sigma}_x} = \sum_{S \subseteq [n]} \Pr(S)\, I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_{x, S}} \ge I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\sigma_x} - 2 n t \log d_{\mathrm{Bob}}. \label{eq:4.16}
\end{equation}
Discarding the classical register $Z$ lowers coherent information by
\begin{equation}
  I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n Z)_{\tilde{\sigma}_x} - I_c(A_{\mathrm{sh}}^n \rangle B_{\mathrm{sh}}^n)_{\mathcal{D}_t^{\otimes n}(\sigma_x)}
  = I(A_{\mathrm{sh}}^n : Z \mid B_{\mathrm{sh}}^n)_{\tilde{\sigma}_x} \le H(Z) = n h_2(t), \label{eq:4.17}
\end{equation}
where we used $S(Z \mid B_{\mathrm{sh}}^n) \le H(Z)$ and $S(Z \mid A_{\mathrm{sh}}^n B_{\mathrm{sh}}^n) \ge 0$ for classical $Z$. Combine \eqref{eq:4.16} and \eqref{eq:4.17}, average over $x$ with weights $p_x$, and divide by $n$:
\begin{equation}
  D_n(\eta_{L,t}(\rho)) \ge a - e_n - 2 t \log d_{\mathrm{Bob}} - h_2(t). \label{eq:4.18}
\end{equation}
This holds simultaneously for every $n \ge 1$ without any asymptotic continuity theorem for $D_\to$. Together with $D_n \le K_n \le J_n$, this completes the proof of Theorem~\ref{thm:sharing}. \qed

\section{The Linear Fixed-Point Test and Exact Local-Pauli Invariance}\label{sec:linear-fpt}

We now construct the labeled channel family $\{N_r\}_{r \in \Sigma}$ of Theorem~\ref{thm:linear-fpt} by modifying the channel construction of Wang \cite[Sections~III--VII]{Wan26c}, importing \cite[Lemmas~3, 4, 10, and~11 and Eqs.~(1), (5), and~(8)--(12)]{Wan26c} directly as established inputs. The main conceptual obstacle in passing from channel capacities to state entanglement cost lies in Wang's final fixed-point test \cite[Section~VI.D and Section~VII, Eq.~(17)]{Wan26c}. That test explicitly checks whether two raw payload symbols $X_i, Y_i$ are equal ($E_i = \mathbf{1}\{X_i = Y_i\}$). Because an arbitrary input Pauli shifts $X_i$ and $Y_i$ independently, value equality is not covariant under independent local translations, so Wang's channel does not satisfy the local-Pauli entropy invariance needed for the Pauli-twirling step \eqref{eq:3.16}--\eqref{eq:3.18}. We resolve this completely by replacing value-sensitive equality testing with a \emph{guessed fixed-point label} $r$, evaluated purely by linear XOR differences and calibrated erasures (Figure~\ref{fig:pipeline}).

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_linear_fixed_point_pipeline.pdf}
  \caption{End-to-end effective reduction architecture from the halting problem to the five bipartite state rates, together with the $2 \times 2$ mean net-loss table of the linear fixed-point test (Lemma~\ref{lem:pauli-inv} and Section~\ref{sec:linear-fpt}). Every correct label guess has isolated repaired net loss $0$, whereas every wrong guess pays at least $1/12$ in units of $b$ bits while keeping every output operation affine over $\mathbb{F}_2$.}
  \label{fig:pipeline}
\end{figure}

\subsection{Construction of the Labeled Channel Family \texorpdfstring{$\{N_r\}_{r \in \Sigma}$}{\{N\_r\}}}

Let $T$ be a finite-action subgroup test as in \cite[Section~III, pp.~7--8]{Wan26c} (originating from \cite[Theorems~7.3--7.4, Corollary~7.5]{BCLV24}, \cite[Theorems~1.1 and~2.31]{BCV24}, and \cite[Theorem~8]{LTV25}). After merging duplicate words and hardwiring the empty-word fixed-point bit, let $R_{\mathrm{rep}} \subseteq [k]$ be the set of representative types in the typed occurrence graph of $T$ (if $R_{\mathrm{rep}} = \emptyset$, take the singleton alphabet $\Sigma = \{\emptyset\}$). Here $k$ is the total number of types and $\Delta_0 = 1 + \max\{\text{in-degree}, \text{out-degree}\}$ is the incidence bound of \cite[Section~III, p.~8]{Wan26c}. A \emph{site label} is a binary vector $r = (r_s)_{s \in R_{\mathrm{rep}}} \in \Sigma := \{0, 1\}^{|R_{\mathrm{rep}}|}$, where $r_s = 1$ guesses that representative type $s$ is a fixed point at the site and $r_s = 0$ guesses that it is moved. The subgroup test $T$ evaluates on any bit pattern $r \in \Sigma$ to a rational acceptance probability $T(r) \in [0, 1] \cap \mathbb{Q}$.

Fix an integer $\ell \ge 10$ and set Wang's parameters \cite[Sections~V.A and~VI, pp.~15, 18--20]{Wan26c}:
\begin{equation}
  p = \frac{1}{\ell}, \qquad q = p^5, \qquad z = q^2 = p^{10}, \qquad b = \frac{2}{z^4} = 2\ell^{40}, \qquad \tau = p b z^3 = 2\ell^9, \label{eq:5.1}
\end{equation}
\begin{equation}
  \theta = \frac{4}{5}, \qquad a = u = \frac{p 2^{-60}}{5}, \qquad \mu = a + \frac{u}{2}, \qquad \delta_s = \frac{p^3 s}{k} \quad (s \in [k]), \label{eq:5.2}
\end{equation}
and
\begin{equation}
  x_* = \theta + a + \frac{u}{2} = \frac{4}{5} + \frac{3a}{2}, \qquad y_* = p, \qquad x_s = x_* - a\delta_s, \qquad y_s = p(1 - \delta_s), \qquad \gamma_s = 1 - x_s - y_s. \label{eq:5.3}
\end{equation}
Here we follow the notation $a$ of \cite[Section~V.A]{Wan26c} for the raw first-port activation probability, distinct from the sharing shift $(2L - 1)b'$ of Section~\ref{sec:sharing}. Notice that $b z^4 = 2$. For all $\ell \ge 10$ we have $x_s \in (\frac{4}{5}, \frac{4}{5} + \frac{3a}{2}]$, $y_s \in (0, \frac{1}{10}]$, and
\begin{equation}
  (1 - y_s)(1 - x_s) < 1 - \frac{4}{5} = \frac{1}{5}, \qquad \gamma_s = 1 - x_s - y_s \ge \frac{1}{10} - \frac{3a}{2} > \frac{1}{12} \label{eq:5.4}
\end{equation}
(see \cite[Section~VI.A, p.~19; Eq.~(14), p.~21]{Wan26c}). We call $\ell$ \emph{admissible} if $\Delta_0 q \le a/2$, which holds for all large $\ell$ because $q/a = 5 \cdot 2^{60} p^4$.

At a single site, the input space $\mathcal{H}_A$ consists of $k$ pairs of ports $(A_s, B_s)_{s=1}^k$, each having $d_{\mathrm{port}} = 119 b$ qubits, so $\mathcal{H}_A$ has $2 k d_{\mathrm{port}}$ qubits. For each label $r \in \Sigma$, define $N_r$ identically to \cite[Sections~IV--VI.C, pp.~9--21]{Wan26c} through the Pauli masks, switching, type deletion, nomination sampling, and ordinary arrow differences, with the following sole change at mutually nominated representative checks and the final acceptance penalty:
\begin{enumerate}
  \item \emph{Pre-sampled input-independent flags.} At every port, sample the masks, activations, hash tables, type deletions, and mutually exclusive nominations exactly as in \cite[Section~VI.B, p.~20]{Wan26c}. Each incident ordinary arrow has unconditional probability $q$ and each representative check has probability $q^3$, divided by the port's eligibility probability $a(1-\delta_s)$ or $p(1-\delta_s)$; admissibility keeps the sum at most $1$. Independently at every representative type $s \in R_{\mathrm{rep}}$, pre-sample a classical bias coin $C_s \sim \mathrm{Bernoulli}(\gamma_s)$ and record it in the public flags regardless of $r_s$ and regardless of whether the check executes.
  \item \emph{Linear fixed-point check (probability $z^3$ per representative type $s \in R_{\mathrm{rep}}$).} Whenever both ports $(A_s, B_s)$ mutually nominate the representative check, erase the two raw symbols $(X_s, Y_s)$ and branch on $r_s$:
  \begin{itemize}
    \item If $r_s = 1$ (\emph{guess fixed}): output the binary XOR difference $X_s \oplus Y_s \in \mathbb{F}_2^b$, one fresh independent uniform $b$-bit string, and a fixed $b$-bit zero string for uniform output padding.
    \item If $r_s = 0$ (\emph{guess moved}): output a fixed $b$-bit zero string (erasing both symbols completely), one fresh independent uniform $b$-bit string, and---if the pre-sampled bias coin $C_s = 1$---a second fresh independent uniform $b$-bit string (otherwise a $b$-bit zero string).
  \end{itemize}
  \item \emph{Independent acceptance penalty.} Independently of all prior operations, sample a flagged classical coin $R_{\mathrm{pen}} \sim \mathrm{Bernoulli}(1 - T(r))$ and record $R_{\mathrm{pen}}$ in the output. If $R_{\mathrm{pen}} = 1$, emit $\tau = 2\ell^9$ fresh independent uniform bits; if $R_{\mathrm{pen}} = 0$, emit $\tau$ zero bits.
\end{enumerate}

Observe that $N_r$ never tests whether $X_s = Y_s$. Unlike the opening of \cite[Section~VII, Eq.~(17)]{Wan26c}, it never replaces the site operation with a separate measurement test. Every channel $N_r$ shares the exact same input register $\mathcal{H}_A$ and common padded output dimension $d_B$.

By \cite[Section~VII.B, p.~24]{Wan26c}, the masks, payload spectral projections, switching corrections, hashes, deletions, nominations, and ordinary differences all have real rational Choi matrices. Our modified check outputs only XOR differences, erasures, rational-bias coins ($\gamma_s \in \mathbb{Q}$), rational acceptance coins ($1 - T(r) \in \mathbb{Q}$), and uniform classical bit strings. Every $N_r$ therefore has a strictly real rational Choi matrix computable from $(T, \ell, r)$.

Let $H_{\mathrm{fl}}$ denote the Shannon entropy of all recorded input-independent flags per site. This includes the masks, hashes, deletions, conditional nominations, and pre-sampled bias coins $C_s$, but excludes the label-dependent coin $R_{\mathrm{pen}}$ and all unflagged fresh uniform strings. Their distribution is identical for every $r \in \Sigma$ and factors across independent ports and rational categorical choices. In particular, each uniform surjective linear hash $\mathbb{F}_2^b \to \mathbb{F}_2^{b/2}$ contributes the closed-form entropy $\sum_{j=0}^{b/2 - 1} \log(2^b - 2^j)$ on each hashed activation. Thus $H_{\mathrm{fl}}$ does not depend on $r$ or $n$ and is directly computable to arbitrary precision without enumerating hash tables. Define the computable per-site baseline (independent of $n$ and $r$):
\begin{equation}
  B_* := H_{\mathrm{fl}} + (2 - \theta - a - u) k d_{\mathrm{port}} + (1 - p)\mu k b - b(T_{\mathrm{del}} + F_{\mathrm{id}}), \label{eq:5.5}
\end{equation}
where $T_{\mathrm{del}} = \sum_{s=1}^k [f(x_*, y_*) - f(x_s, y_s)]$ with $f(x, y) = x + y - xy$, and $F_{\mathrm{id}}$ is the expected copy-model arrow loss of \cite[Eq.~(10), p.~20]{Wan26c} on a single site under the identity matching with ordinary arrows only. Note that $B_0 / n = (2 - \theta - a - u) k d_{\mathrm{port}} + (1 - p)\mu k b$ in \cite[Eq.~(4), p.~15]{Wan26c}, since $D = k d_{\mathrm{port}} n$.

\subsection{Proof of Exact Independent-Input Pauli Entropy Invariance}

\begin{lemma}[Exact local-Pauli entropy invariance]\label{lem:pauli-inv}
For every $n \ge 1$, every word $r^n = (r_1, \dots, r_n) \in \Sigma^n$, every input state $\omega$ on $\mathcal{H}_A^{\otimes n}$, and every product $P = \bigotimes_{j=1}^n P_j$ of local Pauli operators on the qubits of $\mathcal{H}_A^{\otimes n}$, identity \eqref{eq:1.15} holds.
\end{lemma}

\begin{proof}
Condition on any fixed realization of all classical input-independent flags and the independent coin $R_{\mathrm{pen}}$ across all $n$ sites. Since von Neumann entropy is unitarily invariant and the flag distribution is input-independent, it suffices to check that at every fixed flag realization, the conditional quantum-classical output state of $(\bigotimes_{j=1}^n N_{r_j})(P \omega P^*)$ is unitarily equivalent to that of $(\bigotimes_{j=1}^n N_{r_j})(\omega)$.

We check exact covariance under an arbitrary port Pauli $P_i$ on each component of \cite[Sections~IV--VI]{Wan26c} and our modified checks:
\begin{enumerate}
  \item \emph{First-port ordinary masks ($P_0$ or identity) and second-port ordinary masks ($Q_0$, complex-conjugate Paulis).} Each Pauli mask averages Pauli conjugations over a displacement subspace. It commutes exactly with conjugation by $P_i$ and leaves the residual quantum port conjugated by $P_i$.
  \item \emph{Activated first-port readouts (raw or hashed).} Measuring the commuting payload Pauli list $\mathbf{X} = (X_1, \dots, X_b)$ after conjugating by $P_i$ shifts the binary outcome $X_i \in \mathbb{F}_2^b$ deterministically to $X_i \oplus c_1(P_i)$, where $c_1(P_i) \in \mathbb{F}_2^b$ is the binary commutation pattern of $P_i$ with $\mathbf{X}$ (independent of the state). Any binary linear hash $h(X_i)$ then shifts by the deterministic vector $h(c_1(P_i))$.
  \item \emph{Switched second-port masks with sector extraction \cite[Section~V.A, pp.~10, 15]{Wan26c}.} The retained algebra is block-diagonal in the joint eigenspaces (sectors) of the complex conjugate of the dressed payload list on the first port. It outputs the sector label $Y_i \in \mathbb{F}_2^b$ and applies Wang's bare correction $Z(Y_i) := \prod_{m=1}^b \tilde{Z}_m^{(Y_i)_m}$, which commutes with all $59$ old blocks and maps sector $Y_i$ to $0^b$. Conjugating the input port by $P_i$ shifts $Y_i \mapsto Y_i \oplus c_2(P_i)$ deterministically. Because $P_i$ and $\tilde{Z}_m$ are Pauli operators,
  \begin{equation}
    Z(Y_i \oplus c_2(P_i))\, P_i \, Z(Y_i)^* = \pm Z(c_2(P_i))\, P_i \label{eq:5.6}
  \end{equation}
  up to a scalar phase $\pm 1$ that may depend on $Y_i$. The switched channel dephases the sectors of $Y_i$ into orthogonal classical blocks $|Y_i\rangle\langle Y_i|$. Inside each diagonal $Y_i$-block, any $Y_i$-dependent scalar phase $\pm 1$ cancels between bra and ket. This leaves the fixed, $Y_i$-independent unitary conjugation by $Z(c_2(P_i)) P_i$ on the residual quantum register, even when entangled with all other ports and sites.
  \item \emph{Affine classical post-processing.} Type deletion, ordinary arrow differences $X_i \oplus Y_j$, fixed-guess differences $X_s \oplus Y_s$, moved-guess erasures, and independent fresh strings or coins are all either erasures or affine maps over $\mathbb{F}_2$ on the measured symbols. Thus the deterministic translations $c_1(P_i), c_2(P_j)$ propagate to fixed classical bit-string translations, while all residual quantum ports undergo fixed $Y_i$-independent Pauli conjugations depending only on $P$ and the flags.
\end{enumerate}
This unitary equivalence preserves the conditional von Neumann entropy at every flag realization, proving \eqref{eq:1.15}.
\end{proof}

\subsection{Proof of the Converse Lower Bound \texorpdfstring{\eqref{eq:1.17}}{(1.17)}}

\begin{lemma}[Lower bound on minimum output entropy]\label{lem:moe-lower}
For all sufficiently large admissible $\ell$ (depending only on $T$), uniformly over all $n \ge 1$ and all label words $r^n \in \Sigma^n$,
\begin{equation}
  \frac{1}{n} H(r^n) \ge B_* + \tau\big(1 - A_n(T)\big) - O_T(1). \label{eq:5.7}
\end{equation}
\end{lemma}

\begin{proof}
Fix $n \ge 1$, a word $r^n \in \Sigma^n$, and by concavity a pure input state $|\omega\rangle$ on $\mathcal{H}_A^{\otimes n}$ attaining $H(r^n)$. Take $\ell$ large enough that $p \le 1 / [20(1 + C_*)]$ as required by \cite[Lemma~4, p.~15]{Wan26c}. Set $N = k n$ and $D = k d_{\mathrm{port}} n$. Every stage through the preliminary block entropy $B_0$, the matching $\pi = \pi(X, Y)$ before type repair \cite[Eq.~(8), p.~18]{Wan26c}, and the type-deletion bound \cite[Eq.~(9), p.~19]{Wan26c} is identical to Wang's channel. Writing $\Xi = g + c_0 N \ge N$ as in \cite[Lemma~4, Eq.~(5), p.~15]{Wan26c}, we have $\Delta = O(\Xi)$ and $\eta N b = O(\Xi / p^2)$. Let $m_{\mathrm{bad}}$ be the number of type mismatches of $\pi$ before repair. By \cite[Eq.~(9), p.~19]{Wan26c}, the type-deletion entropy loss is at most
\begin{equation}
  n b T_{\mathrm{del}} - \frac{a p^7 b}{2 k^2} \mathbb{E}[m_{\mathrm{bad}}] + O(p \Xi + N). \label{eq:5.8}
\end{equation}

We now apply \cite[Appendix~B, Lemma~11, Eq.~(B2), pp.~36--38]{Wan26c} once to the combined comparison step (all ordinary arrows together with all mutually nominated representative checks). Keep the XOR differences on all ordinary arrows and on all representative checks with $r_s = 1$ (guess fixed), and delete the check edges (erasing both symbols) on all representative checks with $r_s = 0$ (guess moved). Every hypothesis of \cite[Lemma~11]{Wan26c} holds verbatim: the split of mutual nominations into difference edges versus removed check edges depends only on the fixed word $r^n$ independently of $(X, Y, \pi)$; each port has at most $\Delta_0$ nominations of unconditional probability at most $q$ (with check probability $q^3 \le q$) and width-one probability at least $\kappa = p/2 \ge 2\Delta_0 q$; and \cite[Lemma~11]{Wan26c} explicitly allows self-loops in $C_{\mathrm{cyc}}'$ without distinct-type restrictions on difference edges. Because $z/\kappa^2 = 4 p^8$, $\eta N b = O(\Xi/p^2)$, and $b z^4 = 2$, Eq.~(B2) bounds the total mean comparison entropy loss $\mathcal{L}_{\mathrm{cmp}}$ (before adding fresh uniform bits) by
\begin{equation}
  \mathcal{L}_{\mathrm{cmp}} \le b \, \mathbb{E}[L] + O_T(n + p^6 \Xi), \label{eq:5.9}
\end{equation}
where $b\,\mathbb{E}[L]$ is the exact comparison loss in the independent-copy model at the realized matching $\pi$ (independent uniform $X_i \in \mathbb{F}_2^b$ with $Y_{\pi(i)} = X_i$).

To compare $\mathbb{E}[L]$ against the ordinary-arrow loss $\mathbb{E}[F(\pi)]$ of \cite[Eq.~(10)]{Wan26c}, process the ordinary arrows first and then the executed representative checks in any fixed order in the copy model, conditioning on $\pi$. Consider an executed check at $i = (v, s)$, which occurs with probability $z^3$ independently of $\pi$ and requires both ports $A_i$ and $B_i$ to be full and to nominate this check:
\begin{itemize}
  \item \emph{Case 1: $\pi(i) = i$ (fixed point).} Since each port nominates at most one comparison, neither $A_i$ nor $B_i$ nominates any ordinary arrow, so vertex $i$ is isolated from all other comparisons. In units of $b$ bits, the single symbol $X_i = Y_i$ carries $1$ unit of entropy. Both outputting $X_i \oplus Y_i = 0$ (fixed guess) and erasing $(X_i, Y_i)$ (moved guess) therefore lose exactly $1$ unit.
  \item \emph{Case 2: $\pi(i) \neq i$ (moved point).} Set $h := \pi^{-1}(i) \neq i$. The ports $A_i$ and $B_i$ sit on distinct vertices $i$ and $h$, whose exterior partner ports are $B_{\pi(i)}$ (width $\beta_i \in \{0, 1\}$) and $A_h$ (width $\alpha_h \in \{0, 1/2, 1\}$). Conditioned on check execution at $i$, suppose neither exterior port participates in any other mutual nomination (no interference). Then erasing $(X_i, Y_i)$ loses exactly $2 - \beta_i - \alpha_h$ units, whereas keeping $X_i \oplus Y_i$ loses exactly $(1 - \beta_i)(1 - \alpha_h)$ units: if $\beta_i = 1$ then $Y_{\pi(i)} = X_i$ and $X_i \oplus Y_i$ determine both symbols completely (loss $0$), while if $\beta_i = 0$ the unknown common shift leaves $1 - \alpha_h$ units of uncertainty even when $\alpha_h = 1/2$ (a balanced linear hash). With interference at an exterior port, either loss still lies in $[0, 2]$. Conditioned on check execution at $i$, any other mutual nomination touching $B_{\pi(i)}$ or $A_h$ requires two further independent nominations at unused ports, which has conditional probability at most $2 \Delta_0 z$ by the union bound. Replacing the actual loss by the isolated formula $(2 - \beta_i - \alpha_h)$ or $(1 - \beta_i)(1 - \alpha_h)$ therefore incurs conditional mean error at most $4 \Delta_0 z$ units per executed check.
\end{itemize}

Because $B_{\pi(i)}$ and $A_h$ are distinct from $A_i$ and $B_i$, their widths $\beta_i$ and $\alpha_h$ are mutually independent and keep their unconditional means given check execution at $i$. Let $\pi'$ be the type-repaired matching of \cite[Section~VI.B, p.~20]{Wan26c}, which preserves every within-type pair (hence every fixed point) and rematches the $m_{\mathrm{bad}}$ mismatched pairs within types. Replacing $\pi$ by $\pi'$ alters the matching image or preimage at most $2 m_{\mathrm{bad}}$ indices, changing the isolated check formula by at most $2$ units at each altered index, for a repair error of at most $4 m_{\mathrm{bad}}$ units before multiplying by $z^3$. In the repaired moved case ($\pi'(i) \neq i$), both $i$ and $h = (\pi')^{-1}(i)$ have type $s$, so their unconditional exterior means are $\mathbb{E}[\alpha_h] = x_s$ and $\mathbb{E}[\beta_i] = y_s$.

Now subtract the expected fresh uniform entropy added at each executed check ($1$ unit if $r_s = 1$; $1 + \gamma_s$ units if $r_s = 0$). Using $2 - y_s - x_s = 1 + \gamma_s$ and \eqref{eq:5.4}, the isolated repaired copy-model expression averaged over exterior widths yields four exact net comparison losses (in units of $b$ bits, minus fresh bits):
\begin{enumerate}
  \item Repaired fixed, guess fixed ($r_s = 1$): $1 - 1 = 0$.
  \item Repaired fixed, guess moved ($r_s = 0$): $1 - (1 + \gamma_s) = -\gamma_s \le -1/12$.
  \item Repaired moved, guess fixed ($r_s = 1$): $(1 - y_s)(1 - x_s) - 1 \le 1/5 - 1 = -4/5 \le -1/12$.
  \item Repaired moved, guess moved ($r_s = 0$): $(2 - y_s - x_s) - (1 + \gamma_s) = 0$.
\end{enumerate}

Every correct guess thus has isolated repaired mean net loss $0$, and every wrong guess has isolated repaired mean net loss at most $-1/12$. The matching $\pi = \pi(X, Y)$, its repair $\pi'$, the defect fractions $D_2, D_3$, and the per-site wrong-guess indicator are functions of $(X, Y)$, whereas check execution (probability $z^3$) and exterior widths are input-independent flags independent of $(X, Y, \pi)$ and hence independent of whether each label bit $r_{v,s}$ is right. Average first over the flags conditioned on $(X, Y)$ and then over $(X, Y)$. Put $f_{\mathrm{err}} := \frac{1}{n} \mathbb{E}\big[\sum_{v=1}^n \sum_{s \in R_{\mathrm{rep}}} \mathbf{1}\{r_{v,s} \neq \mathbf{1}\{\pi'(v,s) = (v,s)\}\}\big]$ for the expected number of wrong guessed bits per site. Then the net comparison loss (after subtracting fresh check bits) obeys
\begin{equation}
  \mathcal{L}_{\mathrm{cmp}} - (\text{fresh check bits}) \le b \, \mathbb{E}[F(\pi)] - \frac{1}{12} n b z^3 f_{\mathrm{err}} + 4 N \Delta_0 b z^4 + 4 b z^3 \mathbb{E}[m_{\mathrm{bad}}] + O_T(n + p^6 \Xi). \label{eq:5.10}
\end{equation}
By \cite[Section~VI.B--C, Eq.~(12), pp.~20--21]{Wan26c},
\begin{equation}
  \mathbb{E}[F(\pi)] \le n F_{\mathrm{id}} - \frac{n}{4}\mathbb{E}[z^2 D_2 + z^3 D_3] + N \Delta_0^4 z^4 + 4 \Delta_0 z \mathbb{E}[m_{\mathrm{bad}}], \label{eq:5.11}
\end{equation}
where $D_2$ and $D_3$ are the sums of $2$-cycle and $3$-cycle defect fractions of the repaired permutations $\sigma_s = (\pi'_s)^{-1}$ \cite[Section~III, p.~8]{Wan26c}.

Next consider the independent acceptance penalty at each site $v \in [n]$. Because $R_{\mathrm{pen}, v}$ and its $\tau$ fresh bits are independent of all prior outputs, they add $h_2(T(r_v)) + \tau(1 - T(r_v)) \ge \tau(1 - T(r_v))$ bits at site $v$. Apply \cite[Section~III, Eq.~(1), p.~8]{Wan26c} realization-by-realization conditioned on $(X, Y)$ for the repaired permutations $\sigma_s$. Changing the bit pattern at site $v$ from the repaired fixed-point pattern to $r_v$ alters $T(\cdot) \in [0, 1]$ by at most $1$ whenever any bit differs, hence by at most the Hamming distance between the two patterns. Taking expectations over $(X, Y)$ yields
\begin{equation}
  \frac{1}{n} \sum_{v=1}^n T(r_v) \le A_n(T) + C_T \mathbb{E}[D_2 + D_3] + f_{\mathrm{err}}. \label{eq:5.12}
\end{equation}
Thus the acceptance penalty adds at least $n\tau(1 - A_n(T)) - n\tau C_T \mathbb{E}[D_2 + D_3] - n\tau f_{\mathrm{err}}$ bits.

Now combine the preliminary entropy $n H_{\mathrm{fl}} + B_0 + (\Xi - c_0 N)$, subtract \eqref{eq:5.8}, \eqref{eq:5.10}, and \eqref{eq:5.11}, add the acceptance penalty \eqref{eq:5.12}, and substitute $\tau = p b z^3$, $b z^4 = 2$, and $z^2 \ge z^3$:
\begin{equation}
\begin{aligned}
  H(r^n) - n B_* - n \tau\big(1 - A_n(T)\big)
  &\ge \big(1 - O_T(p) - O_T(p^6)\big)\Xi - O_T(n) \\
  &\quad + b\!\left(\frac{a p^7}{2 k^2} - 4 \Delta_0 z - 4 z^3\right)\!\mathbb{E}[m_{\mathrm{bad}}] \\
  &\quad + n b z^3 \!\left[\left(\frac{1}{4} - C_T p\right)\!\mathbb{E}[D_2 + D_3] + \left(\frac{1}{12} - p\right)\! f_{\mathrm{err}}\right].
\end{aligned} \label{eq:5.13}
\end{equation}
Recall $a = p 2^{-60}/5$ and $z = p^{10}$. Factoring $p^8$ out of the coefficient of $\mathbb{E}[m_{\mathrm{bad}}]$ gives $p^8\big(2^{-60}/(10 k^2) - 4\Delta_0 p^2 - 4 p^{22}\big)$, which is strictly positive for all large $\ell$ depending only on $T$. The same holds for $1 - O_T(p) - O_T(p^6) > 0$, $\frac{1}{4} - C_T p > 0$, and $\frac{1}{12} - p > 0$. Drop these nonnegative terms and divide by $n$ to obtain \eqref{eq:5.7}.
\end{proof}

\subsection{Proof of the Bell Upper Bound \texorpdfstring{\eqref{eq:1.16}}{(1.16)}}

\begin{lemma}[Upper bound for every admissible $\ell$]\label{lem:moe-upper}
For every admissible $\ell \ge 10$ and every $n \ge 1$,
\begin{equation}
  \min_{r^n \in \Sigma^n} \frac{1}{n} H(r^n) \le B_* + \tau\big(1 - A_n(T)\big) + 1 + 2 k \Delta_0^4. \label{eq:5.14}
\end{equation}
\end{lemma}

\begin{proof}
Pick a finite action of $T$ on $n$ sites achieving mean acceptance probability $A_n(T)$. Extend it to a zero-defect typed Bell input $|\omega_{\mathrm{Bell}}\rangle$ pairing $A_{v,s}$ with $B_{\sigma_s^{-1}(v), s}$ \cite[Section~III, p.~8]{Wan26c}, and set each label $r_v \in \Sigma$ to the exact fixed-point bit pattern of this action at site $v$. Then $\frac{1}{n}\sum_{v=1}^n T(r_v) = A_n(T)$.

Apply the depolarization step of \cite[proof of Lemma~5, p.~22]{Wan26c}, which depolarizes only ordinary second outputs paired with activated first ports (outputs unused in any later comparison, so entropy can only increase). The preliminary conditional entropy before type deletion and comparisons is then at most $B_0$, and the symbols $(X, Y)$ follow the exact independent-copy model for the zero-defect matching $\pi = \pi'$ with $m_{\mathrm{bad}} = D_2 = D_3 = 0$. Type deletion removes exactly $n b T_{\mathrm{del}}$ bits, and ordinary arrow differences remove exactly $b F(\pi')$ bits.

Evaluate the executed representative checks sequentially after the ordinary arrows, postponing all independent fresh uniform check strings until after every erasure and difference is formed:
\begin{itemize}
  \item At a true fixed point ($\pi'(i) = i$, so $r_i = 1$), vertex $i$ is isolated from all ordinary arrows and $X_i = Y_i$. Outputting $X_i \oplus Y_i = 0$ removes $b$ bits, and the independent fresh string adds $b$ bits (net $0$).
  \item At a true moved point ($\pi'(i) \neq i$, so $r_i = 0$), erasing $(X_i, Y_i)$ removes $H(X_i, Y_i \mid \text{all other observations currently retained})$. After the depolarization step of \cite[Lemma~5, p.~22]{Wan26c}, all residual quantum outputs are independent of $(X, Y)$ except on unactivated first ports retaining the payload, which reveal the symbol via orthogonal sectors. Every other currently retained observation is a deterministic function of pre-comparison observations on ports disjoint from $\{A_i, B_i\}$. Conditioning on all other pre-comparison observations can only decrease this conditional entropy, giving an exact lower bound of $(2 - \beta_i - \alpha_h)b$ bits even with interference. Averaging over flags yields expected erasure loss at least $(2 - y_s - x_s)b = (1 + \gamma_s)b$ bits, which fully pays for the $(1 + \gamma_s)b$ expected fresh bits added at the end.
\end{itemize}
Executed checks thus contribute nonpositively to the mean entropy with zero interference error.

By \cite[Eq.~(12), p.~20]{Wan26c} with $D_2 = D_3 = 0$, we have $F(\pi') \ge n F_{\mathrm{id}} - N \Delta_0^4 z^4$, so $b(n F_{\mathrm{id}} - F(\pi')) \le N \Delta_0^4 b z^4 = 2 n k \Delta_0^4$ because $b z^4 = 2$. Add the input-independent flag entropy $n H_{\mathrm{fl}}$ and the independent acceptance coin plus rejection bits $\sum_{v=1}^n [h_2(T(r_v)) + \tau(1 - T(r_v))] \le n + n\tau(1 - A_n(T))$:
\begin{equation}
  H(r^n) \le n H_{\mathrm{fl}} + B_0 - n b T_{\mathrm{del}} - n b F_{\mathrm{id}} + 2 n k \Delta_0^4 + n + n \tau(1 - A_n(T)) = n B_* + n \tau\big(1 - A_n(T)\big) + n + 2 n k \Delta_0^4. \label{eq:5.15}
\end{equation}
Dividing by $n$ gives \eqref{eq:5.14} and completes the proof of Theorem~\ref{thm:linear-fpt}.
\end{proof}

\section{Turing Hardness, Amplification, and Unbounded Blocklengths}\label{sec:hardness}

We now combine Theorems~\ref{thm:sharing} and~\ref{thm:linear-fpt} with the undecidable subgroup-test reduction of \cite{BCLV24,BCV24,LTV25} to prove the lower-bound parts of Theorems~\ref{thm:main-degree} and~\ref{thm:promise}, Corollary~\ref{cor:blocklength}, and Theorem~\ref{thm:dilution} (Figure~\ref{fig:sandwich-dilution}).

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_sandwich_and_dilution_minimax.pdf}
  \caption{Quantitative mechanisms behind Corollary~\ref{cor:blocklength} and Theorem~\ref{thm:dilution}. \textbf{(a)}~On the promised class $\mathcal{C}_\delta$, the block-level sharing sandwich traps $D_n \le K_n \le J_n$ within width $\delta$ at every finite $n$, yet for any total computable cutoff $N(\rho)$ and any $M > 0$ some state $\rho \in \mathcal{C}_\delta$ remains more than $M$ bits per copy below its asymptotic limit throughout $1 \le n \le N(\rho)$. \textbf{(b)}~On $\mathcal{C}_{\mathrm{proj}}$, the exponential dilution fidelity base obeys $B(\rho, R) < 1$ for $R < E_C(\rho)$ and $B(\rho, R) = 1$ for $R > E_C(\rho)$; tensor amplification $B(\rho^{\otimes m}, mR) = B(\rho, R)^m$ drives the sub-threshold region to $0$, forcing minimax uniform additive error exactly $1/2$.}
  \label{fig:sandwich-dilution}
\end{figure}

\subsection{Fixed-Error Hardness and Tensor-Power Amplification to \texorpdfstring{$o(\log d)$}{o(log d)}}\label{sec:hardness-log}

\medskip\noindent\textbf{Step 1: Reduction from halting to fixed-error estimation of $E_C$.}
Given an arbitrary Turing machine $\mathcal{M}$, the results of \cite[Theorems~7.3--7.4, Corollary~7.5]{BCLV24}, \cite[Theorems~1.1 and~2.31]{BCV24}, and \cite[Theorem~8]{LTV25} effectively build a finite-action subgroup test $T = T_{\mathcal{M}}$ such that:
\begin{itemize}
  \item if $\mathcal{M}$ halts, then $A_n(T) = 1$ for some $n \ge 1$;
  \item if $\mathcal{M}$ does not halt, then $\sup_{n \ge 1} A_n(T) < 1$.
\end{itemize}

Suppose an oracle $\mathcal{O}$ estimates $E_C(\rho)$ within a known rational constant error $C_0 \ge 1$ on either hard cost class $\mathcal{C}_{\mathrm{cost}}$ (full-rank flat-marginal real rational states, or flat-marginal real rational normalized orthogonal projections). Given $\mathcal{M}$, run two procedures in parallel:
\begin{enumerate}
  \item Simulate $\mathcal{M}$ step by step; if $\mathcal{M}$ halts, output \textsc{halt}.
  \item Enumerate admissible integers $\ell \ge 10$ in increasing order. For each $\ell$, form the finite channel family $\{N_r\}_{r \in \Sigma}$ of Theorem~\ref{thm:linear-fpt} and set the grid denominator $M := 2 |\Sigma| \lceil \log d_B \rceil$. Every $\lambda' \in \Delta(\Sigma)$ lies within total variation distance $|\Sigma|/M$ of $\Delta_M(\Sigma)$, so Lemma~\ref{lem:tv-lip} and Proposition~\ref{prop:ef-gn} give
  \begin{equation}
    h_*(\ell) \le \min_{\lambda \in \Delta_M(\Sigma)} E_C(\rho_\lambda) \le h_*(\ell) + 1. \label{eq:6.1}
  \end{equation}
  For each $\lambda \in \Delta_M(\Sigma)$, build the flat-marginal normalized projection $\rho_{\lambda, \mathrm{flat}}$ via Lemma~\ref{lem:flat-embed} (preserving $E_C(\rho_{\lambda, \mathrm{flat}}) = E_C(\rho_\lambda)$). If $\mathcal{O}$ acts on full-rank states, apply Lemma~\ref{lem:full-rank} with a computed rational $t$ giving $|E_C(\rho_{\lambda, \mathrm{full}}) - E_C(\rho_{\lambda, \mathrm{flat}})| < 1$. Query $\mathcal{O}$ on every state in this finite grid and let $\hat{h}(\ell)$ be the minimum returned value. Taking the minimum of approximate values amplifies error by at most the maximum single-query error (not the grid size), so $|\hat{h}(\ell) - h_*(\ell)| \le C_0 + 2$. Compute a rational approximation $y(\ell)$ within $1$ of $B_*(T, \ell) + 1 + 2 k \Delta_0^4$ via the closed-form flag-entropy formula of Section~\ref{sec:linear-fpt} and Lemma~\ref{lem:matrix-calc}. If $\hat{h}(\ell) > y(\ell) + C_0 + 3$, output \textsc{nonhalt}.
\end{enumerate}

We verify correctness. If $\mathcal{M}$ halts, then $A_n(T) = 1$ for some $n$. Lemma~\ref{lem:moe-upper} holds for every admissible $\ell$ and gives $h_*(\ell) \le B_*(T, \ell) + 1 + 2 k \Delta_0^4 \le y(\ell) + 1$, whence $\hat{h}(\ell) \le y(\ell) + C_0 + 3$. Branch~(2) never triggers, and branch~(1) halts with \textsc{halt}. Conversely, if $\mathcal{M}$ never halts, then $\gamma := 1 - \sup_{n \ge 1} A_n(T) > 0$. By Lemma~\ref{lem:moe-lower}, for all sufficiently large admissible $\ell$ we have $h_*(\ell) \ge B_*(T, \ell) + 2\ell^9 \gamma - O_T(1)$, which exceeds $y(\ell) + 2 C_0 + 6$ once $\ell$ is large enough. Thus $\hat{h}(\ell) > y(\ell) + C_0 + 3$ triggers and outputs \textsc{nonhalt}. Notice that no effective onset threshold for $\ell$ in Lemma~\ref{lem:moe-lower} is needed.

\medskip\noindent\textbf{Step 2: Fixed-error hardness for $D_\to$, $K_\to$, $J_\to$, and $D_{\mathrm{disc}}^\infty$ (already inside $\mathcal{C}_\delta$).}
Suppose $\mathcal{O}_F$ is a fixed-error oracle (error $\le C_0$) for any $F \in \{D_\to, K_\to, J_\to, D_{\mathrm{disc}}^\infty\}$ on full-rank flat-marginal real rational states, even restricted to $\mathcal{C}_\delta$. We reduce estimating $E_C(\rho_\lambda)$ within $C_0 + 3/2$ bits for every unkeyed grid state $\rho_\lambda = V_\lambda(I_{CA}/(M d_A))V_\lambda^t$ of \eqref{eq:3.10} to one query of $\mathcal{O}_F$. Because $\rho_\lambda$ comes with its explicit real rational isometry $V_\lambda$, Lemma~\ref{lem:rational-ops}(2) gives the explicit flat-marginal purification $|\phi_{\mathrm{flat}}\rangle_{RBE}$ with real rational density matrix and maximally mixed $R$-marginal $I_R/(M d_A)$. Embed $\mathcal{H}_E$ into $b' \ge 1$ qubits by zero-padding, pick an integer $L \ge 2$ with $(b' + 1)/L < \min(\delta, 1)/2$, and pick a rational $t \in (0, 1)$ with $2 t \log d_{\mathrm{Bob}} + h_2(t) < \min(\delta, 1)/2$. By Theorem~\ref{thm:sharing}, the state $\eta = \eta_{L,t}(\rho_\lambda)$ is full-rank, real rational, has both marginals maximally mixed, lies in $\mathcal{C}_\delta$, and obeys
\begin{equation}
  \big| \big((2L - 1)b' - F(\eta)\big) - E_C(\rho_\lambda) \big| \le \min(\delta, 1) \le 1 \label{eq:6.2}
\end{equation}
for $F \in \{D_\to, K_\to, J_\to\}$ (here $E_C(\rho_\lambda) = \lim_{n \to \infty} e_n \le b'$, so each error tail is at most $1/2$). For $F = D_{\mathrm{disc}}^\infty$, compute $I(A_{\mathrm{sh}} : B_{\mathrm{sh}})_\eta$ within $1/2$ bit by Lemma~\ref{lem:matrix-calc}; then $(2L - 1)b' - (I_\eta - \mathcal{O}_F(\eta))$ estimates $E_C(\rho_\lambda)$ within $C_0 + 3/2$ bits across all four functionals. Feeding this estimator on the grid $\{\rho_\lambda\}_{\lambda \in \Delta_M(\Sigma)}$ into Step~1 (with error budget $C_0 + 3/2$ in place of $C_0$) decides halting.

\medskip\noindent\textbf{Step 3: Tensor-power amplification from $o(\log d)$ to constant error on unpromised classes.}
Let $e : \mathbb{N} \to \mathbb{R}_{\ge 0}$ be computable with $e(d)/\log d \to 0$. Replace $e$ by a computable rational upper bound $\tilde{e} : \mathbb{N} \to \mathbb{Q}_{\ge 0}$ with $\tilde{e}(d) \in [e(d), e(d) + 1]$, which still satisfies $\tilde{e}(d)/\log d \to 0$. Suppose $\mathcal{O}$ is an additive $e(d)$-estimator for $F \in \{E_C, D_\to, K_\to, J_\to, D_{\mathrm{disc}}^\infty\}$ on an unpromised class $\mathcal{C}$ (full-rank flat-marginal states, or flat-marginal normalized projections for $E_C$). Every one of the five functionals scales linearly under tensor powers:
\begin{equation}
  F(\sigma^{\otimes r}) = r F(\sigma) \qquad \text{for every } r \ge 1. \label{eq:6.3}
\end{equation}
Indeed, $E_C(\sigma^{\otimes r}) = \lim_k \frac{1}{k} E_F(\sigma^{\otimes r k}) = r E_C(\sigma)$ \cite[Lemma~1]{HHT01}, the same subsequence argument applies to $D_\to, K_\to, J_\to$, and $I(A^r : B^r)_{\sigma^{\otimes r}} = r I(A:B)_\sigma$ handles $D_{\mathrm{disc}}^\infty$. Tensor powers also preserve real rationality, full rank, flat marginals, and normalized orthogonal projections.

Given any $\sigma \in \mathcal{C}$ of larger local dimension $d_0$ (if $d_0 = 1$, output $0$ directly), the power $\sigma^{\otimes r}$ has larger local dimension $d_0^r$. Because $\tilde{e}(d_0^r)/r = (\log d_0)\cdot \tilde{e}(d_0^r)/\log(d_0^r) \to 0$ as $r \to \infty$ and $\tilde{e}$ is computable, searching $r = 1, 2, \dots$ until $\tilde{e}(d_0^r) < r$ always halts, with no computable modulus of convergence needed. Querying $\mathcal{O}(\sigma^{\otimes r})/r$ estimates $F(\sigma)$ within $e(d_0^r)/r \le \tilde{e}(d_0^r)/r < 1$ bit. Together with Steps~1--2, this proves Theorem~\ref{thm:main-degree}(1)--(2). \qed

\subsection{Strengthening to \texorpdfstring{$o(\sqrt{\log d})$}{o(sqrt(log d))} Under the All-Blocklength Promise}\label{sec:promise}

Under the simultaneous block-level promise $0 \le J_n - D_n \le \delta$ of $\mathcal{C}_\delta$, raw tensoring $\sigma^{\otimes r}$ only preserves $J_n - D_n \le r \delta$ and may exit $\mathcal{C}_\delta$. Instead, we apply the sharing map of Theorem~\ref{thm:sharing} directly to the $r$-fold tensor power $\rho_\lambda^{\otimes r}$ of each explicit unkeyed grid state $\rho_\lambda$ from \eqref{eq:3.10}, with linearly scaled sharing parameter $L_r = \Theta(r)$ and a compressed, uniformly rounded real-Clifford flag register.

\begin{proof}[Proof of Theorem~\ref{thm:promise}]
Fix rational $\delta > 0$, computable $e : \mathbb{N} \to \mathbb{R}_{\ge 0}$ with $e(d)/\sqrt{\log d} \to 0$ (dominated by a computable rational upper bound $\tilde{e}(d) \in [e(d), e(d) + 1]$), and an additive $e(d)$-estimator $\mathcal{O}$ for $F \in \{D_\to, K_\to, J_\to, D_{\mathrm{disc}}^\infty\}$ on $\mathcal{C}_\delta$. By Step~1 of Section~\ref{sec:hardness-log}, it suffices to estimate $E_C(\rho_\lambda)$ within $1$ bit for every explicit unkeyed grid state $\rho = \rho_\lambda = V_\lambda(I_{CA}/(M d_A))V_\lambda^t$ of \eqref{eq:3.10} on $\mathcal{H}_B \otimes \mathcal{H}_E$, with $\mathcal{H}_E$ embedded into $b' \ge 1$ qubits by zero-padding.

For each $r \ge 1$, form $\rho^{\otimes r}$ with its explicit real rational isometry $V_\lambda^{\otimes r}$, embed $E^r$ into $b'_r := r b'$ qubits, and take the flat-marginal purification $|\phi_{\mathrm{flat}}\rangle^{\otimes r}$ from Lemma~\ref{lem:rational-ops}(2) (which has real rational density matrix and maximally mixed $R^r$-marginal). Let $L_r \ge 2$ be the smallest integer with $(b'_r + 1)/L_r < \delta/3$. Then $L_r = \Theta_{\rho,\delta}(r)$, and the single auxiliary register $K_r$ (purified by $K'_r$ on Alice's side) has $s_r := 2 L_r b'_r = \Theta_{\rho,\delta}(r^2)$ qubits.

As shown in \cite[Section~II.B, p.~7]{Wan26c}, the purity calculation behind \eqref{eq:4.10} depends on the distribution of $U$ only through its linear transition probabilities on the $4^{s_r} \times 4^{s_r}$ unsigned Pauli labels (in $\mathbb{R}^{16^{s_r}}$). Eliminating affine dependences rationally as in \cite[Section~II.B, p.~7]{Wan26c} computes a rational probability distribution $\nu$ supported on $P \le 16^{s_r} + 1$ elements $\{U_1, \dots, U_P\}$ of the $s_r$-qubit real Clifford group that reproduces every unsigned Pauli transition probability of the uniform real Clifford group and therefore preserves \eqref{eq:4.10} verbatim.

A nonuniform distribution $\nu$ would spoil flatness of Bob's public flag. To restore exact flatness, set $M_r := \lceil 6 s_r P / \delta \rceil + 1$ and round $\nu$ to a rational distribution $\tilde{\nu}$ with common denominator $M_r$ (setting $m_\alpha = \lfloor M_r \nu(\alpha) \rfloor$ and incrementing $M_r - \sum_\alpha m_\alpha < P$ coordinates so $\sum_\alpha m_\alpha = M_r$). This gives
\begin{equation}
  d_{\mathrm{TV}}(\nu, \tilde{\nu}) \le \frac{P}{M_r} < \frac{\delta}{6 s_r}. \label{eq:6.4}
\end{equation}
Represent $\tilde{\nu}$ by a uniform classical flag index $i \in \{1, \dots, M_r\}$ with repeated Clifford elements $U_{\alpha(i)}$ ($m_\alpha$ copies of $U_\alpha$), paired with the independent uniform omission $j \in \{0, \dots, 2 L_r\}$. Let $\tilde{\eta}_r$ be the resulting shared state on $(R^r K'_r) : (Y_{\mathrm{ret}} F)$. Since $(i, j)$ is strictly uniform, each $U_{\alpha(i)}$ keeps Pauli elimination on $Y_{\mathrm{ret}}$, and $R^r$ has flat marginal, $\tilde{\eta}_r$ is real rational with both marginals maximally mixed.

Now check the block-level sandwich for $\tilde{\eta}_r$ at every $n \ge 1$, writing $e_{r,n} := \frac{1}{n} E_F(\rho^{\otimes rn})$ and $a_r := (2L_r - 1)b'_r$:
\begin{itemize}
  \item \emph{Lower bound.} Step~1 of Section~\ref{sec:sharing} holds branchwise for every fixed Clifford word $U^n$ because it uses only maximally mixed $K_r$ and Pauli elimination, never averaging over $U$. Thus $D_n(\tilde{\eta}_r) \ge a_r - e_{r,n}$ holds verbatim.
  \item \emph{Upper bound.} In Step~3 of Section~\ref{sec:sharing}, for any refined rank-one Alice outcome $x$, view $S(Y_{\mathrm{ret}}^n \mid F^n = (U^n, j^n), X = x)$ as a function of $U^n$. Changing one coordinate $U_k \mapsto U'_k$ acts only on copy $k$ and leaves the reduced state on the other $n - 1$ blocks $Y_{\mathrm{ret}, -k}$ unchanged; just as in \eqref{eq:3.7}, this alters the conditional entropy by at most $2 s_r$. Optimally coupling $n$ i.i.d.\ draws from $\nu$ and $\tilde{\nu}$ on each copy (with identical omissions $j^n$) shows that replacing $\nu$ by $\tilde{\nu}$ lowers $S(Y_{\mathrm{ret}}^n \mid F^n, X = x)$ by at most $2 s_r n\, d_{\mathrm{TV}}(\nu, \tilde{\nu}) < n \delta / 3$. Because $F^n$ is independent of $X$, its entropy cancels in $I(X : Y_{\mathrm{ret}}^n F^n) = I(X : Y_{\mathrm{ret}}^n \mid F^n)$. Combining with the exact $\nu$-bound \eqref{eq:4.13} and $(b'_r + 1)/L_r < \delta/3$ (noting $e_{r,n} \le b'_r$) yields
  \begin{equation}
    J_n(\tilde{\eta}_r) \le a_r - e_{r,n} + \frac{e_{r,n} + 1}{L_r} + \frac{\delta}{3} < a_r - e_{r,n} + \frac{2\delta}{3} \qquad \text{for every } n \ge 1. \label{eq:6.5}
  \end{equation}
\end{itemize}

Apply Bob-side depolarization $\mathcal{D}_{t_r}$ from Section~\ref{sec:sharing} with a computed rational $t_r \in (0, 1)$ obeying $2 t_r \log d_{\mathrm{Bob}, r} + h_2(t_r) < \delta/3$. This gives a full-rank flat-marginal real rational state $\eta_r^* := (\mathrm{id} \otimes \mathcal{D}_{t_r})(\tilde{\eta}_r)$. By \eqref{eq:1.14} and \eqref{eq:6.5}, for every $n \ge 1$,
\begin{equation}
  a_r - e_{r,n} - \frac{\delta}{3} \le D_n(\eta_r^*) \le K_n(\eta_r^*) \le J_n(\eta_r^*) \le a_r - e_{r,n} + \frac{2\delta}{3}. \label{eq:6.6}
\end{equation}
Hence $0 \le J_n(\eta_r^*) - D_n(\eta_r^*) \le \delta$ for every $n \ge 1$, so $\eta_r^* \in \mathcal{C}_\delta$.

Compute the larger local dimension $d_r$ of $\eta_r^*$. Alice holds $R^r K'_r$ with $\log \dim R^r = O_\rho(r)$ and $\log \dim K'_r = s_r = \Theta_{\rho,\delta}(r^2)$, so $\log d_{A,r} = \Theta_{\rho,\delta}(r^2)$. Bob holds $Y_{\mathrm{ret}}$ ($s_r$ qubits), the uniform index $i \in [M_r]$ ($\log M_r = \log(6 s_r P/\delta) + O(1) = O_\delta(s_r) = O_{\rho,\delta}(r^2)$ because $P \le 16^{s_r} + 1$), and $j \in [2L_r + 1]$ ($\log(2L_r + 1) = O(\log r)$), so $\log d_{B,r} = \Theta_{\rho,\delta}(r^2)$. Therefore $d_r \ge 2^{s_r} \to \infty$ and $\sqrt{\log d_r} = \Theta_{\rho,\delta}(r)$. Since $\tilde{e}(d)/\sqrt{\log d} \to 0$,
\begin{equation}
  \frac{\tilde{e}(d_r) + \delta}{r} = \frac{\tilde{e}(d_r)}{\sqrt{\log d_r}} \cdot \frac{\sqrt{\log d_r}}{r} + \frac{\delta}{r} \longrightarrow 0 \qquad (r \to \infty). \label{eq:6.7}
\end{equation}
Because $d_r$ and $\tilde{e}(d_r)$ are computable, searching $r = 1, 2, \dots$ until $\tilde{e}(d_r) + \delta < r/2$ is guaranteed to halt. For $F \in \{D_\to, K_\to, J_\to\}$, querying $\mathcal{O}(\eta_r^*)$ estimates $a_r - E_C(\rho^{\otimes r}) = a_r - r E_C(\rho)$ within $\tilde{e}(d_r) + \delta$. For $F = D_{\mathrm{disc}}^\infty$, compute $I_{\eta_r^*}$ within $1/4$ bit via Lemma~\ref{lem:matrix-calc}; then $I_{\eta_r^*} - \mathcal{O}(\eta_r^*)$ estimates $J_\to(\eta_r^*)$ and hence $a_r - r E_C(\rho)$ within $\tilde{e}(d_r) + \delta + 1/4$. In every case, subtracting from $a_r$ and dividing by $r$ estimates $E_C(\rho)$ within $1$ bit. Step~1 of Section~\ref{sec:hardness-log} and Theorem~\ref{thm:upper-bound} complete the proof.
\end{proof}

\subsection{Proof of Corollary~\texorpdfstring{\ref{cor:blocklength}}{1.5}}

\begin{proof}[Proof of Corollary~\ref{cor:blocklength}]
For (1), fix rational $\delta > 0$, rational $M > 0$, and a computable cutoff $N : \mathcal{C}_\delta \to \mathbb{N}$ total on $\mathcal{C}_\delta$. Suppose for contradiction that every $\rho \in \mathcal{C}_\delta$ obeyed $D_\to(\rho) - \max_{1 \le n \le N(\rho)} J_n(\rho) \le M$. Since $D_\to(\rho) \le J_\to(\rho) \le D_\to(\rho) + \delta$ and $J_n(\rho) \le J_\to(\rho)$ for all $n$, the finite maximum $m(\rho) := \max_{1 \le n \le N(\rho)} J_n(\rho)$ would satisfy
\begin{equation}
  D_\to(\rho) - M \le m(\rho) \le D_\to(\rho) + \delta, \label{eq:6.8}
\end{equation}
approximating $D_\to(\rho)$ within the constant additive error $\max(M, \delta)$. Each finite-block functional $J_n(\rho)$ ($1 \le n \le N(\rho)$) is uniformly computable to arbitrary rational precision with no oracle (Lemma~\ref{lem:finite-block-comp}). An algorithm could therefore compute $N(\rho)$ and estimate $m(\rho)$ within $1$ bit, giving a uniform additive $(\max(M, \delta) + 1)$-estimator for $D_\to$ on $\mathcal{C}_\delta$ and contradicting Theorem~\ref{thm:promise}. Hence some $\rho \in \mathcal{C}_\delta$ satisfies $D_\to(\rho) - \max_{1 \le n \le N(\rho)} J_n(\rho) > M$. For this $\rho$ and every $1 \le n \le N(\rho)$, $D_n \le K_n \le J_n$ and $D_\to \le K_\to \le J_\to$ force $F(\rho) - F_n(\rho) \ge D_\to(\rho) - J_n(\rho) > M$ for all three one-way rates. Meanwhile, the normalized $n$-copy discord $I(A:B)_\rho - J_n(\rho)$ exceeds $D_{\mathrm{disc}}^\infty(\rho) = I(A:B)_\rho - J_\to(\rho)$ by $J_\to(\rho) - J_n(\rho) \ge D_\to(\rho) - J_n(\rho) > M$.

For (2), suppose every $\rho \in \mathcal{C}_{\mathrm{cost}}$ satisfied $\min_{1 \le n \le N(\rho)} \frac{1}{n} E_F(\rho^{\otimes n}) - E_C(\rho) \le M$. Computing $N(\rho)$ and estimating $\min_{1 \le n \le N(\rho)} \frac{1}{n} E_F(\rho^{\otimes n})$ within $1$ bit via Lemma~\ref{lem:finite-block-comp} would yield a uniform additive $(M + 1)$-estimator for $E_C$ on $\mathcal{C}_{\mathrm{cost}}$, contradicting Theorem~\ref{thm:main-degree}.
\end{proof}

\subsection{Exponential Strong Converse and Minimax \texorpdfstring{$1/2$}{1/2} Error for Dilution Fidelity}\label{sec:dilution-proof}

\begin{proof}[Proof of Theorem~\ref{thm:dilution}]
For any bipartite state $\rho$ and $R \ge 0$, product LOCC dilution protocols, multiplicativity of squared fidelity, and discarding surplus Bell pairs show that $F_n(\rho, R)$ is supermultiplicative in $n$ and strictly positive (some product pure state has positive overlap with $\rho$). Fekete's lemma guarantees that the limit $B(\rho, R) = \lim_{n \to \infty} F_n(\rho, R)^{1/n} = \sup_{n \ge 1} F_n(\rho, R)^{1/n} \in (0, 1]$ exists and obeys $B(\rho^{\otimes m}, m R) = B(\rho, R)^m$ for every $m \ge 1$. For every $R > E_C(\rho)$, the operational definition of entanglement cost \cite[Section~III, Eqs.~(21)--(23), p.~5]{HHT01} gives $F_n(\rho, R) \to 1$, so $B(\rho, R) = 1$.

Furthermore, the flat-marginal Pauli key exchange and local padding of Lemma~\ref{lem:flat-embed} are reversibly interconvertible with the unkeyed state $\rho_\lambda$ by exact one-copy LOCC. Monotonicity of fidelity under LOCC in both directions gives $F_n(\rho_{\lambda,\mathrm{flat}}, R) = F_n(\rho_\lambda, R)$ for every $n \ge 1$ and $R \ge 0$, and the same holds for all tensor powers since $\rho_\lambda^{\otimes m}$ is itself an unkeyed labeled-channel state for the $m$-fold product family. It therefore suffices to prove Part~1 ($B(\rho_\lambda, R) < 1$ whenever $0 \le R < E_C(\rho_\lambda) = g(\lambda)$) for each unkeyed state $\rho_\lambda$ of Proposition~\ref{prop:ef-gn}.

Pick the rational Stinespring dilation of $N_\lambda$ in \eqref{eq:3.9} that records the classical index $i \in [M]$ in an orthogonal local register $E_0$ on the environment side:
\begin{equation}
  V_\lambda |i, x\rangle_{CA} := |i\rangle_{E_0} \otimes V_{r(i)} |x\rangle_{B E_1}, \label{eq:6.9}
\end{equation}
where $V_r : \mathcal{H}_A \to \mathcal{H}_B \otimes \mathcal{H}_{E_1}$ are real rational Stinespring isometries of $N_r$ padded to common dimensions. Any two finite Stinespring dilations are related by a local environment unitary after padding, which leaves $F_n(\rho_\lambda, R)$ unchanged. In $\rho_\lambda^{\otimes n}$, the $n$-copy index word $i^n \in [M]^n$ is i.i.d.\ uniform, inducing $\mathbf{r} = r(i^n) \sim \lambda^n$. Conditioned on $i^n$, the state sits on the product orthogonal projector $P_{\mathbf{r}} := \bigotimes_{j=1}^n P_{r_j}$ on $B^n : E_1^n$, where $P_r := V_r V_r^*$. By \eqref{eq:3.1}, every unit vector in $\operatorname{im}(P_{\mathbf{r}})$ has entanglement entropy across $B^n : E_1^n$ at least $H(\mathbf{r})$.

Fix $0 \le R < E_C(\rho_\lambda) = g(\lambda)$ and put $\epsilon := (g(\lambda) - R)/2 > 0$. Call a word $\mathbf{r} \in \Sigma^n$ \emph{good} if $H(\mathbf{r}) \ge n(R + \epsilon)$. We bound $\Pr_{\lambda^n}(\mathbf{r} \text{ bad})$ by Azuma--Hoeffding. We have $\mathbb{E}_{\lambda^n}[H(\mathbf{r})] = n g_n(\lambda) \ge n g(\lambda) = n(R + 2\epsilon)$, and changing one coordinate changes $H(\mathbf{r})$ by at most $c := 2 \log d_B$ by \eqref{eq:3.7}. Exposing the i.i.d.\ coordinates sequentially gives martingale increments $X_j \in [-c, c]$ with $\mathbb{E}[X_j \mid r_1, \dots, r_{j-1}] = 0$ (here $c > 0$ since $g(\lambda) > R \ge 0$ forces $d_B \ge 2$). By convexity of $x \mapsto e^{tx}$ on $[-c, c]$, $\mathbb{E}[e^{t X_j} \mid r_1, \dots, r_{j-1}] \le \cosh(t c) \le e^{t^2 c^2 / 2}$. Markov's inequality at $t = -\epsilon / c^2$ gives
\begin{equation}
  \Pr_{\lambda^n}\big(H(\mathbf{r}) < n(R + \epsilon)\big) \le \exp\!\left(-\frac{\epsilon^2 n}{2 c^2}\right). \label{eq:6.10}
\end{equation}

Next we prove a uniform exponential overlap bound for every good word $\mathbf{r}$ and every unit vector $|\psi\rangle \in \mathcal{H}_{B^n} \otimes \mathcal{H}_{E_1^n}$ of Schmidt rank at most $2^{\lfloor n R \rfloor}$. Fix $v \in (0, 1/2)$ small enough that $h_2(v) + 2 v \log d_B < \epsilon / 2$, and set $s := \lfloor v n \rfloor$. By the unconstrained finite-grid polynomial least-squares identity of \cite[proof of Proposition~6, p.~26]{Wan26c}, there exists a real polynomial $q_s$ of degree at most $s$ whose squared $\ell^2$-residual on $\{0, 1, \dots, n\}$ for approximating $\mathbf{1}_{\{0\}}$ is
\begin{equation}
  \prod_{a=0}^s \frac{n - a}{n + 1 + a} = \prod_{a=0}^s \left(1 - \frac{2a + 1}{n + 1 + a}\right) \le \exp\!\left(-\frac{(s+1)^2}{2n}\right) \le e^{-v^2 n / 2}. \label{eq:6.11}
\end{equation}
Here we used $n + 1 + a \le 2n$ for $0 \le a \le s < n$, $1 - x \le e^{-x}$, $\sum_{a=0}^s (2a+1) = (s+1)^2$, and $s + 1 > v n$. The local defect projectors $I - P_{r_j}$ ($j = 1, \dots, n$) act on distinct copies and commute. Their sum $G_{\mathbf{r}} := \sum_{j=1}^n (I - P_{r_j})$ therefore has spectrum in $\{0, 1, \dots, n\}$ with zero eigenspace precisely $\operatorname{im}(P_{\mathbf{r}})$. Put $Q_{\mathbf{r}} := q_s(G_{\mathbf{r}})$. Spectral calculus bounds $\|Q_{\mathbf{r}} - P_{\mathbf{r}}\|_{\mathrm{op}} \le \max_{k \in \{0, \dots, n\}} |q_s(k) - \mathbf{1}_{\{0\}}(k)|$ by the square root of \eqref{eq:6.11}:
\begin{equation}
  \|Q_{\mathbf{r}} - P_{\mathbf{r}}\|_{\mathrm{op}} \le \left(\prod_{a=0}^s \frac{n - a}{n + 1 + a}\right)^{1/2} \le e^{-v^2 n / 4} \le e^{-v^2 n / 6}. \label{eq:6.12}
\end{equation}
Expand $Q_{\mathbf{r}}$ as a linear combination of products of at most $s$ distinct local defects $I - P_{r_j}$, expand each local defect on $\mathcal{H}_B$ in an operator basis of size $d_B^2$ containing $I_B$, and collect terms with identical $B^n$-basis strings. This writes $Q_{\mathbf{r}}$ as a sum of at most $\sum_{l=0}^s \binom{n}{l} d_B^{2l} \le 2^{n(h_2(v) + 2 v \log d_B)}$ tensor-product operators across $B^n : E_1^n$. For any unit vector $|\psi\rangle$ of Schmidt rank at most $2^{\lfloor n R \rfloor}$, the vector $Q_{\mathbf{r}}|\psi\rangle$ therefore has Schmidt rank at most $2^{n(R + h_2(v) + 2v\log d_B)} < 2^{n(R + \epsilon/2)}$.

We claim that for all sufficiently large $n$ (depending only on $d_B, R, \epsilon, v$, uniformly over all good words $\mathbf{r}$ and all $|\psi\rangle$ of Schmidt rank at most $2^{\lfloor n R \rfloor}$),
\begin{equation}
  \|P_{\mathbf{r}} |\psi\rangle\|^2 \le e^{-v^2 n / 6}. \label{eq:6.13}
\end{equation}
Suppose instead that $\|P_{\mathbf{r}} |\psi\rangle\|^2 > e^{-v^2 n / 6}$, so $\|P_{\mathbf{r}} |\psi\rangle\| > e^{-v^2 n / 12}$. By \eqref{eq:6.12}, $\|(Q_{\mathbf{r}} - P_{\mathbf{r}})|\psi\rangle\| \le e^{-v^2 n / 4}$, so $\|(Q_{\mathbf{r}} - P_{\mathbf{r}})|\psi\rangle\| / \|P_{\mathbf{r}}|\psi\rangle\| \le e^{-v^2 n / 6} \to 0$. The normalized pure states $|\phi_1\rangle := P_{\mathbf{r}}|\psi\rangle / \|P_{\mathbf{r}}|\psi\rangle\|$ and $|\phi_2\rangle := Q_{\mathbf{r}}|\psi\rangle / \|Q_{\mathbf{r}}|\psi\rangle\|$ thus have Euclidean distance $O(e^{-v^2 n / 6}) \to 0$. By \cite[Corollary~4]{Win16} applied on $B^n : E_1^n$ (dimension $d_B^n$ on $B^n$), their entanglement entropies differ by at most $o(n)$. Yet $|\phi_1\rangle \in \operatorname{im}(P_{\mathbf{r}})$ has entanglement entropy at least $H(\mathbf{r}) \ge n(R + \epsilon)$, whereas $|\phi_2\rangle$ has Schmidt rank at most $2^{n(R + \epsilon/2)}$ and entanglement entropy at most $n(R + \epsilon/2)$. That is impossible for large $n$, proving \eqref{eq:6.13}.

Now apply a binary projective test to any candidate state $\sigma_n$ prepared by LOCC from $\lfloor n R \rfloor$ Bell pairs: measure $E_0^n$ locally to read $i^n$; if $\mathbf{r} = r(i^n)$ is bad, reject; if $\mathbf{r}$ is good, measure $\{P_{\mathbf{r}}, I - P_{\mathbf{r}}\}$ globally. On $\rho_\lambda^{\otimes n}$, failure occurs only when $\mathbf{r}$ is bad, which has probability $u_n \le \exp(-\epsilon^2 n / (2 c^2))$ by \eqref{eq:6.10}. Any LOCC output $\sigma_n$ from $\lfloor n R \rfloor$ Bell pairs is a mixture (or limit of mixtures) of pure states of Schmidt rank at most $2^{\lfloor n R \rfloor}$, and the local flag measurement on $E_0^n$ preserves this Schmidt-rank bound in every branch. By \eqref{eq:6.13}, $\sigma_n$ passes the test with probability at most $w_n \le e^{-v^2 n / 6}$ for all large $n$. Monotonicity of squared fidelity under the binary measurement gives
\begin{equation}
  F(\rho_\lambda^{\otimes n}, \sigma_n) \le \big(\sqrt{u_n} + \sqrt{w_n}\big)^2 \le \exp(-c' n) \label{eq:6.14}
\end{equation}
for some constant $c' > 0$ and all large $n$. Thus $B(\rho_\lambda, R) \le e^{-c'} < 1$, proving Part~1.

For Part~2, suppose for contradiction that an algorithm $\mathcal{A}$ uniformly estimates $B(\rho, R)$ on $\mathcal{C}_{\mathrm{proj}} \times \mathbb{Q}_{\ge 0}$ within a constant error $\xi < 1/2$ (enlarging $\xi$ to a rational in $(0, 1/2)$ if needed). Recall $B(\rho^{\otimes m}, m R) = B(\rho, R)^m$. If $R < E_C(\rho)$, then $B(\rho, R) < 1$ by Part~1, so $B(\rho^{\otimes m}, m R) \to 0$ and eventually $\mathcal{A}(\rho^{\otimes m}, m R) < 1 - \xi$ (in fact $< \xi + o(1) < 1 - \xi$ since $\xi < 1/2$). If $R > E_C(\rho)$, then $B(\rho^{\otimes m}, m R) = 1$ for every $m$, so $\mathcal{A}(\rho^{\otimes m}, m R) \ge 1 - \xi$ for every $m$. Dovetail over $(R, m) \in \mathbb{Q}_{\ge 0} \times \mathbb{N}$ starting from lower bound $0$, and record every $R$ where $\mathcal{A}(\rho^{\otimes m}, m R) < 1 - \xi$ triggers. This enumerates arbitrarily tight rational lower bounds converging up to $E_C(\rho)$ (including when $E_C(\rho) = 0$). Run this in parallel with the running minima $\min_{1 \le n \le K} u_n(\rho)$ of certified rational upper approximations $u_n(\rho) \in [\frac{1}{n} E_F(\rho^{\otimes n}), \frac{1}{n} E_F(\rho^{\otimes n}) + 2^{-n}]$ from Lemma~\ref{lem:finite-block-comp}, which converge down to $E_C(\rho)$ by subadditivity. Together they would compute $E_C(\rho)$ within $1$ bit uniformly on $\mathcal{C}_{\mathrm{proj}}$, contradicting the hardness established in Section~\ref{sec:hardness-log}, Step~1. Conversely, the constant guess $1/2$ achieves error at most $1/2$ on $[0, 1]$, so the minimax uniform additive error is exactly $1/2$.
\end{proof}

\section{Semicomputability and Exact Turing Upper Bound \texorpdfstring{$\le_T 0'$}{<=T 0'}}\label{sec:upper-bound}

To finish Theorem~\ref{thm:main-degree}(3) and supply the finite-block computability used in Corollary~\ref{cor:blocklength} and Theorem~\ref{thm:dilution}, we give a self-contained proof that $E_C$ and $D_{\mathrm{disc}}^\infty$ are uniformly upper semicomputable, that $D_\to$, $K_\to$, and $J_\to$ are uniformly lower semicomputable, and that every finite-block functional $E_F(\rho^{\otimes n})/n, D_n, K_n, J_n$ is uniformly computable.

Throughout this section, put $\eta(t) := -t \log t$ for $t > 0$ and $\eta(0) := 0$. For any positive semidefinite operator $\sigma \succeq 0$ with $\mathrm{Tr}\,\sigma \le 1$, define the unnormalized von Neumann entropy
\begin{equation}
  h(\sigma) := -\mathrm{Tr}(\sigma \log \sigma) = \sum_{j=1}^D \eta(\lambda_j(\sigma)), \label{eq:7.1}
\end{equation}
where $\lambda_1(\sigma) \ge \dots \ge \lambda_D(\sigma) \ge 0$ are the eigenvalues of $\sigma$. Whenever $p = \mathrm{Tr}\,\sigma > 0$,
\begin{equation}
  p \, S(\sigma / p) = -\mathrm{Tr}\!\left(\sigma \log \frac{\sigma}{p}\right) = h(\sigma) - \eta(p), \label{eq:7.2}
\end{equation}
and the right-hand side extends continuously to $\sigma = 0$ ($p = 0$) with value $0$. We call a matrix $A \in \mathbb{C}^{D \times D}$ \emph{computable} if an algorithm outputs rational matrices $A^{(m)} \in \mathbb{Q}(i)^{D \times D}$ with $\|A - A^{(m)}\|_F \le 2^{-m}$ for every $m \ge 1$.

\needspace{6\baselineskip}
\begin{lemma}[Uniform computability of matrix functional calculus and unnormalized entropy]\label{lem:matrix-calc}
Uniformly in the dimension $D$ and the approximation algorithm:
\begin{enumerate}
  \item \emph{(Strict positive definiteness and $S^{-1/2}$.)} For any Hermitian $S \in \mathbb{Q}(i)^{D \times D}$, strict positive definiteness ($S \succ 0$) is decidable in exact rational arithmetic via Sylvester's criterion (positivity of all leading principal minors). Whenever $S \succ 0$, $S^{-1/2}$ is computable.
  \item \emph{(Positive semidefinite square root.)} For any computable Hermitian $M$ with $0 \preceq M \preceq I$, the unique positive semidefinite square root $M^{1/2}$ is computable.
  \item \emph{(Unnormalized entropy $h(\sigma)$.)} For any computable Hermitian $\sigma \succeq 0$ with $\mathrm{Tr}\,\sigma \le 1$, the real number $h(\sigma)$ is computable. In particular, for any rational bipartite state $\rho_{AB}$, $I(A:B)_\rho$ is uniformly computable.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), when $S \succ 0$, put $M_0 := \mathrm{Tr}(S) \in \mathbb{Q}_{>0}$ and $m_0 := \det(S)/M_0^{D-1} \in \mathbb{Q}_{>0}$. Every eigenvalue lies in $(0, M_0]$, so $\lambda_{\min}(S) \ge m_0$ and $m_0 I \preceq S \preceq M_0 I$. Set $Y := I - S/M_0 \in \mathbb{Q}(i)^{D \times D}$. Then $\|Y\|_{\mathrm{op}} \le \theta := 1 - m_0/M_0 < 1$. In the binomial series $S^{-1/2} = M_0^{-1/2} \sum_{r=0}^\infty \binom{-1/2}{r}(-Y)^r$, we have $|\binom{-1/2}{r}| \le 1$. Truncating at $R$ leaves operator-norm tail at most $M_0^{-1/2} \theta^{R+1}/(1 - \theta)$, giving an explicit Frobenius approximation within $2^{-m}$.

For (2), given $m \ge 1$, set $\varepsilon := 2^{-(m+2)}/\sqrt{D}$ and compute a Hermitian $B \in \mathbb{Q}(i)^{D \times D}$ with $\|M - B\|_F \le \varepsilon^2 / 4$ (symmetrizing $B \leftarrow \frac{1}{2}(B + B^*)$). Putting $S_\varepsilon := B + \varepsilon^2 I$ gives $\frac{3}{4}\varepsilon^2 I \preceq S_\varepsilon \preceq (1 + 2\varepsilon^2)I$, so $S_\varepsilon^{1/2}$ is computable by the same binomial series with exponent $+1/2$. To compare $M^{1/2}$ with $S_\varepsilon^{1/2}$, let $X, Y \succeq 0$ and put $A = X^{1/2}$, $B = Y^{1/2}$, and $\Delta = A - B$. Choose a unit vector $v$ attaining $|\langle v, \Delta v\rangle| = \|\Delta\|_{\mathrm{op}}$ with $\Delta v = \pm \|\Delta\|_{\mathrm{op}} v$; since $A + B \succeq \pm(A - B)$,
\begin{equation}
  \|X - Y\|_{\mathrm{op}} \ge |\langle v, (A\Delta + \Delta B) v\rangle| = \|\Delta\|_{\mathrm{op}} \langle v, (A + B) v\rangle \ge \|\Delta\|_{\mathrm{op}}^2, \label{eq:7.3}
\end{equation}
and hence $\|X^{1/2} - Y^{1/2}\|_{\mathrm{op}} \le \|X - Y\|_{\mathrm{op}}^{1/2}$. Applying \eqref{eq:7.3} gives $\|M^{1/2} - S_\varepsilon^{1/2}\|_{\mathrm{op}} \le \|M - S_\varepsilon\|_{\mathrm{op}}^{1/2} \le (\frac{5}{4}\varepsilon^2)^{1/2} < 2\varepsilon$, so approximating $S_\varepsilon^{1/2}$ within $\varepsilon$ in operator norm achieves Frobenius error at most $3\sqrt{D}\varepsilon < 2^{-m}$.

For (3), given $k \ge 3$, compute a Hermitian $B \in \mathbb{Q}(i)^{D \times D}$ with $\|\sigma - B\|_F \le 2^{-k}$. Compute $p_B(t) = \det(tI - B) \in \mathbb{Q}[t]$ in exact rational arithmetic (for instance via Faddeev--LeVerrier), compute its exact square-free factorization $p_B(t) = \prod_s q_s(t)^s$ by Euclidean $\gcd$ in $\mathbb{Q}[t]$, and isolate all real roots of each $q_s$ to precision $2^{-k}$ via Sturm sequences and bisection. By Weyl's inequality, the rational approximations $\hat{\lambda}_j$ clamped to $\tilde{\lambda}_j \in [0, 1]$ satisfy $|\lambda_j(\sigma) - \tilde{\lambda}_j| \le 2^{1-k} \le 1/4 < 1/e$. Since $|\eta(x) - \eta(y)| \le \eta(|x - y|)$ for all $x, y \in [0, 1]$ with $|x - y| \le 1/e$, pick $k \ge 3$ with $D \eta(2^{1-k}) < 2^{-(m+1)}$ and evaluate each $\eta(\tilde{\lambda}_j)$ within $2^{-(m+1)}/D$ to compute $h(\sigma)$ within $2^{-m}$.
\end{proof}

\begin{lemma}[Exact rational purification and dense polar-projected isometries and POVMs]\label{lem:dense-nets}
\leavevmode
\begin{enumerate}
  \item Given any rational density matrix $\rho_{AB} \in \mathbb{Q}(i)^{(d_A d_B)\times(d_A d_B)}$, iterative Schur-complement elimination over $\mathbb{Q}(i)$ with Lagrange four-square pivot factorization \cite[Section~II.B, pp.~6--7]{Wan26c} computes exact rational vectors $|u_1\rangle, \dots, |u_{d_R}\rangle \in \mathbb{Q}(i)^{d_A d_B}$ with $d_R \le 4 d_A d_B$ (or a computably finite $d_R$ via base-$4$ expansion as in Lemma~\ref{lem:psd-factor}) such that $\rho_{AB} = \sum_{r=1}^{d_R} |u_r\rangle\langle u_r|$. Thus $|\Phi_1\rangle_{RAB} = \sum_{r=1}^{d_R} |r\rangle_R \otimes |u_r\rangle_{AB}$ is an exact rational purification of $\rho_{AB}$, and $|\Phi_n\rangle := |\Phi_1\rangle^{\otimes n}$ purifies $\rho_{AB}^{\otimes n}$.
  \item For integers $M \ge d \ge 1$, set $\mathcal{U}_{M,d}^{\mathbb{Q}} := \{V \in \mathbb{Q}(i)^{M \times d} : V^* V \succ 0\}$. For every $V \in \mathcal{U}_{M,d}^{\mathbb{Q}}$, $W(V) := V(V^* V)^{-1/2}$ is an exact isometry computable uniformly in $V$ (Lemma~\ref{lem:matrix-calc}(1)), and $\{W(V) : V \in \mathcal{U}_{M,d}^{\mathbb{Q}}\}$ is dense in the Stiefel manifold $\mathcal{S}_{M,d} := \{W \in \mathbb{C}^{M \times d} : W^* W = I_d\}$.
  \item For integers $L, d \ge 1$, set $\mathcal{P}_{L,d}^{\mathbb{Q}} := \{(V_1, \dots, V_L) \in (\mathbb{Q}(i)^{d \times d})^L : S := \sum_{\ell=1}^L V_\ell^* V_\ell \succ 0\}$. For every $V \in \mathcal{P}_{L,d}^{\mathbb{Q}}$, $M_\ell(V) := S^{-1/2} V_\ell^* V_\ell S^{-1/2}$ defines an exact $L$-outcome POVM on $\mathbb{C}^d$ whose elements $M_\ell(V)$ and positive square roots $A_\ell(V) := M_\ell(V)^{1/2}$ are computable uniformly in $V$ (Lemma~\ref{lem:matrix-calc}(1)--(2)). Both tuples are dense in the sets of all $L$-outcome POVMs and their positive square roots on $\mathbb{C}^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is identical to Lemma~\ref{lem:psd-factor} over $\mathbb{Q}(i)$: the pivot diagonal entry $G_{ii} = a/c$ is real positive rational, so $(c/a) v v^* = \sum_{j=1}^4 (\frac{t_j}{a} v)(\frac{t_j}{a} v)^*$ over $\mathbb{Q}(i)$ yields at most $4 \operatorname{rank}(\rho_{AB}) \le 4 d_A d_B$ columns. For (2), any isometry $W_*$ obeys $W_*^* W_* = I_d \succ 0$; openness of $\{X \succ 0\}$ implies that rational approximations $V_k \to W_*$ eventually lie in $\mathcal{U}_{M,d}^{\mathbb{Q}}$ and satisfy $W(V_k) \to W_*$. For (3), given any POVM $\{M_{\ell, 0}\}_{\ell=1}^L$, set $V_{\ell, 0} := M_{\ell, 0}^{1/2}$ so $\sum_\ell V_{\ell, 0}^* V_{\ell, 0} = I_d \succ 0$. Rational approximations $V_\ell^{(k)} \to V_{\ell, 0}$ eventually satisfy $S^{(k)} \succ 0$, $M_\ell(V^{(k)}) \to M_{\ell, 0}$, and $A_\ell(V^{(k)}) \to M_{\ell, 0}^{1/2}$ by \eqref{eq:7.3}.
\end{proof}

\begin{lemma}[Constructive zero-oracle computability of finite-block optima via polar-projected grids]\label{lem:finite-block-comp}
Uniformly in a rational bipartite density matrix $\rho_{AB} \in \mathbb{Q}(i)^{(d_A d_B)\times(d_A d_B)}$, a fixed integer $n \ge 1$, and a strictly positive rational tolerance $\varepsilon > 0$, an algorithm (using no oracle) computes rational $\varepsilon$-approximations to each finite-block functional $\frac{1}{n} E_F(\rho_{AB}^{\otimes n})$, $D_n(\rho_{AB})$, $K_n(\rho_{AB})$, and $J_n(\rho_{AB})$.
\end{lemma}

\begin{proof}
We establish the explicit variational formulas \eqref{eq:7.4}--\eqref{eq:7.7} and then build explicit finite rational polar-projected grids with certified moduli of continuity.

For $E_F(\rho_{AB}^{\otimes n})/n$, set $M_n := \max((d_A d_B)^{2n} + 1, d_R^n)$ with $|\Phi_n\rangle$ from Lemma~\ref{lem:dense-nets}(1). By Carath\'eodory's theorem applied to pairs $(|\psi\rangle\langle\psi|, S(\mathrm{Tr}_{B^n}|\psi\rangle\langle\psi|))$ inside the real affine space of trace-one Hermitian operators on $(AB)^{\otimes n}$ crossed with $\mathbb{R}$ (real dimension $(d_A d_B)^{2n}$), some optimal pure-state ensemble $\{(p_j, |\psi_j\rangle)\}$ attaining $E_F(\rho_{AB}^{\otimes n})$ has at most $(d_A d_B)^{2n} + 1 \le M_n$ nonzero terms, which we pad with zero vectors to length $M_n$. Let $\Psi$ have columns $\sqrt{p_j}|\psi_j\rangle$ and $\Phi$ be the coefficient matrix of $|\Phi_n\rangle$ as in \eqref{eq:4.1}, so that $C = \Phi^+ \Psi \in \mathbb{C}^{d_R^n \times M_n}$ satisfies $\Phi C = \Psi$ and $C C^* = \Pi_{\operatorname{im}(\Phi^*)}$.

Because $\dim \operatorname{im}(C^*)^\perp = M_n - \operatorname{rank}(\Phi) \ge d_R^n - \operatorname{rank}(\Phi) = \dim \ker(\Phi)$, there exists a linear map $U : \mathbb{C}^{d_R^n} \to \mathbb{C}^{M_n}$ that is isometric on $\ker(\Phi)$, vanishes on $\operatorname{im}(\Phi^*)$, and maps into $\operatorname{im}(C^*)^\perp$. Define $\tilde{C} := C + U^* \in \mathbb{C}^{d_R^n \times M_n}$ and $W := \tilde{C}^t \in \mathcal{S}_{M_n, d_R^n}$. Then $C U = 0$, $\Phi U^* = 0$, $\tilde{C}\tilde{C}^* = I_{d_R^n}$, and $\Phi \tilde{C} = \Psi$, which gives $|\tilde{\psi}_j(W)\rangle := (\langle j| W \otimes I_{A^n B^n})|\Phi_n\rangle = \sqrt{p_j}|\psi_j\rangle$. In the reverse direction, every $W \in \mathcal{S}_{M_n, d_R^n}$ yields a valid pure ensemble of $\rho_{AB}^{\otimes n}$ because $\sum_j |\tilde{\psi}_j(W)\rangle\langle\tilde{\psi}_j(W)| = \mathrm{Tr}_{R^n}((W^* W \otimes I)|\Phi_n\rangle\langle\Phi_n|) = \rho_{AB}^{\otimes n}$. Putting $\sigma_j(W) := \mathrm{Tr}_{B^n}|\tilde{\psi}_j(W)\rangle\langle\tilde{\psi}_j(W)|$ and $p_j(W) := \mathrm{Tr}\,\sigma_j(W)$, identity \eqref{eq:7.2} yields
\begin{equation}
  \frac{1}{n} E_F(\rho_{AB}^{\otimes n}) = \min_{W \in \mathcal{S}_{M_n, d_R^n}} f_n(W), \qquad f_n(W) := \frac{1}{n} \sum_{j=1}^{M_n} \big[ h(\sigma_j(W)) - \eta(p_j(W)) \big]. \label{eq:7.4}
\end{equation}

For $D_n$, use \cite[Theorem~13 and proof, p.~9]{DW05} with $L_n := d_A^{2n}$, $A_\ell := M_\ell^{1/2}$, $\tilde{\rho}_\ell := (A_\ell \otimes I_{B^n})\rho_{AB}^{\otimes n}(A_\ell \otimes I_{B^n})$, and $\lambda_\ell := \mathrm{Tr}\,\tilde{\rho}_\ell$. Identity \eqref{eq:7.2} cancels $-\eta(\lambda_\ell)$ identically:
\begin{equation}
  D_n(\rho_{AB}) = \max_{\{M_\ell\}} \frac{1}{n} \sum_{\ell=1}^{L_n} \big[ h(\tilde{\rho}_{\ell, B^n}) - h(\tilde{\rho}_\ell) \big]. \label{eq:7.5}
\end{equation}
For $K_n$, apply \cite[Theorem~8, p.~5]{DW05} on $\rho_{ABE} := |\Phi_1\rangle\langle\Phi_1|$ (with $E := R$), $X_n := d_A^{4n}$, $T_n := d_A^{2n}$, deterministic $f : [X_n] \to [T_n]$, $\tilde{\sigma}_{x, B^n} := \mathrm{Tr}_{A^n E^n}[(Q_x \otimes I)\rho_{ABE}^{\otimes n}]$, $\tilde{\sigma}_{x, E^n} := \mathrm{Tr}_{A^n B^n}[(Q_x \otimes I)\rho_{ABE}^{\otimes n}]$, $\tilde{\tau}_{t, B^n} := \sum_{x \in f^{-1}(t)} \tilde{\sigma}_{x, B^n}$, and $\tilde{\tau}_{t, E^n} := \sum_{x \in f^{-1}(t)} \tilde{\sigma}_{x, E^n}$. Again \eqref{eq:7.2} cancels every $\eta$ term:
\begin{equation}
  K_n(\rho_{AB}) = \max_{Q, \, f} \frac{1}{n} \left( \sum_{t=1}^{T_n} \big[h(\tilde{\tau}_{t, B^n}) - h(\tilde{\tau}_{t, E^n})\big] - \sum_{x=1}^{X_n} \big[h(\tilde{\sigma}_{x, B^n}) - h(\tilde{\sigma}_{x, E^n})\big] \right). \label{eq:7.6}
\end{equation}
For $J_n$, by \cite[Eq.~(24), p.~15]{DW04}, $J^{(1)}(\rho_{AB}^{\otimes n})$ is attained by a rank-one POVM $\{|w_x\rangle\langle w_x|\}_{x=1}^{L_n}$ on $A^n$ ($L_n = d_A^{2n}$), parametrized by $W \in \mathcal{S}_{L_n, d_A^n}$ via $\langle w_x| := \langle x| W$. Setting $\tilde{\sigma}_{x, B^n}(W) := \mathrm{Tr}_{A^n}[(W^*|x\rangle\langle x|W \otimes I_{B^n})\rho_{AB}^{\otimes n}]$ and $p_x(W) := \mathrm{Tr}\,\tilde{\sigma}_{x, B^n}(W)$, we get
\begin{equation}
  J_n(\rho_{AB}) = \max_{W \in \mathcal{S}_{L_n, d_A^n}} \frac{1}{n} \left( n S(\rho_B) - \sum_{x=1}^{L_n} \big[ h(\tilde{\sigma}_{x, B^n}(W)) - \eta(p_x(W)) \big] \right). \label{eq:7.7}
\end{equation}

We next build explicit polar-projected finite grids, starting with any Stiefel manifold $\mathcal{S}_{M, d}$ (which covers \eqref{eq:7.4} and \eqref{eq:7.7}). Every entry of $W_* \in \mathcal{S}_{M, d}$ obeys $|\mathrm{Re}(W_{*,ij})|, |\mathrm{Im}(W_{*,ij})| \le 1$, so for any rational mesh $\delta > 0$, rounding each entry to the finite grid
\[
  G_\delta := \{V \in (\delta\mathbb{Z} + i\delta\mathbb{Z})^{M \times d} : |\mathrm{Re}\,V_{ij}|, |\mathrm{Im}\,V_{ij}| \le 1\}
\]
gives $V \in G_\delta$ with $\|V - W_*\|_F \le \eta_0 := \sqrt{2 M d}\,\delta$. Whenever $\eta_0 \le 1/4$:
\begin{enumerate}
  \item $\|V^* V - I_d\|_{\mathrm{op}} \le 2\eta_0 + \eta_0^2 < 3\eta_0 \le 3/4$, so $V^* V \succeq \frac{1}{4} I_d \succ 0$ automatically.
  \item Because $|(1 + x)^{-1/2} - 1| = |x| / (\sqrt{1+x}(1 + \sqrt{1+x})) \le \frac{4}{3}|x|$ for all $x \ge -3/4$, spectral calculus gives $\|(V^* V)^{-1/2} - I_d\|_{\mathrm{op}} < 4\eta_0$. Since $\|V\|_{\mathrm{op}} \le 1 + \eta_0 \le 5/4$, the exact isometry $W(V) := V(V^* V)^{-1/2} \in \mathcal{S}_{M, d}$ obeys
  \begin{equation}
    \|W(V) - W_*\|_{\mathrm{op}} \le \|V - W_*\|_{\mathrm{op}} + \|V\|_{\mathrm{op}} \|(V^* V)^{-1/2} - I_d\|_{\mathrm{op}} < 6\eta_0. \label{eq:7.8}
  \end{equation}
  \item For \eqref{eq:7.4}, $\||\tilde{\psi}_j(W)\rangle - |\tilde{\psi}_j(W_*)\rangle\|_2 \le \|W - W_*\|_{\mathrm{op}} < 6\eta_0$, so $\|\sigma_j(W) - \sigma_j(W_*)\|_1 < 12\eta_0$ and $|p_j(W) - p_j(W_*)| < 12\eta_0$. Whenever $12\eta_0 \le 1/e$, Weyl's inequality and $|\eta(x) - \eta(y)| \le \eta(|x - y|)$ yield
  \begin{equation}
    |f_n(W(V)) - f_n(W_*)| \le \frac{M_n(d_A^n + 1)}{n} \eta(12\eta_0). \label{eq:7.9}
  \end{equation}
  Similarly, for \eqref{eq:7.7}, $\|W^*|x\rangle\langle x|W - W_*^*|x\rangle\langle x|W_*\|_{\mathrm{op}} \le 2\|W - W_*\|_{\mathrm{op}} < 12\eta_0$ gives $\|\tilde{\sigma}_{x, B^n}(W) - \tilde{\sigma}_{x, B^n}(W_*)\|_1 < 12\eta_0$ and total objective error at most $\frac{L_n(d_B^n + 1)}{n}\eta(12\eta_0)$.
\end{enumerate}

Second, consider $L$-outcome POVMs on $\mathbb{C}^d$ (covering \eqref{eq:7.5} with $L = L_n$ and \eqref{eq:7.6} with $L = X_n$, $d = d_A^n$). Let $\{M_{\ell, 0}\}_{\ell=1}^L$ be optimal and set $A_{\ell, 0} := V_{\ell, 0} := M_{\ell, 0}^{1/2}$. Then $\|V_{\ell, 0}\|_{\mathrm{op}} \le 1$, so all real and imaginary parts of its entries lie in $[-1, 1]$. Round each $V_{\ell, 0}$ to $G_\delta^{(d)}$ to obtain $\|V_\ell - V_{\ell, 0}\|_F \le \eta_0 := \sqrt{2} d\,\delta$. Whenever $L \eta_0 \le 1/4$, put $S := \sum_{\ell=1}^L V_\ell^* V_\ell$. Then $\|S - I_d\|_{\mathrm{op}} \le L(2\eta_0 + \eta_0^2) < 3 L \eta_0 \le 3/4$, so $S \succeq \frac{1}{4} I_d \succ 0$, $\|S^{-1/2} - I_d\|_{\mathrm{op}} < 4 L \eta_0$, and $\|S^{-1/2}\|_{\mathrm{op}} \le 2$. The exact POVM $M_\ell(V) = S^{-1/2} V_\ell^* V_\ell S^{-1/2}$ and its square root $A_\ell(V) = M_\ell(V)^{1/2}$ therefore obey
\begin{equation}
\begin{aligned}
  \|M_\ell(V) - M_{\ell, 0}\|_{\mathrm{op}}
  &\le \|S^{-1/2}(V_\ell^* V_\ell - M_{\ell, 0})S^{-1/2}\|_{\mathrm{op}} + \|S^{-1/2} M_{\ell, 0} S^{-1/2} - M_{\ell, 0}\|_{\mathrm{op}} \\
  &\le 12\eta_0 + 12 L \eta_0 \le 24 L \eta_0,
\end{aligned} \label{eq:7.10}
\end{equation}
and $\|A_\ell(V) - A_{\ell, 0}\|_{\mathrm{op}} \le (24 L \eta_0)^{1/2}$ by \eqref{eq:7.3}. For \eqref{eq:7.5}, $\|\tilde{\rho}_\ell(V) - \tilde{\rho}_{\ell, 0}\|_1 \le 2(24 L \eta_0)^{1/2}$, giving objective error at most $\frac{L_n(d_A^n d_B^n + d_B^n)}{n}\eta(2(24 L_n \eta_0)^{1/2})$ whenever $2(24 L_n \eta_0)^{1/2} \le 1/e$. For \eqref{eq:7.6}, $\|\tilde{\sigma}_{x, B^n}(V) - \tilde{\sigma}_{x, B^n, 0}\|_1 \le 24 X_n \eta_0$ (and identically for $E^n$, with sums over at most $X_n$ terms in $\tilde{\tau}_t$), giving objective error at most $\frac{(T_n + X_n)(d_B^n + d_R^n)}{n} \eta(24 X_n^2 \eta_0)$ whenever $24 X_n^2 \eta_0 \le 1/e$.

In all four cases, choose an explicit computable rational $\delta > 0$ making the corresponding modulus $< \varepsilon/2$. At every grid point passing the exact Sylvester check (Lemma~\ref{lem:matrix-calc}(1)), evaluate the entire objective within $\varepsilon/2$ by splitting the $\varepsilon/2$ budget across its finitely many scalar entropy terms via Lemma~\ref{lem:matrix-calc}(3). Taking the finite minimum (for $E_F$) or maximum (for $D_n, K_n, J_n$, maximizing over the finitely many $f : [X_n] \to [T_n]$ for $K_n$) outputs a rational number within $\varepsilon$ of the exact finite-block optimum.
\end{proof}

\begin{theorem}[Semicomputability and exact Turing upper bound $\le_T 0'$]\label{thm:upper-bound}
Uniformly over all rational bipartite density matrices $\rho_{AB} \in \mathbb{Q}(i)^{(d_A d_B)\times(d_A d_B)}$:
\begin{enumerate}
  \item $E_C(\rho_{AB})$ and $D_{\mathrm{disc}}^\infty(\rho_{AB})$ are uniformly upper semicomputable, while $D_\to(\rho_{AB})$, $K_\to(\rho_{AB})$, and $J_\to(\rho_{AB})$ are uniformly lower semicomputable.
  \item For every strictly positive rational tolerance $\varepsilon > 0$ (and hence for every strictly positive computable tolerance function $e : \mathbb{N} \to \mathbb{R}_{>0}$), a Turing machine with oracle $0'$ computes a rational number within $\varepsilon$ of each of the five functionals in \eqref{eq:1.10}.
\end{enumerate}
\end{theorem}

\begin{proof}
All five functionals lie in the explicit computable interval $[0, B]$ with $B := 2\lceil \log(d_A d_B)\rceil + 1$. Part~(2) follows directly from Part~(1) by binary search on $[0, B]$: querying $0'$ at each midpoint $m = (a+b)/2$ on the uniform c.e.\ cut $\{q > F(\rho)\}$ (or $\{q < F(\rho)\}$) halves the bracket in $\max(0, \lceil \log(B/\varepsilon)\rceil + 1)$ queries and stops once $b - a < \varepsilon$. For any strictly positive computable $e : \mathbb{N} \to \mathbb{R}_{>0}$, search $m = 1, 2, \dots$ until the $2^{-m}$-rational approximation $q_m$ to $e(d)$ obeys $q_m > 2^{-m}$. That search halts and yields a computable positive rational $\varepsilon_d := q_m - 2^{-m} \in (0, e(d)]$, reducing $e(d)$-estimation to rational tolerance $\varepsilon = \varepsilon_d$.

We verify Part~(1) for each functional in turn:
\begin{itemize}
  \item \emph{Entanglement cost $E_C(\rho_{AB})$ (upper semicomputable).} Since $E_C(\rho_{AB}) = \inf_{n \ge 1} \frac{1}{n} E_F(\rho_{AB}^{\otimes n})$ \cite[Theorem~1]{HHT01} and $f_n$ in \eqref{eq:7.4} is continuous on $\mathcal{S}_{M_n, d_R^n}$, enumerate all $(n, V, m)$ with $V \in \mathcal{U}_{M_n, d_R^n}^{\mathbb{Q}}$ (decided by Lemma~\ref{lem:matrix-calc}(1)), compute $r(n,V,m)$ within $2^{-m}$ of $f_n(W(V))$ (Lemmas~\ref{lem:matrix-calc} and~\ref{lem:dense-nets}(2)), and accept $q \in \mathbb{Q}$ whenever $r(n,V,m) + 2^{-m} < q$. This enumerates $\{q \in \mathbb{Q} : q > E_C(\rho_{AB})\}$.
  \item \emph{One-way distillable entanglement $D_\to(\rho_{AB})$ (lower semicomputable).} Since $D_\to(\rho_{AB}) = \sup_{n \ge 1} D_n(\rho_{AB})$ and \eqref{eq:7.5} is continuous on POVMs, enumerate $(n, V, m)$ with $V \in \mathcal{P}_{L_n, d_A^n}^{\mathbb{Q}}$ and accept $q$ whenever $r(n,V,m) - 2^{-m} > q$. This enumerates $\{q \in \mathbb{Q} : q < D_\to(\rho_{AB})\}$.
  \item \emph{One-way distillable secret key $K_\to(\rho_{AB})$ (lower semicomputable).} Since $K_\to(\rho_{AB}) = \sup_{n \ge 1} K_n(\rho_{AB})$ and \eqref{eq:7.6} is continuous in $Q$ for each deterministic $f : [X_n] \to [T_n]$, enumerate $(n, f, V, m)$ with $V \in \mathcal{P}_{X_n, d_A^n}^{\mathbb{Q}}$ and accept $q$ whenever $r(n,f,V,m) - 2^{-m} > q$. This enumerates $\{q \in \mathbb{Q} : q < K_\to(\rho_{AB})\}$.
  \item \emph{One-way common randomness $J_\to(\rho_{AB})$ (lower semicomputable) and regularized discord $D_{\mathrm{disc}}^\infty(\rho_{AB})$ (upper semicomputable).} Since $J_\to(\rho_{AB}) = \sup_{n \ge 1} J_n(\rho_{AB})$ and \eqref{eq:7.7} is continuous on $\mathcal{S}_{L_n, d_A^n}$, enumerating $(n, V, m)$ with $V \in \mathcal{U}_{L_n, d_A^n}^{\mathbb{Q}}$ enumerates $\{q \in \mathbb{Q} : q < J_\to(\rho_{AB})\}$. Finally, $I(A:B)_\rho$ is uniformly computable by Lemma~\ref{lem:matrix-calc}(3). Enumerating rational upper approximations $a_m \downarrow I(A:B)_\rho$ and lower approximations $b_k \uparrow J_\to(\rho_{AB})$ and accepting $q$ whenever $a_m - b_k < q$ enumerates $\{q \in \mathbb{Q} : q > D_{\mathrm{disc}}^\infty(\rho_{AB})\}$. \qedhere
\end{itemize}
\end{proof}

\section{Discussion}

We have established exact Turing degree $0'$ for uniformly estimating LOCC entanglement cost $E_C(\rho)$ and all four standard one-way asymptotic correlation rates ($D_\to$, $K_\to$, $J_\to$, $D_{\mathrm{disc}}^\infty$) down to any computable $o(\log d)$ error, even on full-rank flat-marginal real rational states (and flat-marginal normalized projections for $E_C$). This resolves the entanglement-cost component of Open Quantum Problems Problem~E9 \cite{OQP26} and reveals a sharp computational phase transition: restricting to two qubits \cite{DSYAW26} or relaxing LOCC to exact PPT operations \cite{MSL26} makes entanglement cost single-letter computable, whereas general finite-dimensional LOCC reaches the full complexity of the halting problem. Table~\ref{tab:summary} summarizes the logical structure of our proofs.

\begin{table}[t]
\centering
\caption{Summary of theorems, external inputs invoked, and new mechanisms introduced in this paper.}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Result} & \textbf{External Inputs Invoked} & \textbf{New Mechanism in This Paper} \\
\midrule
Theorem~\ref{thm:linear-fpt} (Linear fixed-point family) & Subgroup tests~\cite{BCLV24,BCV24,LTV25}; channel blocks \& Lemma~11~\cite{Wan26c}; $E_C = \lim E_F/n$~\cite{HHT01} & Guessed fixed-point labels evaluated by affine XOR/erasure + bias coin $C_s$ (Lemma~\ref{lem:pauli-inv}); exact identity $E_F(\rho_\lambda^{\otimes n})/n = g_n(\lambda)$ (Prop.~\ref{prop:ef-gn}) \\
Theorem~\ref{thm:sharing} (Sharing sandwich) & Real-Clifford sharing \& purity bound~\cite{Wan26c}; one-way rate formulas~\cite{DW04,DW05} & Explicit Moore--Penrose steering POVM for $D_n \ge a - e_n$; cyclic SSA + concavity upper bound for $J_n$; continuity-free Bob depolarization \\
Theorem~\ref{thm:main-degree} (Exact degree $0'$) & Winter continuity for $E_C$~\cite{Win16}; Theorems~\ref{thm:sharing}, \ref{thm:linear-fpt}, \ref{thm:upper-bound} & Flat-marginal Pauli key exchange (Lemma~\ref{lem:flat-embed}), rational-net minimization (Lemma~\ref{lem:tv-lip}), and tensor amplification to $o(\log d)$ \\
Theorem~\ref{thm:promise} \& Cor.~\ref{cor:blocklength} ($\mathcal{C}_\delta$, cutoffs) & Compressed real-Clifford distribution~\cite{Wan26c}; Theorems~\ref{thm:sharing}, \ref{thm:upper-bound} & Uniformly rounded Clifford flag coupling \eqref{eq:6.4}--\eqref{eq:6.5} preserving $\mathcal{C}_\delta$ at $r$-fold tensor powers; zero-oracle cutoff contradiction \\
Theorem~\ref{thm:dilution} (Dilution $1/2$ error) & Finite-grid polynomial approximation~\cite{Wan26c}; continuity~\cite{Win16}; $E_C$~\cite{HHT01} & Environment-indexed dilation \eqref{eq:6.9} + Azuma--Hoeffding word-typicality strong converse below $E_C$ + tensor collapse of $B(\rho^{\otimes m}, mR)$ \\
Theorem~\ref{thm:upper-bound} ($\le_T 0'$ upper bound) & One-way \& $E_C$ regularizations~\cite{HHT01,DW04,DW05}; Schur elimination~\cite{Wan26c} & Self-contained rational PSD factorization (Lemma~\ref{lem:psd-factor}) + polar-projected Stiefel and POVM finite grids (Lemma~\ref{lem:finite-block-comp}) \\
\bottomrule
\end{tabularx}
\end{table}

Several natural open problems remain outside our scope (Remark~\ref{rem:scope}). Foremost among them is the two-way distillable entanglement $D_\leftrightarrow(\rho)$ (the remaining $E_D$ half of Problem~E9 \cite{OQP26}), together with two-way distillable secret key $K_\leftrightarrow(\rho)$, squashed entanglement $E_{\mathrm{sq}}(\rho)$, regularized relative entropy of entanglement $E_R^\infty(\rho)$, and regularized entanglement of purification $E_P^\infty(\rho)$. It also remains open whether a single fixed rational bipartite state can have a noncomputable entanglement cost, and whether the exponential strong converse of Theorem~\ref{thm:dilution} extends beyond $\mathcal{C}_{\mathrm{proj}}$ to all finite-dimensional mixed states.

\FloatBarrier
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and/or steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini.

\begingroup\raggedright

\endgroup

\end{document}